\documentclass[11pt,a4paper]{article}
\newcommand{\PaperTitle}{RSK shapes with prescribed margins and high moments of secular coefficients}
\newcommand{\TitleLines}{RSK shapes with prescribed margins\\[.12em]and high moments of secular coefficients}
\newcommand{\ShortTitle}{RSK shapes and secular coefficients}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=27mm,bottom=29mm,left=29mm,right=29mm,headheight=14pt,headsep=6mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{xcolor,booktabs,enumitem,fancyhdr}
\usepackage{titlesec}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182E42}
\definecolor{link}{HTML}{155474}
\hypersetup{colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,
  pdfauthor={Brice Pouly},pdftitle={\PaperTitle},bookmarksnumbered=true,bookmarksopen=false}
\setlist{nosep,topsep=.4em,leftmargin=*}
\titleformat{\section}{\normalfont\large\bfseries\color{ink}}{\thesection}{.8em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2.8ex plus .9ex minus .3ex}{1.3ex plus .4ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.8ex plus .2ex}
\newcommand{\frontmatterRMF}{%
 \thispagestyle{plain}
 \begin{center}
 {\LARGE\bfseries\color{ink}\TitleLines\par}
 \vspace{.9em}{\large Brice Pouly\par}
 \vspace{.45em}{\small Research and writing with AI assistance\par}
 \end{center}\vspace{.25em}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}

\DeclareMathOperator{\Tr}{tr}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\dd}{\,d}
\newcommand{\wt}{\widetilde}

\newcommand{\toLaw}{\Longrightarrow}

\newcommand{\bB}{\mathcal B}
\newcommand{\bC}{\mathcal C}

\newcommand{\bE}{\mathcal E}

\newcommand{\bI}{\mathcal I}
\newcommand{\bJ}{\mathcal J}

\newcommand{\bN}{\mathcal N}
\newcommand{\bP}{\mathcal P}
\newcommand{\bQ}{\mathcal Q}

\newcommand{\bV}{\mathcal V}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ind}{\mathrm{ind}}
\newcommand{\Ai}{\mathrm{Ai}}

\newcommand{\var}{\mathrm{var}}

\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Div}{div}
\begin{document}
\frontmatterRMF
\begin{abstract}
How does fixing every row sum and every column sum of a random
nonnegative integer matrix change its Robinson--Schensted--Knuth
shape? For square tables with equal margins we show that, relative
to the law with only the total fixed, the change in law of the
whole shape is asymptotically given by one quadratic statistic.
The total variation distance has a strictly positive limit.
The longest path nevertheless has the same Tracy--Widom
fluctuations as for independent geometric entries. Both conclusions
hold for every sequence of positive integer margins as the side
length grows. We give a version for unequal margins. In a sparse regime a single
margin of order the square root of the total can shift every
higher polynomial mode. We determine
the joint limits of the two edges, interior point processes and
polynomial linear statistics. We also treat upper bounds on all
margins and the singular values of complex matrices with prescribed
row and column norms.

For a Haar unitary matrix, an upper bound on the longest path
is the dimension constraint in the integer moments of a secular
coefficient. We obtain the Tracy--Widom transition for every real
order tending to infinity, for both a single coefficient and
a sharp truncation of the characteristic polynomial. The same
transition factor occurs in precise large deviation probabilities
and in probabilities for short intervals of the log modulus.
\end{abstract}
\begingroup\small\linespread{.96}\selectfont
\tableofcontents
\endgroup
\section{How far does a constraint on the margins travel?}\label{sec:opening}

Fill a \(k\) by \(k\) square with nonnegative integers, uniformly
among the fillings with every row sum and every column sum equal
to \(d\). Starting at the upper left corner, move right or down
one step at a time until reaching the lower right corner. Let
\(G\) be the largest sum one can collect, including the two
corners. At \(d=1\) this is the length of the longest increasing
subsequence of a uniform permutation. At large \(d\), the same
question after division by \(d\) describes a path in a uniform
doubly stochastic matrix.

For independent geometric entries of mean \(d/k\), the exact
solution of the path problem leads to the Airy kernel. Conditioning
on the row and column sums gives our uniform model. The event
we condition on is very rare. Moreover, a shape statistic closely
related to \(G\) will detect this conditioning even after we have
fixed the total sum. Which part of the fluctuations survives?

\subsection{The longest path}

Use \(=\) for the model above, and \(\le\) for the uniform law
when each row sum and each column sum is at most \(d\). Define,
for positive real \(q,d\),
\begin{equation}\label{eq:opening}
 a=\sqrt{\frac{d}{q+d}},\qquad
 m(q,d)=2d+2\sqrt{qd+d^2}=\frac{2qa}{1-a},\qquad
 B(q,d)=\frac{(qa(1+a))^{1/3}}{1-a}.
\end{equation}
Write \(F_2\) for the distribution function of the unitary
Tracy--Widom law \cite{TW}, the gap probability to the right of
\(s\) for the Airy point process. Its kernel is
\begin{equation}\label{eq:airykernel}
       K_{\rm Ai}(x,y)=\int_0^\infty \Ai(x+u)\Ai(y+u)\dd u .
\end{equation}

\begin{thm}\label{thm:path}
Let \(k\to\infty\), and let \(d=d(k)\) be any positive integer.
In both the equality and the inequality models,
\[
           \PP\{G\le m(k,d)+B(k,d)s\}\ \longrightarrow\ F_2(s)
\]
uniformly in \(s\in\R\).
\end{thm}

For permutations this recovers the limit of Baik, Deift and
Johansson \cite{BDJ}. The centre and scale in
\eqref{eq:opening} are those of Johansson's independent geometric
model at aspect ratio one \cite[Theorem 1.2]{Joh}.
In particular the transition at large \(d\) is not always
centred to sufficient accuracy by \(4d\). When \(d/k\to\infty\),
\[
      m=4d+k+O(k^2/d),\qquad B\sim 2^{4/3}d k^{-2/3}.
\]
Thus \(k\) is visible on the fluctuation scale when
\(d\asymp k^{5/3}\). A different transition, at \(d\asymp k^2\),
will govern the other end of the shape.

Oh and Rhoades \cite[Section 7.3]{OR} ask about the limiting
distribution of the coefficients of a Hilbert series and single
out margins \((d,\ldots,d,r)\), \(0\le r<d\), with \(d\)
fixed. In their notation the exponent is \(N-G\), where \(N\)
is the total. Theorem~\ref{thm:joint} below applies including
the last margin. Thus if one draws an exponent \(J\) proportionally
to its coefficient, \((N-J-2\sqrt N)/N^{1/6}\) has limit
\(F_2\). This is a distributional answer. It does not estimate
individual coefficients on the integer lattice.

\subsection{An example and a moment identity}

In a two by two square with margins \(d\), the possibilities are
\[
           \begin{pmatrix}j&d-j\\ d-j&j\end{pmatrix},
                 \qquad 0\le j\le d .
\]
Both paths cost \(d+j\). The complete
Robinson--Schensted--Knuth (RSK) shape is \((d+j,d-j)\).
With just the total \(2d\) prescribed, the same \(d+1\)
shapes have probabilities proportional to \((2j+1)^2\).
Indeed the number of semistandard tableaux of this shape in two
letters is \(2j+1\), by filling the double columns first.
Under the two margin constraints there is just one tableau of
each shape on either side. The change of measure is substantial
even on this small space. In larger squares we will obtain an
asymptotic formula for the change of measure on the entire
shape, without estimating individual tableau counts to
relative precision. For bounds on an individual count in
terms of the capacity of a Schur polynomial see Leake and Zhang
\cite[Theorem 1.1]{LZ}.

For \(U\) of Haar law on \(\mathrm U(M)\) define
\[
   P(z)=\det(I-zU),\qquad
   X_\epsilon=[z^d]\frac{P(z)}{(1-z)^\epsilon},
                 \qquad \epsilon\in\{0,1\}.
\]
Thus \(X_0\) is the signed secular coefficient and \(X_1\) is
the sum of the coefficients through degree \(d\). We take
\(M\ge d\ge1\). If \(T_=(k,d),T_{\le}(k,d)\) count the
tables in our two models, then
\begin{equation}\label{eq:finite}
 \EE |X_0|^{2k}=T_=(k,d)\PP_=(G\le M),\qquad
 \EE |X_1|^{2k}=T_{\le}(k,d)\PP_{\le}(G\le M).
\end{equation}
These are instances of Gorodetsky's dimension-sensitive formula
\cite[Proposition 4.1]{GMagic}, extending the stable computation
of Diaconis and Gamburd \cite{DG}. The second identity is also
used in \cite[after Theorem 1.5]{PoulyPseudo}. To see it,
expand the two powers. Each term specifies two ordered lists
of \(k\) degrees between zero and \(d\). Scalar rotation of
\(U\) leaves only pairs of equal total degree, for which the
sign is positive. Permutations within each list leave the
number of tableau pairs of any given shape unchanged, by
symmetry of Schur functions. Zero degrees insert empty rows
or columns. Summing the formula now counts each allowed table
once.

The example gives \(\EE |X_0|^4=\min(d,M-d)+1\). More generally,
\(M\ge kd\) suffices for exact stabilization in both identities.
Theorem~\ref{thm:path} locates the transition to asymptotic
stabilization, often at a much smaller dimension. Our next
result gives the transition also between the integer orders.

\subsection{Real moments and precise probabilities}

Use the gamma interpolation of a composition count
\[
 Z(l,n)=\frac{\Gamma(l+n)}{\Gamma(l)\Gamma(1+n)}
\]
and put, with \(a\) as in \eqref{eq:opening},
\begin{equation}\label{eq:norms}
 A_0(q,d)=e^{1/2}\frac{Z(q,d)^{2q}}{Z(q^2,qd)},\qquad
 \frac{A_1(q,d)}{A_0(q,d)}
   =\frac{(1-a)^{1-2q}}{\sqrt{4\pi q a}}
                           \exp(-3/2-a+a^2/2).
\end{equation}
As a second model take
\begin{equation}\label{eq:gaussP}
        P(z)=\exp\left(\sum_{j\ge1} g_j z^j/j\right),\qquad |z|<1 ,
\end{equation}
where the \(g_j\) are independent centred circular complex
Gaussians with \(\EE|g_j|^2=j\). For this model write
\(M=\infty\) and \(F_2(+\infty)=1\). It has exactly the
stabilized integer moments. Write
\[
         s_M=\frac{M-m(q,d)}{B(q,d)},\qquad r=d/q,\qquad
         v=2\log(1+r)-\frac r{1+r}.
\]

\begin{thm}\label{thm:unit}
Let \(q\to\infty\) through real values. For both models and
both \(\epsilon\), uniformly in the integers \(1\le d\le M\),
\begin{equation}\label{eq:unitmoment}
        \EE|X_\epsilon|^{2q}
                  = A_\epsilon(q,d)\big(F_2(s_M)+o(1)\big).
\end{equation}
In addition, suppose \(s_M\) is bounded below. For
\(L(q)=\log A_\epsilon(q,d)\), differentiated with \(d\)
fixed, let \(y=L'(q)+x\sqrt v\). Then
\begin{equation}\label{eq:unitprob}
    \PP\{\log |X_\epsilon|^2>y\}
       \sim \frac{e^{L(q)-q y}}{q\sqrt{2\pi v}}\,
                             F_2(s_M)e^{-x^2/2},
\end{equation}
uniformly for \(x\) in any fixed compact interval. For any
width \(w>0\) with \(w q^2\sqrt v\to\infty\),
\begin{equation}\label{eq:unitslab}
  \PP\{y<\log |X_\epsilon|^2\le y+w\}
       \sim (1-e^{-qw})\PP\{\log |X_\epsilon|^2>y\}.
\end{equation}
\end{thm}

These deviations concern the coefficient or the truncation.
For precise large deviations of the path length itself under
independent geometric weights see Byun, Charlier, Moreillon
and Simm \cite[Theorems 1.1--1.3]{BCMS}.

For instance \(q w\) may tend to zero in \eqref{eq:unitslab}.
Subtracting the two tail estimates directly would then require
an error smaller than the stated one.

In particular the ratio of the two tail probabilities, unitary
over Gaussian at the same level, has the same transition as the
ratio of the moments. On the far left of the window
\eqref{eq:unitmoment} gives only \(o(A_\epsilon)\). For \(d=1\)
and \(\epsilon=0\) in the Gaussian model the squared modulus is
exponential of mean one. Here \(A_0\sim\Gamma(1+q)\) and
\(v\sim 1/q\). The prefactor \(1/(q\sqrt{2\pi v})\)
cancels the square root in Stirling's formula and
\eqref{eq:unitprob} gives \(e^{-e^y}(1+o(1))\).
The ratio of the interval probability to the tail probability
is then exactly \(1-\exp(-e^y(e^w-1))\). Since \(e^y/q\to1\),
this is equivalent to \(1-e^{-qw}\) whether \(qw\) is bounded
or tends to infinity. For \(d/q\) bounded away from zero the curvature \(v\) need
not be small. Interpolation between integer orders then loses
precision even for \eqref{eq:unitmoment}.

The Gaussian analytic function in \eqref{eq:gaussP} is the
critical holomorphic multiplicative chaos in the normalization of
Najnudel, Paquette and Simm \cite{NPS}. For a single coefficient
of this model Soundararajan and Zaman \cite[Theorem 2.1]{SZ}
give the order of magnitude of the moments for \(0\le q\le1\).
Atherfold and Najnudel \cite[Theorem 1 and Corollary 1]{AN}
give the limiting distribution after multiplication by
\((\log d)^{1/4}\) as \(d\to\infty\), and a unitary version
for \(M\) growing sufficiently fast. Truncations and the
volume of the doubly substochastic polytope occur in the study
of zeta pseudomoments by Conrey and Gamburd \cite{CG} and
of random multiplicative functions and characteristic polynomials
by Heap and Lindqvist \cite{HL}.
For precise deviations of the full characteristic polynomial
at a point, see M\'eliot and Nikeghbali \cite{MN}. The analysis
below uses the dimension cutoff in \eqref{eq:finite} and keeps
a nonintegral power inside a Cauchy integral.

\section{The shape, from a global change of law to local limits}
\label{sec:laws}

Let \(\alpha,\beta\) be two lists of \(k\) nonnegative integer
margins with the same positive sum \(N\). Write \(T(\alpha,\beta)\)
for the number of tables with these margins. By a table we
always mean a nonnegative integer matrix, unless a continuous
model is specified. We use row insertion, with rows of
semistandard tableaux weakly increasing and columns strictly
increasing. The shape \(\lambda=(\lambda_1,\ldots,\lambda_k)\)
is padded by zeros. To read it off the table, let \(G_j\)
be the greatest weight of a union of \(j\) chains weakly increasing
in both coordinates, each cell counted at most once.
By the Greene description of RSK,
\begin{equation}\label{eq:Greene}
                G_j=\lambda_1+\cdots+\lambda_j .
\end{equation}
For the original theorem and the matrix version see
\cite{Greene} and \cite[Section 8.2]{DNV}. Equivalently, list
the biletters in lexicographic order, repeating each cell with
its multiplicity. Weakly increasing subsequences of the second
letters give chains. Copies of a visited cell can all be put in
a single one of the subsequences using it. In particular
\(G=G_1=\lambda_1\).

Write \(\mu_N\) for the shape law under the uniform measure
on all tables of sum \(N\), and \(\mu_{\alpha,\beta}\) for the
shape law with the two sets of margins fixed. Define
\begin{align}
  d&=N/k,\qquad r=N/k^2,\qquad
  \sigma=\sqrt{r(1+r)},\qquad A=k\sigma,\qquad H=A^2,
                                                      \label{eq:scale}\\
  S&=H^{-1}\sum_i(\alpha_i-d)^2,\qquad
  U=H^{-1}\sum_i(\beta_i-d)^2.                       \label{eq:SU}
\end{align}
Here \(d\) need not be an integer. When using \(U\) for the
column dispersion there will be no unitary matrix denoted by \(U\).
Our margin conditions, as \(k\to\infty\), are
\begin{equation}\label{eq:conditions}
   N\to\infty,\qquad S+U=O(1),\qquad
      \max_i\{|\alpha_i-d|,|\beta_i-d|\}=o(A).
\end{equation}
Constant positive integer margins satisfy these conditions.
The mean \(d\) may also tend to zero. At low density,
\(d=o(k)\), the last condition says that each margin is
\(o(\sqrt N)\). At positive density it requires that all
relative deviations tend uniformly to zero.

\subsection{The likelihood ratio}

There are \(k\) distinct occupied sites on \(\Z_{\ge0}\),
\[
       n_i=\lambda_i+k-i,\qquad
       Q=\sum_i n_i^2,\qquad
       X=(Q-\EE_{\mu_N}Q)/H.
\]
Use \(g_b(x)=\exp(bx/2-b^2/4)\) for the ratio of the densities
of \(\bN(b,2)\) and \(\bN(0,2)\). We use the notation
\(\bN(m,v)\) for a normal law of mean \(m\) and variance \(v\).

\begin{thm}\label{thm:likelihood}
Under \eqref{eq:conditions}, put \(b=S+U-2\). Then \(X\) under
\(\mu_N\) and \(X-b\) under \(\mu_{\alpha,\beta}\) each converge
in distribution to \(\bN(0,2)\). Moreover,
\begin{equation}\label{eq:likelihood}
  \lim_{R\to\infty}\limsup_{k\to\infty}
    \EE_{\mu_N}\left|
     \frac{\dd\mu_{\alpha,\beta}}{\dd\mu_N}
           - g_b(X)\one_{\{|X|\le R\}}\right|=0 .
\end{equation}
In particular, for total variation distance defined as the
supremum over events,
\[
   d_{\TV}(\mu_{\alpha,\beta},\mu_N)
              =2\Phi(|b|/(2\sqrt2))-1+o(1),
\]
where \(\Phi\) is the standard normal distribution function.
\end{thm}

With equal margins the distance tends to \(2\Phi(1/\sqrt2)-1\).
With \(S+U\to2\) it tends to zero, even when the two dispersions
are different. The order of limits in \eqref{eq:likelihood}
avoids any unproved assertion about exponential moments of \(X\)
in the far tails.

A restriction on the largest deviations is essential.
Take \(k=N\), choose one row of sum \(\lceil3\sqrt N\rceil\),
and take all other margins zero or one. The dispersions
remain bounded, but some path collects the entire exceptional
row. Under \(\mu_N\) the probability that the largest part
reaches \(3\sqrt N\) tends to zero by
Theorem~\ref{thm:joint} below. The two laws thus have distance
tending to one. Section~\ref{sec:cycles} describes a range
of margins of order \(\sqrt N\) where a different likelihood
formula applies.

The counting formula behind this theorem is of independent use.
Put \(C(\alpha,l)=\prod_i Z(l,\alpha_i)\).

\begin{thm}\label{thm:count}
Under \eqref{eq:conditions},
\begin{equation}\label{eq:Good}
     T(\alpha,\beta)\sim
        \frac{C(\alpha,k) C(\beta,k)}{Z(k^2,N)}
                         \exp((1-S)(1-U)/2).
\end{equation}
For any positive integer \(d\), allowed to vary with \(k\),
\begin{equation}\label{eq:countcap}
       T_=(k,d)\sim A_0(k,d),\qquad
       T_{\le}(k,d)\sim A_1(k,d).
\end{equation}
\end{thm}

The quotient in \eqref{eq:Good} is Good's independence
heuristic \cite[pp.~2--3]{CMa}. Greenhill and McKay
\cite[Corollary 1.5]{GMc} obtained the product of the
two variance corrections when the product of the largest
margins is \(o(N^{2/3})\) and
\((1+S)(1+U)=O(N^{1/3})\). The second condition holds here. For regular
square tables that condition is \(d=o(\sqrt k)\).
Canfield and McKay \cite[Theorem 1]{CMa} obtained the
factor \(e^{1/2}\) for regular margins under a lower bound
on density given in their (1.1). Our sparse argument covers
the whole interval \(d=o(k)\). For density bounded below we
derive \eqref{eq:Good} from the formula of Barvinok and Hartigan
\cite[Theorem 1.3]{BHm}. The resulting relative asymptotic
does not give the finite inequalities of \cite[Conjecture 1]{CMa}.
Restrictions on the deviations of the margins matter. For
large departures from uniformity see the different regimes in
\cite[Theorems 2.1 and 2.2]{LP}. The local behaviour of a few
entries of a uniform table, studied for example in \cite{Wu},
is a different observable from the RSK shape.

\subsection{The joint law}

Here we allow an arbitrary reference total \(N>0\), possibly
real, with \(N\to\infty\) and \(k\to\infty\).
Use \eqref{eq:scale} at this reference value and set
\begin{align}
 a&=\sqrt{r/(1+r)},\qquad M_0=k(1+2r),\qquad
 L_\pm=M_0\pm2A,\qquad \rho=k/\sigma , \notag\\
 B_\pm&=\frac{(ka(1\pm a))^{1/3}}{1\mp a},\qquad
      D(n)=\frac{n-M_0}{A},\qquad
                   \eta=\frac{1+2r}{\sigma}=a+a^{-1}.
                                                      \label{eq:centres}
\end{align}
The independent reference law is that of a \(k\) by \(k\)
array of independent geometric variables with probabilities
\((1-a^2)a^{2l}\), \(l\ge0\). Its expected total is \(N\).
Define the polynomials \(p_j\) by \(p_j(2\cos t)=2\cos jt\)
and the centred statistics by
\begin{equation}\label{eq:modes}
 Y_j=\sum_i p_j(D(n_i))-\EE_{\ind}\sum_i p_j(D(n_i)),
                               \qquad j\ge1 .
\end{equation}
The centres are deterministic. Formula \eqref{eq:Jacobi}
below gives a finite calculation of each. In particular
\(Y_1=(\sum_i\lambda_i-N)/A\).

We describe a list of observations of the particles and the
unoccupied sites, called holes. All point processes in the
list are determinantal, with respect to Lebesgue measure in
the continuous cases and counting measure in the discrete cases.
Limits that require a parameter to converge are taken along
any sequence on which it does so.

\begin{enumerate}[label=\textup{(\roman*)}]
\item The upper particles in coordinates \((n-L_+)/B_+\) have
the Airy limit \eqref{eq:airykernel}.
\item At the lower end there are three possibilities.
If \(\rho\to\infty\), observe the holes in coordinates
\((L_--n)/B_-\). They have the Airy limit.
If \(\rho\to\gamma\in(0,\infty)\), observe particles at the
fixed sites \(0,1,\ldots\). They have kernel
\begin{equation}\label{eq:lag}
           \int_0^\gamma e^{-t} L_i(t)L_j(t)\dd t ,
\end{equation}
where \(L_i\) are the ordinary Laguerre polynomials of norm
one for the weight \(e^{-t}\) on the positive half-line.
If \(\rho\to0\), observe particles in coordinates \(\rho n\).
Their kernel on the positive half-line is
\begin{equation}\label{eq:bessel}
         K_{\rm Bes}(x,y)=\int_0^1 J_0(2\sqrt{xt})J_0(2\sqrt{yt})\dd t ,
\end{equation}
where \(J_0\) is the Bessel function of order zero.
\item At each fixed \(x\in(-2,2)\) take
\(n_*=\lfloor M_0+Ax\rfloor\). For
\(\eta\to\eta_0\in(2,\infty]\), use integer offsets from
\(n_*\). The kernel is
\begin{equation}\label{eq:sined}
    \frac{\sin(\phi(i-j))}{\pi(i-j)},\qquad
    \cos\phi=\frac{\eta_0 x+4}{2(\eta_0+x)},\qquad 0<\phi<\pi .
\end{equation}
For \(\eta_0=\infty\), use \(\cos\phi=x/2\).
For \(\sigma\to\infty\), equivalently \(\eta\to2\),
use \((n-n_*)/\sigma\). The kernel is
\begin{equation}\label{eq:sinec}
       \frac{\sin(\kappa(u-v))}{\pi(u-v)},\qquad
                  \kappa=\frac12\sqrt{\frac{2-x}{2+x}} .
\end{equation}
Both sine kernels use the continuous extension on the diagonal.
\end{enumerate}

\begin{thm}\label{thm:joint}
Fix finitely many distinct interior centres and any fixed number
of modes. The observations \textup{(i)}--\textup{(iii)} have
the stated limits and are asymptotically independent of one
another and of the modes in each of the following laws.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For the independent reference law the \(Y_j\) tend to
independent \(\bN(0,j)\).
\item For uniform tables with only their total
\(N'=N+hA\) fixed, \(h=O(1)\), \(Y_1=h\) and the other modes
retain the limits in \textup{(a)}.
\item For prescribed margins of total \(N'=N+hA\), \(h=O(1)\),
satisfying \eqref{eq:conditions} at their own total,
\(Y_1=h\). After subtracting \(S+U-2\) from \(Y_2\) alone,
the remaining modes \(j\ge2\) have the limits in \textup{(a)}.
The dispersions refer to \(N'\).
\item For margins bounded above by a common positive integer
\(d\) and reference \(N=kd\), \(Y_1+1+a\to0\) in probability.
For \(j\ge2\) the assertion in \textup{(c)} holds with \(S=U=0\).
More precisely let \(\ell=kd-\sum_i\lambda_i\) and put
\begin{equation}\label{eq:spare}
           \ell_0=\frac{ka}{1-a},\qquad
               \ell_1=\frac{\sqrt{ka/2}}{1-a}.
\end{equation}
Then \((\ell-\ell_0)/\ell_1\) tends to a standard normal,
independently of the other modes and the local observations.
Moreover, uniformly in integers \(l\),
\[
          \ell_1\PP_{\le}(\ell=l)=
          (2\pi)^{-1/2} e^{-(l-\ell_0)^2/(2\ell_1^2)}+o(1).
\]
The other limits hold also conditionally on \(\ell=l\)
for \(|l-\ell_0|=O(\ell_1)\).
\end{enumerate}
The convergence includes joint counts on fixed bounded intervals
with continuity endpoints or finite lists of discrete sites,
and any fixed number of successive extreme points at each edge.
\end{thm}

Since \(L_+=k+m(k,d)\) and \(n_1=k-1+G\), the theorem includes
Theorem~\ref{thm:path}. Uniformity in \(s\) follows from
continuity of \(F_2\). In the last two regimes of
\textup{(ii)}, \(\lambda_k\) tends to a geometric variable of
ratio \(e^{-\gamma}\), or \(\rho\lambda_k\) to an exponential
of mean one, respectively. Section~\ref{sec:continuous} gives
continuous analogues, including an exact finite-size law for
the least squared singular value.

\section{A second moment that determines a likelihood ratio}
\label{sec:principle}

We give the reduction first, to explain the precision needed
in counting. In this section the total is \(N\) in all laws.
Let \(K_{\lambda,\alpha}\) be the number of semistandard
tableaux of shape \(\lambda\) and content \(\alpha\), and
\(s_\lambda\) the Schur function. Thus \(s_\lambda(1^k)\)
is the number with entries in \(\{1,\ldots,k\}\).
RSK counts a pair of tableaux of the same shape. If we fix
only the row margins \(\alpha\), the shape law \(\mu_\alpha\)
and its likelihood relative to \(\mu_N\) are
\[
  \mu_\alpha(\lambda)
   =\frac{K_{\lambda,\alpha}s_\lambda(1^k)}{C(\alpha,k)},\qquad
  \mu_N(\lambda)=\frac{s_\lambda(1^k)^2}{Z(k^2,N)},\qquad
  R_\alpha=\frac{\dd\mu_\alpha}{\dd\mu_N}.
\]
The two denominators count compositions, independently by row
in the first case. Multiplying two such ratios removes both
factors \(s_\lambda(1^k)\). This yields the exact identities
\begin{equation}\label{eq:LRid}
 \EE_{\mu_N} R_\alpha R_\beta
     =\frac{T(\alpha,\beta)Z(k^2,N)}{C(\alpha,k)C(\beta,k)},\qquad
 \frac{\dd\mu_{\alpha,\beta}}{\dd\mu_N}
           =\frac{R_\alpha R_\beta}{\EE_{\mu_N}R_\alpha R_\beta}.
\end{equation}

Write \(u=S-1\), \(w=U-1\). Suppose we know the count
\eqref{eq:Good} and the two limits
\begin{equation}\label{eq:targettwo}
          X\ \xrightarrow[\mu_N]{\rm law}\ \bN(0,2),
         \qquad X-u\ \xrightarrow[\mu_\alpha]{\rm law}\ \bN(0,2).
\end{equation}
The count, used also with the same list twice, gives
\[
       \EE_{\mu_N}R_\alpha^2=e^{u^2/2}+o(1),\qquad
       \EE_{\mu_N}R_\alpha R_\beta=e^{uw/2}+o(1).
\]
The first quantity is exactly the limiting squared norm
suggested by the one-dimensional Gaussian shift. Indeed for
\(Z\sim\bN(0,2)\), \(\EE g_u(Z)^2=e^{u^2/2}\).
Along any subsequence with \(u\to u_0\), expand
\(\EE_{\mu_N}|R_\alpha-g_u(X)\one_{\{|X|\le R\}}|^2\).
The cross term before multiplication by \(-2\) is
\(\EE_{\mu_\alpha}g_u(X)\one_{\{|X|\le R\}}\). By
\eqref{eq:targettwo} it tends to
\(\EE g_{u_0}(Z)^2\one_{\{|Z|\le R\}}\), the same limit
as the last square. The residual squared norm therefore tends
to zero as \(R\to\infty\), uniformly in the subsequential
limits since \(u\) is bounded.

Now use Cauchy--Schwarz in \eqref{eq:LRid} and the identity
\(g_u g_w=e^{uw/2}g_{u+w}\). They give
\eqref{eq:likelihood} and the shifted law of \(X\).
The limit for total variation is half the mean absolute deviation
of the limiting ratio from one. The two normal densities cross
at \((u+w)/2\), giving the expression in
Theorem~\ref{thm:likelihood}. This proves the theorem from
the two inputs. In particular every observable asymptotically
independent of \(X\) under \(\mu_N\) keeps its limiting law
when both sets of margins are imposed.

\subsection{Where the two inputs come from}

For sparse tables we approximate a vector of tableau counts
in the Hall inner product. The useful comparison vector
comes from changing the number of letters in an alphabet.
Its direction in the power sum basis is determined by the
number of nontrivial cycles. This supplies \eqref{eq:Good}
even when the individual cycle corrections are large.
For density bounded below we expand the typical table, the
covariance determinant and the Edgeworth correction of
\cite{BHm}. The interaction of the two lists must be kept
to order one. Sections~\ref{sec:sparse} and \ref{sec:dense}
give these arguments.

For \eqref{eq:targettwo} the advantage of conditioning on
only one list is that the shape law comes from a tensor
product of symmetric powers. We use its quadratic Casimir,
whose eigenvalue differs from \(Q\) by a constant.
Section~\ref{sec:casimir} proves the limits by a trace
calculation valid at all densities. The upper bounds on
the margins then require one extra variable per row and
column, the deficit from the cap. Their distribution and
the second formula of \eqref{eq:countcap} are derived in
Section~\ref{sec:slack}.

To use the change of law for local observations we start
from the independent geometric ensemble. A projection in
the Meixner basis describes its particles. At its moving
index \(k\), the matrix of \(D\) tends locally to the
adjacency matrix of the integer line. The same observation
gives both a central limit theorem for the modes and a
commutator estimate separating them from the local processes.
Only one Fourier variable is needed to condition on the
total. Sections~\ref{sec:meixner}--\ref{sec:inversion} prove
the joint theorem. Section~\ref{sec:cycles} uses characters
of the symmetric group to compare with Plancherel measure
when the largest margins reach the square root scale.
Section~\ref{sec:continuous} passes to prescribed row and column
norms for complex matrices.

For Theorem~\ref{thm:unit}, the integer moments now follow
by \eqref{eq:finite}. The extra work begins in
Section~\ref{sec:fraction}. We expand an integer part of
the power and estimate the remaining bounded real power
at the common angle of the expansion. A local limit
argument for the log modulus in Sections~\ref{sec:local}--%
\ref{sec:deriv} gives the probability with its prefactor.
The sparse counting argument enters a second time in a
bound for the derivative of the tilted density.

\section{Sparse tables and a change of alphabet size}
\label{sec:sparse}

Assume \eqref{eq:conditions} and \(r=d/k\to0\). We write
\(V_\alpha=\sum_i(\alpha_i-d)^2\), so that
\(V_\alpha+V_\beta=O(N)\), and put
\[
       \theta_\alpha=\frac{\sum_i(\alpha_i)_2}{N}
                      =d-1+V_\alpha/N .
\]
Here \((m)_j=m(m-1)\cdots(m-j+1)\), with \((m)_0=1\).
Choose \(K\) by rounding \(N/\theta_\alpha\) to the nearest
integer, using \(N^2\) if \(\theta_\alpha=0\). Define \(L\)
in the same way for \(\beta\). Then
\(N/K=\theta_\alpha+o(1)\). If \(d\to\infty\),
\(K=k(1+O(1/d))\). The choice of \(K\) matches the
frequency of transpositions in an expansion by cycle type. Throughout the sparse proof put
\(T_*=\max_i\{\alpha_i,\beta_i\}=o(\sqrt N)\).

\subsection{Two vectors in the Hall inner product}

In the space of symmetric functions of degree \(N\) let
\[
  H_\alpha=\prod_i h_{\alpha_i},\qquad
  C_K=\sum_{\lambda\vdash N}s_\lambda(1^K)s_\lambda
       =\sum_{\pi\vdash N}\frac{K^{\ell(\pi)}}{z_\pi}P_\pi .
\]
Here \(h_j\) is the complete homogeneous function, \(P_j\)
is the power sum, \(P_\pi=\prod_j P_j^{c_j}\) for the
multiplicities \(c_j\) of \(\pi\), and
\(z_\pi=\prod_j j^{c_j}c_j!\). We use the Hall inner product,
for which the Schur functions are orthonormal and the \(P_\pi\)
are orthogonal with squared norm \(z_\pi\).
The Cauchy identity and its power sum expansion
\cite[Chapter I, Sections 4--5]{Mac} give
\begin{align}
  \langle H_\alpha,H_\beta\rangle&=T(\alpha,\beta),&
  \langle H_\alpha,C_K\rangle&=C(\alpha,K),&
  \langle C_K,C_L\rangle&=Z(KL,N).                    \label{eq:scalar}
\end{align}
In particular the Schur coefficients of \(H_\alpha\) are
\(K_{\lambda,\alpha}\).

\begin{lem}\label{lem:alphabet}
In the sparse range,
\begin{equation}\label{eq:alphabet}
       \left\|H_\alpha-\frac{C(\alpha,K)}{Z(K^2,N)}C_K\right\|
                                              =o(\|H_\alpha\|).
\end{equation}
The cosine between \(C_K\) and \(C_L\) satisfies
\begin{equation}\label{eq:angle}
    \log\frac{Z(KL,N)}{\sqrt{Z(K^2,N)Z(L^2,N)}}
                    =-\tfrac14(\theta_\alpha-\theta_\beta)^2+o(1).
\end{equation}
\end{lem}

For \eqref{eq:angle}, in the rising products of \(Z\) the
factor at \(0\le j<N\) after division is
\[
 \left(1+\frac{j(1/K-1/L)^2}{(1+j/(KL))^2}\right)^{-1/2}.
\]
Use \(N/(KL)=o(1)\) and \(N|1/K-1/L|=O(1)\), then sum
the logarithms. For equal margins, the cosine of \(C_K\)
with \(C_k\) tends to \(e^{-1/4}\). Thus taking the actual
side length as alphabet size in \eqref{eq:alphabet} would
lose a constant.

\subsection{The coefficient of a cycle type}

For a cycle type write \(c=(c_j)_{j\ge2}\),
\(h=\sum_{j\ge2}j c_j\le N\), \(m=\sum_{j\ge2}c_j\).
The remaining \(N-h\) points are fixed. Let \(W(c)\) be the
probability that a permutation of this type preserves the
classes of a uniformly random colouring with class sizes
\(\alpha_i\). Assign each nontrivial cycle a colour, and
write \(h_i\) for the number of its points in colour \(i\),
summed over the cycles of that colour. Then
\begin{equation}\label{eq:colour}
  [P_\pi]H_\alpha=\frac{N!}{\prod_i\alpha_i!}\frac{W(c)}{z_\pi},
  \qquad W(c)=\frac{\sum_{\rm assignments}\prod_i(\alpha_i)_{h_i}}
                         {(N)_h}.
\end{equation}
Indeed, for a successful colouring each cycle is monochromatic.
The expression for the coefficient also follows by multiplying
the series \(h_n=\sum_{\pi\vdash n}P_\pi/z_\pi\), assigning
distinguishable cycles and then dividing by \(z_\pi\).

For every \(j\ge2\) we have
\(\sum_i(\alpha_i)_j\le N\theta_\alpha T_*^{j-2}\).
Ignoring the loss of capacity from one cycle to the next
in the numerator of \eqref{eq:colour} gives
\begin{equation}\label{eq:domc}
  \frac{(N)_h W(c)^2}{\prod_{j\ge2} j^{c_j}c_j!}
   \le\prod_{j\ge2}\frac1{c_j!}
       \left(\frac{e^j\theta_\alpha^2}j
                             (T_*^2/N)^{j-2}\right)^{c_j},
\end{equation}
where the residual denominator uses \((N)_h\ge(N/e)^h\).
First suppose \(d\) bounded. Summing \eqref{eq:domc}, the
contribution from types with any cycle longer than two
is \(o(1)\). For \(m\) fixed transpositions alone,
\[
          N^m W(c)=\theta_\alpha^m+O_m((1+T_*^2)/N).
\]
Indeed, in replacing the sum over assignments by the product
of sums, assignments with a repeated colour cost at most
\(O_m(T_*^2 N^{m-1})\) in the numerator, since
\(\sum_i(\alpha_i)_2^2\le T_*^2 N\theta_\alpha\).
Dominating the sum over \(m\) by the exponential series yields
\begin{equation}\label{eq:bounded}
 \frac{\|H_\alpha\|^2\prod_i\alpha_i!^2}{N!}
       =\sum_c \frac{(N)_h W(c)^2}{\prod_{j\ge2} j^{c_j}c_j!}
       =e^{\theta_\alpha^2/2}+o(1).
\end{equation}
On the other hand,
\[
 \log\frac{C(\alpha,K)^2\prod_i\alpha_i!^2}
                   {Z(K^2,N)N!}
          =\frac{N\theta_\alpha}K-\frac{N^2}{2K^2}+o(1)
\]
by expanding the rising products. The error is
\(O(N^{-1}+N^{-2}\sum_i\alpha_i^3)=o(1)\) for bounded
\(N/K\). The squared length of the projection in
\eqref{eq:alphabet} is therefore \((1+o(1))\|H_\alpha\|^2\).

\subsection{Growth of the margins}

It remains to consider \(d\to\infty\), \(d=o(k)\). Under
the probability \(\nu\) on cycle types with masses
\(K^{2\ell(\pi)}/(z_\pi Z(K^2,N))\), let
\[
 R(c)=\frac{Z(K^2,N)}{C(\alpha,K)}
                   \frac{[P_\pi]H_\alpha}{[P_\pi]C_K}.
\]
Then \(\EE_\nu R=1\) and \eqref{eq:alphabet} is equivalent
to \(\EE_\nu R^2=1+o(1)\).
When \(T_*=O(d)\) we will also need \(\EE_\nu R^4=O(1)\).
By \eqref{eq:colour},
\begin{equation}\label{eq:crudeR}
                  R(c)/R(0)=K^{h-m}W(c).
\end{equation}
The logarithm of \(R(0)\)
is \(O(d^2)\) by the same rising products, using
\(\log(1+t)\le t\).

Under \(\nu\) the \(c_j\), including \(c_1\), are independent
Poisson variables of means
\[
                \mu_j=K^2 t^j/j,\qquad t=N/(K^2+N),
\]
conditioned on \(\sum_{j\ge1}j c_j=N\). The law of just the
\(c_j\) with \(j\ge2\) is bounded as a measure by a constant
times the unconditioned law. Indeed the probability of the
conditioning event is
\(Z(K^2,N)(1-t)^{K^2}t^N\sim(2\pi N)^{-1/2}\)
by Stirling, and the maximum atom of \(c_1\) is \(O(N^{-1/2})\)
since \(\mu_1\sim N\). For \(j\ge2\),
\(\mu_j\le C d^2(Cr)^{j-2}/j\). Hence for every fixed \(D>0\),
\(\EE_\nu e^{D h}\le C_D e^{C_D d^2}\) for large \(k\).
The ratio of \(\nu(c)R(c)^2\) to \(\nu(0)R(0)^2\) is
the left side of \eqref{eq:domc}. Multiplying its bound by
\(e^{Dh}\) and summing gives
\(\EE_\nu R^2 e^{Dh}\le e^{O_D(d^2)}\) since \(T_*^2/N=o(1)\).
When \(T_*=O(d)\), \eqref{eq:crudeR} also gives
\(R(c)\le e^{O(d^2+h)}\), using
\((N)_h\ge(N/e)^h\) and the same numerator bound.
Thus, with \(p=2\), and also \(p=4\) if \(T_*=O(d)\),
we have for a sufficiently large fixed \(A_0\),
\begin{equation}\label{eq:Rtail}
          \EE_\nu (1+R^p)\one_{\{h>A_0d^2\}}=o(1).
\end{equation}

For \(W(c)>0\) give the assignments in \eqref{eq:colour}
probabilities proportional to \(\prod_i(\alpha_i)_{h_i}\)
and write \(\EE_c\) for their expectation. Set
\[
        X_i=\alpha_i-h_i,\qquad D=(N-h)/k,\qquad
        \bV=\sum_i(X_i-D)^2 .
\]
Adding one cycle of length \(j\) gives the identity
\begin{equation}\label{eq:addcycle}
     \frac{R(c+e_j)}{R(c)}=
               \frac{K^{j-1}}{(N-h)_j}\EE_c\sum_i(X_i)_j .
\end{equation}
Here \(e_j\) adds one to the multiplicity \(c_j\).
An impossible assignment problem stays impossible on adding
cycles. The estimate that controls the remaining capacities is
\begin{equation}\label{eq:Vbound}
          \EE_c\bV\le V_\alpha+2\sum_{j\ge2}j^2c_j .
\end{equation}
To prove it, expose all cycle colours except one. If the
remaining capacities before assigning that cycle are \(Y_i\),
the colour has probabilities proportional to \((Y_i)_j\).
Its expected capacity before assignment is at least the
ordinary average by monotonicity. After assignment it is
at least \(D-j\). Summing this bound with weight \(j\)
over the cycles gives
\(\EE_c\sum_i(X_i-D)h_i\ge-\sum j^2 c_j\).
Now expand
\[
      \bV=V_\alpha-2\sum_i(X_i-D)h_i-\sum_i(h_i-h/k)^2
\]
to obtain \eqref{eq:Vbound}.

\subsection{Comparing neighbouring cycle types}

Set \(c_j^*=\lfloor\mu_j\rfloor\) for \(j\ge2\).
The largest occupied length in \(c^*\) is \(O(\log d)\)
and \(\sum j^2 B_0^j c_j^*=O_{B_0}(d^2)\) for any
fixed \(B_0\). Enlarge \(A_0\) in \eqref{eq:Rtail} if
necessary. For \(h\le A_0d^2\), start at the coordinatewise
minimum of \(c,c^*\) and reach each endpoint by adding cycles
in order of increasing length. We need the following bounds
at intermediate states \(c'\) on these two paths, writing
\(h,D,X_i\) for the current quantities.

For a transposition the log ratio in \eqref{eq:addcycle} is
\(O(T_*/N)\). To prove this stronger bound, note that the
cycles longer than two are still bounded by \(c^*\) at these
steps. We claim
\begin{equation}\label{eq:Vprecise}
           \EE_{c'}\bV=V_\alpha+O(dT_*).
\end{equation}
The upper bound follows from \eqref{eq:Vbound}. For the lower
bound use \(\bV\ge V_\alpha-2\sum_i(\alpha_i-d)h_i\).
In the conditional assignment of one cycle, the denominator
\(\sum(Y_i)_j\) is at least \(k(\lfloor\bar Y\rfloor)_j\)
by discrete convexity. Here \(\bar Y=k^{-1}\sum Y_i\sim d\)
and \(j=O(\log d)\). Subtract a constant from each weight
in the numerator of the conditional mean of \(\alpha_i-d\)
at the chosen colour. By the difference bound
\(jT_*^{j-1}\) for the linear interpolation of \((Y_i)_j\),
its absolute conditional mean is bounded by
\[
  \frac{C_1^j j}{k d}\left(\frac{T_*}d\right)^{j-1}\sqrt{V_\alpha}
                       \left(\sum_i(Y_i-\bar Y)^2\right)^{1/2}.
\]
The mean of the sum in parentheses is \(O(kd)\), since it
is at most \(2\bV+2j^2\) after assignment and we have the
upper bound in \eqref{eq:Vprecise}. Multiply by \(j\) for
the number of points of the cycle and sum. The transpositions
cost \(O(dT_*)\), since there are \(O(d^2)\) of them. The
others cost at most
\[
   C dT_*\sum_{j\ge3} C_2^j j^2 (dT_*/N)^{j-2}=o(d T_*)
\]
by the upper bound on \(\mu_j\) and \(c'_j\le\mu_j\)
for \(j\ge3\). This proves the lower bound.
Now \eqref{eq:addcycle} at \(j=2\) is
\[
 \frac K k \left(1-\frac1D+
          \frac{\EE_{c'}\bV}{kD^2}\right)
                 \left(1-\frac1{kD}\right)^{-1}
       =\frac{K\theta_\alpha}N+O(T_*/N)=1+O(T_*/N).
\]
Here \(D=d+O(d^2/k)\). The cancellation at \(D=d\)
is the reason for the choice of alphabet.

At a step of length \(j\ge3\), the log ratio, when the
initial state is possible, is bounded above by
\begin{equation}\label{eq:wcost}
          w_j=\log(1+b_j),\qquad
          b_j=\frac{C_3^j j^3}d(T_*/d)^{j-2}.
\end{equation}
For \(j\le\sqrt d\) it is also bounded below by \(-w_j\).
Indeed Taylor's formula gives
\[
        \EE_{c'}\sum_i(X_i)_j
          \le kD^j+j^2 T_*^{j-2}
                              \big(V_\alpha+O((1+j)d^2)\big).
\]
This follows from \eqref{eq:Vbound}, since the cycles longer
than \(j\) are bounded by \(c^*\) and those of length at most
\(j\) contribute at most \(jh\) to \(\sum l^2 c'_l\).
For a possible addition \(j\le T_*\), and the factors
\((kD)^j/(kD)_j\) and \((K/k)^{j-1}\) in \eqref{eq:addcycle}
have product \(\exp(O(j^2/N+j/d))\). Its difference from
one is bounded by \(C^j j^2/d\). The error in the numerator
divided by \(kD^j\) costs at most
\(C^j j^3 (T_*/d)^{j-2}/d\), since \(D\sim d\).
This gives the upper bound with \(C_3\) sufficiently large.
For the lower bound use \(k(\lfloor D\rfloor)_j\) in the
numerator. For \(j\le\sqrt d\) this costs \(O(j^2/d)\)
in the logarithm, absorbed by \(w_j\). The same argument
shows feasibility of all states made up only of lengths at
most \(\sqrt d\), by successive assignment while the average
remaining capacity is \(\sim d\).

Take \(w_2=C_4 T_*/N\) and define
\(U_*=\sum_{j\ge2} w_j|c_j-c_j^*|\). The two paths give
\[
    \frac{R(c)}{R(c^*)}\le e^{U_*},\qquad
    \frac{R(c)}{R(c^*)}\ge e^{-U_*}
            \quad\text{if no length exceeds }\sqrt d .
\]
The upper bound needs lower bounds only on the path to
\(c^*\). Under the independent Poisson law the probability
of a cycle longer than \(\sqrt d\) tends to zero. We have
\[
    w_2\sqrt{\mu_2}\ll dT_*/N=o(1),\qquad
    \sum_{j\ge3} b_j\sqrt{\mu_j}
        \le\sum_{j\ge3} C_5^j j^3(T_*/\sqrt N)^{j-2}=o(1).
\]
For \(Z\) Poisson of mean \(\mu\), \(0<w\le1\), \(w\sqrt\mu\le1\),
\[
 \EE(e^{p w|Z-\mu|}-1)
 \le p w\sqrt\mu\,
      \left(\EE e^{2p w(Z-\mu)}+\EE e^{-2p w(Z-\mu)}\right)^{1/2}
                           \ll_p w\sqrt\mu ,
\]
since each exponential in expectation is bounded by
\(\exp(C_p w^2\mu)\). Also
\(\mu-\lfloor\mu\rfloor\le\sqrt\mu\). For the indices with
\(w_j>1\) we have \(\mu_j<1\) and \(c_j^*=0\).
For \(p=2\) their joint exponential moment has logarithm
\[
              \sum_{w_j>1}\mu_j(2b_j+b_j^2)=o(1).
\]
When \(T_*=O(d)\) the same conclusion holds at \(p=4\),
since \(1+b_j\le C^j\) and the geometric estimate for
\(\sum b_j\sqrt{\mu_j}\) remains valid with these extra
factors. Multiplying gives \(\EE e^{p U_*}\to1\)
under the independent law. Domination applies to
\(e^{pU_*}-1\), so this limit holds under \(\nu\) as well.
Together with absence of long cycles with high probability
this proves, also for \(p=1\),
\[
      \EE_\nu R^p\one_{\{h\le A_0d^2\}}=(1+o(1))R(c^*)^p .
\]
Equation \eqref{eq:Rtail} and \(\EE_\nu R=1\) imply
\(R(c^*)\to1\). This finishes Lemma~\ref{lem:alphabet} and
proves the asserted fourth moment bound.

\subsection{Returning to the given side length}

By Cauchy--Schwarz in the Schur basis, replacing both vectors
by their projections in \eqref{eq:alphabet} costs
\(o(\|H_\alpha\|\|H_\beta\|)\) in the sum of absolute errors
of the coordinatewise products. By \eqref{eq:angle} this
is a relative \(o(1)\) on the mass. Thus
\begin{equation}\label{eq:Talph}
   T(\alpha,\beta)\sim
        \frac{C(\alpha,K) C(\beta,L) Z(KL,N)}
                             {Z(K^2,N)Z(L^2,N)}.
\end{equation}
This also shows that the entire shape has total variation
distance \(o(1)\) from that for a uniform \(K\) by \(L\)
table of sum \(N\) with no margin constraints.

For \(u=k/K\), the part of
\(\log(C(\alpha,K)/\sqrt{Z(K^2,N)})\) that depends on \(u\)
is
\[
   B_\alpha(u)=\sum_i\sum_{j<\alpha_i}\log(1+uj/k)
            -\tfrac12\sum_{j<N}\log(1+u^2j/k^2),
\]
with sums starting at zero. We claim that
\begin{equation}\label{eq:Balpha}
   B_\alpha(k/K)-B_\alpha(1)
                     =\tfrac14(\theta_\alpha-d)^2+o(1).
\end{equation}
For bounded \(d\), expanding as in \eqref{eq:bounded}
gives
\((ud)\theta_\alpha/2-(ud)^2/4+o(1)\)
for bounded \(ud\), which includes both arguments in
\eqref{eq:Balpha} even when \(d\to0\).
If \(d\to\infty\), we have
\[
 B'_\alpha(1)=d(\theta_\alpha-d)/2+o(d),\qquad
 B''_\alpha(u)=-d^2/2+o(d^2)
                  \quad(u=1+O(1/d)).
\]
For the first derivative, the linear terms of \(x/(1+x)\)
give \(d(\theta_\alpha-d)/2+O(d/k)\). The remainder
\(f(x)=-x^2/(1+x)\) has derivative \(O(T_*/k)\) on the relevant
range. Replace its two sums by
\(k\sum_i\int_0^{\alpha_i/k} f(x)\dd x\)
and \(k^2\int_0^{N/k^2}f(x)\dd x\), at total cost \(O(d^2/k)\)
by monotonicity and \(\sum_i\alpha_i^2=O(kd^2)\).
Changing the first upper limits to \(d/k\) costs
\(O(T_*V_\alpha/k^2)=o(d)\) by cancellation of the linear
terms. The two integrals then agree. In the second derivative
the first sum costs \(O(\sum_i\alpha_i^3/k^2)=o(d^2)\)
and the second gives the displayed main term by expansion
in \(j/k^2\). Since
\(d(k/K-1)=\theta_\alpha-d+o(1)\), Taylor proves
\eqref{eq:Balpha}. Adding the two gains and the logarithm in
\eqref{eq:angle} gives
\[
        \tfrac12(\theta_\alpha-d)(\theta_\beta-d)
               =\tfrac12(1-S)(1-U)+o(1)
\]
because \(H/N\to1\). This proves \eqref{eq:Good} in the
sparse range.

\section{The correction to independence at positive density}
\label{sec:dense}

Suppose now that \(r\) is bounded below by a positive constant.
We allow \(r\) to grow arbitrarily fast. The enumeration
theorem of Barvinok and Hartigan already applies once we
verify smoothness. We need the quotient by Good's expression,
including terms that are bounded in the logarithm.

\subsection{The mixed term in the entropy}

Write \(x_i=(\alpha_i-d)/(k\sigma)\) and
\(y_i=(\beta_i-d)/(k\sigma)\). Thus
\(\sum x_i=\sum y_i=0\), \(|x|^2=S\), \(|y|^2=U\)
and both sup norms tend to zero. Set
\[
  g(t)=(1+t)\log(1+t)-t\log t,\qquad
  f(z)=g(r+\sigma z)-g(r)-g'(r)\sigma z .
\]
On a fixed neighbourhood of zero the derivatives of \(f\)
of any fixed order are uniformly bounded, and
\begin{equation}\label{eq:fseries}
 f(z)=-z^2/2+\eta z^3/6+(2-2\eta^2)z^4/24+O(z^5),
          \qquad \eta=(1+2r)/\sigma .
\end{equation}

The typical table \(Z=(\zeta_{ij})\) maximizes
\(\sum g(\zeta_{ij})\) over real nonnegative tables with our
margins. Write \(\zeta_{ij}=r+\sigma W_{ij}\),
\(W=D+E\), \(D_{ij}=x_i+y_j\), with \(E\) of zero row
and column sums. The orthogonal projection \(\Pi\) onto
this last subspace subtracts the row and column averages
and adds back the grand average. Its sup norm as an operator
is at most four. The stationarity condition is
\[
            E=\Pi b(D+E),\qquad b(z)=z+f'(z),
\]
where \(b\) acts entrywise. Since \(b(0)=b'(0)=0\), this
is a contraction on a small sup norm ball, taking it into
itself for all sufficiently large \(k\). The solution tends
to zero in sup norm. It gives a positive table, necessarily
the unique maximum by strict concavity.
In particular \(\zeta_{ij}=r(1+o(1))\) uniformly. This
verifies the smoothness conditions
\cite[(1.1.2)--(1.1.4)]{BHm} for a fixed positive parameter.

Double integration of \(b''\) gives
\[
 b(x+y)-b(x)-b(y)+b(0)=\eta xy+O(|xy|(|x|+|y|)).
\]
Consequently \(\Pi b(D)=\eta xy^{\mathsf T}+o(1)\) in
Frobenius norm. In this norm the change in the right hand
side of the fixed point equation on adding \(E\) is
\(o(\|E\|)\). It follows that \(E=\eta xy^{\mathsf T}+o(1)\)
in Frobenius norm. The entropy gain in going from \(D\) to
\(W\) in the standardized coordinates is
\[
     \langle\Pi b(D),E\rangle-\tfrac12\|E\|^2+o(1)
                                  =\eta^2 S U/2+o(1).
\]
In \(\sum f(x_i+y_j)-k\sum f(x_i)-k\sum f(y_j)\) only
terms of order at least two in each variable contribute.
Indeed, subtract the constant and linear Taylor polynomials
successively in each variable, using centring after summation.
Twice integrating in each variable leaves leading term
\(f^{(4)}(0)SU/4\) and error at most
\(C\sum x_i^2 y_j^2(|x_i|+|y_j|)=o(1)\).
Together with \eqref{eq:fseries} this proves
\begin{equation}\label{eq:mixed}
       \sum_{ij} f(W_{ij})
                  =k\sum_i f(x_i)+k\sum_i f(y_i)+SU/2+o(1).
\end{equation}

\subsection{The marginal Gaussian factor}

For clarity we give the normalization of the formula we use.
On the orthogonal complement of
\((1,\ldots,1,-1,\ldots,-1)\) in \(\R^{2k}\), let
\(Q_Z\) be the precision matrix of the form
\[
          \sum_{ij}\zeta_{ij}(1+\zeta_{ij})(s_i+t_j)^2 .
\]
Let \(X_{ij}=\sigma(s_i+t_j)\), under the centred Gaussian
of precision \(Q_Z\). In the notation of
\cite[Section 1.2 and Theorem 1.3]{BHm}, with the factor
\(1/2\) taken out of the quadratic form, the count is
asymptotic to
\begin{equation}\label{eq:BH}
  \frac{\sqrt{2k}\exp(\sum g(\zeta_{ij}))}
       {(2\pi)^{(2k-1)/2}\sqrt{\det Q_Z}}
           \exp\left(-\tfrac12\EE F_3^2+\EE F_4\right),
\end{equation}
where
\[
 F_3=\sum_{ij}\frac{\zeta(1+\zeta)(1+2\zeta)}{6\sigma^3}X_{ij}^3,
 \qquad
 F_4=\sum_{ij}\frac{\zeta(1+\zeta)(1+6\zeta+6\zeta^2)}
                         {24\sigma^4}X_{ij}^4 ,
\]
using \(\zeta=\zeta_{ij}\) in each term.

At the constant table \(\zeta_{ij}=r\), the eigenvalues
of the precision are \(k\sigma^2\) with multiplicity \(2k-2\)
and \(2k\sigma^2\) once. Write
\begin{equation}\label{eq:massJ}
           J_k=(2\pi\sigma^2)^{-k+1/2} k^{-k+1}
\end{equation}
for the prefactor in \eqref{eq:BH} without the exponentials.
In orthonormal coordinates for the constant precision the
forms \(X_{ij}\) are vectors \(l_{ij}\) with
\(\sum l_{ij}l_{ij}^{\mathsf T}=I\). Their Gram matrix
\(G=I-\Pi\) has entries
\[
           G_{ij,uv}=\frac{\one_{i=u}+\one_{j=v}}k-\frac1{k^2}.
\]
The precision relative to these coordinates at the new
table is \(I+D_1\) where
\[
          D_1=\sum b_{ij} l_{ij}l_{ij}^{\mathsf T},\qquad
                    b_{ij}=\eta W_{ij}+W_{ij}^2 .
\]
Here \(\|D_1\|_{\op}=o(1)\). We have
\[
          \Tr D_1=2(S+U)+o(1),\qquad
          \Tr D_1^2=\eta^2(S+U)+o(1).
\]
For the first identity use \(\sum W_{ij}=0\) and
\(\sum W_{ij}^2=k(S+U)+O(1)\) by orthogonality.
For the second, the matrix of the entrywise squares of \(G\)
has operator norm at most \(2/k\) by its row sums. Replacing
\(b\) by \(\eta D\) in that quadratic form costs \(o(1)\)
since \(\|b-\eta D\|=o(\sqrt k)\) in Frobenius norm.
Expanding the squares of \(G_{ij,uv}\), the two leading
terms are \(\sum_i(k^{-1}\sum_j D_{ij})^2=S\)
and the analogous \(U\), the others being \(O(1/k)\).
Thus the change in log prefactor is
\begin{equation}\label{eq:change}
     -\tfrac12\log\det(I+D_1)=(-1+\eta^2/4)(S+U)+o(1).
\end{equation}

\subsection{Stability of the Edgeworth term}

In \(F_3,F_4\) the coefficients are bounded and differ from
the constant ones by \(o(1)\) uniformly. Their vectors become
\(L l_p\), with \(p=(i,j)\) and \(L=(I+D_1)^{-1/2}\)
at operator distance \(o(1)\) from \(I\). For the fourth
moments use \(\sum_p|l_p|^4=O(1)\). For the cubic sum with
bounded coefficients \(c_p\), the squared tensor norm of
\(\sum c_p l_p^{\otimes3}\) is bounded, since
\[
           \sum_{p,q}|G_{p,q}|^3
               \le(2/k)\sum_{p,q}G_{p,q}^2\le4 .
\]
Applying \(L^{\otimes3}\) and perturbing the coefficients
therefore changes the tensor by \(o(1)\). Its contraction
in two indices is the vector \(\sum c_p |l_p|^2 l_p\),
of norm at most \((\sum c_p^2 |l_p|^4)^{1/2}\).
The same bound for differences shows that replacing
\(|l_p|^2\) by \(|L l_p|^2\), changing \(c_p\) and finally
applying \(L\) changes that vector by \(o(1)\). By Wick's
formula the second moment is six times the squared tensor
norm plus nine times the squared norm of the contraction.
The two corrections in \eqref{eq:BH} have therefore changed
by \(o(1)\).

At the constant table the coefficients are \(\eta/6\)
and \((6+1/\sigma^2)/24\). Direct summation gives
\(\sum_{p,q}G_{p,q}^3=2+o(1)\),
\(\sum_{p,q}G_{p,p}G_{q,q}G_{p,q}=4+o(1)\) and
\(\sum_p G_{p,p}^2=4+o(1)\). Thus the exponent in the
last factor of \eqref{eq:BH} is
\begin{equation}\label{eq:Econst}
    (6+1/\sigma^2)/2-2\eta^2/3+o(1)
                            =1/3-1/(6\sigma^2)+o(1).
\end{equation}
All evaluations at the constant table are evaluations of
analytic expressions, and need no integrality of \(d\).

\subsection{Comparison with the composition counts}

For \(z\) bounded below by a positive constant, Stirling gives
uniformly
\begin{equation}\label{eq:stirl}
 \log Z(k,kz)=k g(z)-\tfrac12\log(2\pi k z(1+z))
        +\frac{1/(1+z)-1-1/z}{12k}+O(k^{-3}).
\end{equation}
In the logarithm of \(C(\alpha,k) C(\beta,k)/Z(k^2,N)\)
the Bernoulli corrections at the constant point give
\(-1/6-1/(6\sigma^2)+o(1)\). Their variation is \(o(1)\).
The logarithmic terms give \(\log J_k\) at that point,
and their change is
\[
  -\tfrac12\sum_i
     \big(\log(1+\eta x_i+x_i^2)+\log(1+\eta y_i+y_i^2)\big)
             =(-1/2+\eta^2/4)(S+U)+o(1).
\]
Subtracting these expressions from \eqref{eq:BH}, and using
\eqref{eq:mixed}, \eqref{eq:change} and \eqref{eq:Econst},
gives \(1/2+SU/2-(S+U)/2+o(1)\) for the log ratio.
This proves \eqref{eq:Good} in the remaining regime, hence
along all sequences by extraction. The first relation of
\eqref{eq:countcap} follows by taking constant margins.

\section{A quadratic statistic with one family of margins fixed}
\label{sec:casimir}

We prove \eqref{eq:targettwo}. The statistic \(Q\) is
particularly convenient because it can be evaluated on the
tensor product before one decomposes it into irreducibles.
For broader approaches to polynomial statistics using Schur
generating functions and tensor products see
\cite[Sections 2 and 9.4]{BuG}. Here the number of factors
grows with the dimension and the degrees can be bounded,
comparable to the dimension, or much larger.

\subsection{The Casimir and its cross terms}

The representation
\[
             \bigotimes_{i=1}^k {\rm Sym}^{\alpha_i}\C^k
\]
has character \(\prod_i h_{\alpha_i}\). The irreducible of
highest weight \(\lambda\) occurs with multiplicity
\(K_{\lambda,\alpha}\) and has dimension \(s_\lambda(1^k)\).
Thus the normalized trace selects the highest weight with
law \(\mu_\alpha\). For the matrix units \(E_{pq}\) of
the complexified Lie algebra, the element
\(\sum_{p,q}E_{pq}E_{qp}\) commutes with every matrix unit
by the bracket relations. On a highest weight vector the
terms with \(p<q\) contribute \(\lambda_p-\lambda_q\)
after commutation and those with \(p>q\) vanish. The eigenvalue
is
\[
        \sum_p\lambda_p(\lambda_p+k+1-2p)
              =Q-\sum_{j=0}^{k-1}j^2-(k-1)N .
\]

On \({\rm Sym}^m\C^k\) write \(\tau_m\) for normalized trace,
and \(F_{pq}=E_{pq}-(m/k)\delta_{pq}I\). Then
\begin{equation}\label{eq:tensorcov}
 \begin{aligned}
 \tau_m F_{pq}&=0,\\
 \tau_m(F_{pq}F_{uv})&=t_m(\delta_{pv}\delta_{qu}
                              -\delta_{pq}\delta_{uv}/k),
      &t_m&=\frac{m(m+k)}{k(k+1)}.
 \end{aligned}
\end{equation}
Indeed, by conjugation invariance the bilinear form on
traceless matrices is a multiple of the trace pairing.
One can see this by diagonal conjugations and permutations,
then using \([E_{pq},E_{qp}]=E_{pp}-E_{qq}\) to recover
the form on the diagonals. Contracting gives
\(m(m+k-1)-m^2/k=(k^2-1)t_m\).

On the tensor product each matrix unit acts by the sum of
its actions on the factors. Upon expanding the Casimir we
therefore obtain
\begin{equation}\label{eq:Qmean}
     \EE_{\mu_\alpha} Q=
       \sum_{j=0}^{k-1}j^2+2(k-1)N+N^2/k+(1-1/k)\sum_i\alpha_i^2 .
\end{equation}
The centred variable has the moments under normalized trace
of the operator
\begin{equation}\label{eq:cross}
         2\sum_{i<j}Y_{ij}^*,\qquad
             Y_{ij}^*=\sum_{p,q}F_{pq}^{(i)}F_{qp}^{(j)}.
\end{equation}
Here the star labels a two-factor operator, and the superscript
in parentheses specifies the factor.

\subsection{The trace of a word}

We claim that \eqref{eq:cross} divided by \(H\) has in the
limit the moments of \(\bN(0,2)\). For the moment of order
\(l\) we will use \(V_\alpha/H=O(1)\) and the following
auxiliary assumptions. If \(d\) is bounded, we require
\(T_*=\max_i\alpha_i=o(\sqrt N)\). For \(d\to\infty\)
we require
\begin{equation}\label{eq:averagepowers}
    \sum_i\big(\alpha_i/k+(\alpha_i/k)^j\big)
                 =O_l(k(r+r^j))\qquad(1\le j\le2l+2).
\end{equation}
These conditions hold for the prescribed list. When \(r\to0\)
use \(\max_i\alpha_i=o(\sqrt N)=o(k)\), and at positive
density use \(\max_i\alpha_i=O(d)\). This latitude will
allow us to randomize the row margins.

A word of length \(l\) gives a multigraph with \(l\) edges
on the indices of its factors. Each vertex of degree one
makes the trace zero by \eqref{eq:tensorcov}. Thus there
are at most \(l\) vertices. For upper bounds it suffices to
consider a connected component, writing \(l\) also for its
length and \(v_0\) for its number of vertices. The normalized
trace factors over components.

For bounded \(d\), we have
\(\sum\alpha_i^j\ll N T_*^{j-2}\) for \(j\ge2\), since the
sum of squares is \(O(N)\). The operator norm of
\(Y_{ij}^*\) is at most \(2\alpha_i\alpha_j\).
Before symmetrization the uncentred version is a sum of
\(\alpha_i\alpha_j\) transpositions between tensor slots,
each unitary, and centring subtracts \(\alpha_i\alpha_j/k\)
times the identity. Thus after summing over the indices of
the component and normalizing by \(H^l\), its contribution
is at most
\[
   \frac{C_l}{N^l}\prod_{u} N T_*^{\deg u-2}
                 = C_l(T_*^2/N)^{l-v_0}.
\]
It vanishes for \(v_0<l\).

Consider now \(d\to\infty\). In expanding an edge with
indices \(p,q\), draw two oppositely oriented arcs, one with
colour \(p\) and one with colour \(q\). Diagonal conjugation
at each vertex shows that for each colour the number of
incoming arcs has to equal the number of outgoing arcs.
Each colour occurs at least twice, so there are at most
\(l\) colours and \(O_l(k^l)\) assignments.

At a vertex of degree \(j\) in the factor of degree \(m\),
a trace of a product of \(j\) operators \(F\) is
\begin{equation}\label{eq:word}
                      O_j\big(m/k+(m/k)^j\big).
\end{equation}
For a proof use the monomial basis, in which
\(E_{pq}=x_p\partial_{x_q}\). Each product of \(E\)'s starts
with one occupation number and subsequent factors are at most
occupation numbers plus \(j\). For uniformly distributed
occupations \((n_1,\ldots,n_k)\) summing to \(m\), differentiation
of the product of geometric series gives
\[
       \EE\prod_i(n_i)_{h_i}
              =(m)_h\frac{\prod_i h_i!}{k^{\overline h}},
         \qquad h=\sum_i h_i,\quad
          k^{\overline h}=k(k+1)\cdots(k+h-1).
\]
Expanding the powers in factorials proves \eqref{eq:word},
also after inserting any scalar parts of the \(F\)'s.

Summing over the factor indices with \eqref{eq:averagepowers}
gives an upper bound for the normalized component of
\[
         C_l\,\frac{k^l\prod_{u} k(r+r^{\deg u})}
                           {k^{2l}(r(1+r))^l}.
\]
It is \(O_l(k^{v_0-l})\) for \(r\) bounded below and
\(O_l(d^{v_0-l})\) for \(r\le1\). Again only
components of degree two at every vertex can remain.

A connected graph of degree two is a cycle of length \(s\ge2\),
allowing a double edge. For fixed factor indices its trace
equals
\[
                    (k^2-1)\prod_{i\text{ on the cycle}} t_{\alpha_i}
\]
by \eqref{eq:tensorcov}. For example, take a trace-orthonormal
basis of Hermitian matrices. Contraction around the cycle
gives the trace of the \(s\)-th power of the projection onto
the traceless subspace. For both ranges of \(d\),
\[
        \sum t_{\alpha_i}\sim k\sigma^2,\qquad
        \sum t_{\alpha_i}^2=o((k\sigma^2)^2).
\]
For the first use \(V_\alpha=O(H)\). For the second use
\eqref{eq:averagepowers} when \(d\to\infty\) and
\(\sum\alpha_i^2=O(N)\), \(T_*=o(\sqrt N)\) when \(d\)
is bounded. For \(l=2\) the available fourth powers suffice.
The normalized cycle contributes \(O_l(k^{2-s})\). For a
double edge, including the factor two in \eqref{eq:cross}
twice and summing over unordered pairs, the contribution is
\[
          \frac{4(k^2-1)}{H^2}\sum_{i<j}t_{\alpha_i}t_{\alpha_j}
                                               \longrightarrow 2.
\]
Requiring disjoint vertices on different double edges costs
\(o(1)\), by the bound on \(\sum t_{\alpha_i}^2\). The
pairings give precisely the stated Gaussian moments.

\subsection{Removing the row constraints}

Under the uniform law with total \(N\), the row sums are
aggregates of a uniform composition into \(k^2\) parts. Thus
\begin{equation}\label{eq:factorial}
       \EE\prod_i(\alpha_i)_{h_i}
          =(N)_h\,\frac{\prod_i k^{\overline{h_i}}}
                              {(k^2)^{\overline h}} .
\end{equation}
Using \((x)_2^2=(x)_4+4(x)_3+2(x)_2\), this gives
\begin{equation}\label{eq:mix}
 \begin{aligned}
 \EE V_\alpha&=\frac{N(k-1)(k^2+N)}{k(k^2+1)},\\
 \Var V_\alpha&=\frac{2 N k (N-1)(N+k^2)(k-1)(k+1)(N+k^2+1)}
                         {(k^2+1)^2(k^2+2)(k^2+3)} .
 \end{aligned}
\end{equation}
Consequently \(V_\alpha/H\to1\) in probability.
If \(d\to\infty\), the ratios in \eqref{eq:averagepowers}
are bounded in probability by \eqref{eq:factorial}. For bounded
\(d\) the same formula gives
\(\EE\sum\alpha_i^4=O(N)\), so that \(T_*/\sqrt N\to0\)
in probability.
For each fixed order, restrict these ratios and \(V_\alpha/H\)
to a large fixed bound, or for bounded \(d\) also impose
\(T_*\le N^{1/3}\) at cost \(o(1)\) in probability. Then use the uniform moment estimates
just proved. This gives convergence in probability of each
conditional centred moment. From every subsequence one can
extract a further subsequence on which all these moments
converge almost surely. The normal law is determined by its
moments, so conditional convergence in distribution follows
on this subsequence and mixing against bounded continuous
tests is valid.

The change in centre from \eqref{eq:Qmean} to the expectation
under \(\mu_N\), divided by \(H\), is
\((1-1/k)(V_\alpha-\EE V_\alpha)/H\). In the mixture it
is negligible in probability. For prescribed row sums it is
\(S-1+o(1)\). This proves \eqref{eq:targettwo} and finishes
the proof of Theorem~\ref{thm:likelihood}.

\section{Replacing equalities by upper bounds}\label{sec:slack}

Fix a positive integer \(d\) and put \(N=kd\). For the model
with margins at most \(d\), write \(s_i=d-\alpha_i\),
\(t_i=d-\beta_i\), and \(\ell=\sum s_i=\sum t_i\).
The missing mass \(\ell\) will affect the first mode.
We prove the second estimate of \eqref{eq:countcap} and show
that
\begin{equation}\label{eq:deficits}
        \ell/A=1+a+o_{\PP}(1),\qquad S+U=o_{\PP}(1)
\end{equation}
where the dispersions are evaluated at the actual total.
Throughout, \(a^2=d/(k+d)\).

\subsection{Sparse tables}

First suppose \(d=o(k)\). We show that
\(\ell\le D\sqrt N\) except on a set of exponentially small
probability in \(\sqrt N\), for a sufficiently large constant
\(D\). The number of all tables of sum at most \(N\) with
at most \(N/2\) nonzero cells is at most
\[
          E=e^{O(N)}(k^2/N)^{N/2}=o(e^{-C N} T_=)
\]
for each fixed \(C\). Choose the cells and then their sizes
by composition. For the comparison use the identity cycle
term in \eqref{eq:colour}, which gives
\(T_=\ge N!/(d!)^{2k}\ge(k/(ed))^N\).

For prescribed deficit lists with \(\ell>0\), fix a deficient row
\(i\) and a deficient column \(j\). Choose a positive cell
\((u,v)\) outside this row and column, remove one unit there
and add one unit at each of \((u,j),(i,v)\). There are at least
\(N/3\) choices on the tables with more than \(N/2\)
positive cells, since at most \(2d\) are excluded. There are
at most \(d^2\) choices for the reverse operation. Iterating
this comparison gives an upper bound
\((3d^2/N)^\ell T_=+2E\) for the count with those deficits.
There are at most \(\binom{k+\ell-1}{\ell}^2\) pairs of lists.
For \(\ell>D\sqrt N\), \(3e^2(d/k)(1+k/\ell)^2<1/2\)
if \(D\) is sufficiently large. The total number of pairs of
lists is \(e^{O(N)}\), so the error involving \(E\) remains
negligible. This proves the claimed localization.

For \(\ell\le D\sqrt N\) the variance sum for each list is at most
\(d\ell=o(N)\). Formula \eqref{eq:Good} applies uniformly at
the new total \(N-\ell\). It gives
\begin{equation}\label{eq:slackratio}
 \frac{T(d\one-s,d\one-t)}{T_=}
 =(1+o(1))\frac{(k^2+N-1)_\ell}{(N)_\ell}
                \prod_i b_{s_i} b_{t_i},\qquad
                   b_j=\frac{(d)_j}{(k+d-1)_j}.
\end{equation}
The first quotient on the right is
\(a^{-2\ell}\exp(\ell^2/(2N)+o(1))\) by expanding its
logarithm, using \(N/k^2\to0\).

Put \(w_j=a^{-j} b_j\) for \(0\le j\le d\), zero otherwise,
and \(W=\sum w_j\). Take two independent lists of \(k\)
independent variables of probabilities \(w_j/W\). Each
variable has mean and variance asymptotic to \(a\), and fixed
positive integer moments \(O(a)\), since \(w_1=a(1+O(1/k))\)
and \(w_{j+1}/w_j\le a(1+O(1/k))\) for \(j<d\).
The probability the sums agree is
\((1+o(1))/\sqrt{4\pi k a}\). Indeed for the characteristic
function \(f\), the atoms at zero and one give
\(|f(t)|^2\le1-ca(1-\cos t)\), while
\(|f(t)|^2=1-\Var(X)t^2+O(a|t|^3)\) at zero for one
variable \(X\). Integrate \(|f|^{2k}\) on the circle and
use \(ka\sim\sqrt N\). Integrating \(|f|^k\) shows that the
largest atom of either sum is \(O((ka)^{-1/2})\).
Thus, conditioned on equality, each list has law dominated
by a constant times its original law. In particular
\(\ell/\sqrt N\to1\) in probability.

On the localized region the weight \(\exp(\ell^2/(2N))\)
is bounded and converges to \(e^{1/2}\) in conditional
probability. By \eqref{eq:slackratio} the law of the two
deficit lists has total variation distance \(o(1)\) from the
law just constructed with equal sums. Moreover,
\[
                     T_{\le}/T_=\sim
                           e^{1/2} W^{2k}/\sqrt{4\pi k a}.
\]
We need \(W\) to accuracy \(o(1/k)\).
At \(j=1\) the difference from \(a\) is \(O(a/k)\), and
at \(j=2\) we have
\(w_2-a^2=-a^2/d+O(a^2/k)=-(1+o(1))/k\),
also when \(d=1\). For \(3\le j\le d\) write
\[
             \frac{w_j}{a^j}=
             \prod_{l=0}^{j-1}\frac{1-l/d}{1-(l+1)/(k+d)} .
\]
Each factor is at most \(1+O(1/k)\) and differs from one
by \(O((l+1)/d)\). Thus \(|w_j-a^j|\ll j^2 a^j/d\),
also for \(j>d\). The sum of these errors is
\(O(a^3/d)=o(1/k)\). We obtain
\(W=(1-a)^{-1}-1/k+o(1/k)\), proving \eqref{eq:countcap}
and \eqref{eq:deficits} for \(d=o(k)\).
For instance, at \(d=1\) the capped tables are partial
permutations and we obtain
\[
      \frac{T_{\le}(k,1)}{k!}
          =\sum_{\ell=0}^k\frac{(k)_\ell}{(\ell!)^2}
                   \sim \frac{e^{2\sqrt k-1/2}}{\sqrt{4\pi\sqrt k}} .
\]

\subsection{Positive density}

Suppose \(d/k\) bounded below. Let the independent reference
table have margins \(R,C'\). Independently add two lists
\(s,t\) of independent geometric variables of ratio \(a\).
Condition on
\(R+s=C'+t=d\one\). Every valid table has the same
unnormalized probability since the exponent of \(a\) is
\(2\sum R_i+\sum s_i+\sum t_i=2kd\). Begin by imposing only
\(\sum s_i=\sum t_i\). This has probability asymptotic to
\((4\pi k\tau^2)^{-1/2}\), where
\[
             \tau^2=\frac a{(1-a)^2},\qquad
             \kappa=\frac{\tau^2}{\sigma^2}=\frac{(1+a)^2}a .
\]
Indeed the probability is the average of
\((1+4\tau^2\sin^2(u/2))^{-k}\) over the circle.
Rescale by \(\tau\sqrt k\) and dominate by
\((1+c x^2/k)^{-k}\). The same estimate at half the power
bounds the maximum atom of one sum. As before each conditioned
list is dominated by a constant times its original law.

Here \(\kappa\) is bounded and the standardized geometric
variables have bounded moments of each fixed order. With
conditional probability tending to one, all deficits are
at most \(d\). Also
\[
        h=\frac{\ell}{k\sigma}=1+a+o_{\PP}(1),\qquad
        \frac{\sum(s_i-\bar s)^2+\sum(t_i-\bar t)^2}{k\sigma^2}
                               =2\kappa+o_{\PP}(1).
\]
These follow by the laws of large numbers and, for the maximum,
a fourth moment bound and \(d/\sigma\gg k\). In particular
\eqref{eq:conditions} holds with high probability in the
sense of these bounds and \(S+U=O_{\PP}(1/k)\).

For fixed lists with bounded \(h\) and the displayed variance
ratio bounded, put
\[
      p(s,t)=\PP\{R=d\one-s,\ C'=d\one-t\}.
\]
Uniformly for valid lists in this range,
\begin{align}
  p(s,t)=J_k\exp\bigg(&\frac13-\frac1{6\sigma^2}
                  +\eta h-\frac{h^2}2 \notag\\
   &-\frac{\sum(s_i-\bar s)^2+\sum(t_i-\bar t)^2}{2k\sigma^2}
                                      +o(1)\bigg).     \label{eq:densep}
\end{align}
To check this, use \eqref{eq:Good} with density
\(r'=r-h\sigma/k\). The common table weight is
\((1-a^2)^{k^2}a^{2(N-\ell)}\). Multiplying it by
\(\exp(k^2g(r'))\) gives \(\exp(-h^2/2+o(1))\)
since \(g'(r)=-2\log a\). Replacing \(\sigma\) in
\eqref{eq:massJ} by \(\sqrt{r'(1+r')}\) gives the log
increment \(\eta h+o(1)\).
The quadratic entropy costs in \eqref{eq:stirl} give
the variance term in \eqref{eq:densep}. The normalized
deviations at each coordinate are \(O(k^{-1/2})\), and
their squared sum is \(O(1/k)\), so higher orders there are
\(o(1)\) after multiplication by \(k\). The remaining
terms give \eqref{eq:Econst}.

For arbitrary lists, including invalid ones with \(p=0\),
we need \(p(s,t)\ll J_k\). Here is a bound we will also
use for the real moments. By Fourier inversion \(p\) is at
most the integral with normalized circle measures of
\[
     \prod_{ij}(1+4\sigma^2\sin^2((x_i-y_j)/2))^{-1/2}.
\]
With \(\theta=(x,y)\), this product is bounded by
\begin{equation}\label{eq:complete}
           F(\theta)=\prod_{i<j}
               (1+4\sigma^2\sin^2((\theta_i-\theta_j)/2))^{-1/4}.
\end{equation}
Indeed, put \(b_x=(a^j\sum_i e^{ijx_i}/\sqrt j)_{j\ge1}\)
and similarly \(b_y\). After adding \(k^2\log(1+r)\)
to both logarithms, the inequality is
\(\Re\langle b_x,b_y\rangle\le\|(b_x+b_y)/2\|^2\).
Lemma~\ref{lem:concentration} below bounds the integral
of \(F\) by \(O(J_k)\). Its proof uses only a circle integral
and is independent of the counting results.

By this uniform bound, \eqref{eq:densep} holds in the mean
after division by \(J_k\), with the two statistics replaced
by their typical values. As a result the final joint law of
the deficits has total variation distance \(o(1)\) from the
two geometric lists conditioned just on equality of sums.
This proves \eqref{eq:deficits} in this regime. Dividing the
probability of the two completed margin constraints by the
probability of the constant margins on the original table
gives
\[
 \frac{T_{\le}}{T_=}\sim
 \frac{(1-a)^{-2k}}{\sqrt{4\pi k\tau^2}}\,
           \exp\big(\eta(1+a)-(1+a)^2/2-\kappa\big).
\]
The exponent is \(-3/2-a+a^2/2\).
This is \eqref{eq:countcap}, completing Theorem~\ref{thm:count}.

\subsection{A local limit for the missing mass}

We retain the fluctuations in \eqref{eq:deficits}. In both
ranges let \(S_k\) be the sum of the \(k\) independent
deficits of one reference list before conditioning on equality
of the sums. With \(\ell_0,\ell_1\) from \eqref{eq:spare},
uniformly in integers \(l\),
\begin{equation}\label{eq:onesum}
       \sqrt2\ell_1\PP(S_k=l)
          =(2\pi)^{-1/2}\exp(-(l-\ell_0)^2/(4\ell_1^2))+o(1).
\end{equation}
For positive density the mean and variance are exactly
\(\ell_0,2\ell_1^2\). After centring, Fourier inversion at
scale \(1/(\tau\sqrt k)\) gives the normal integral. The
third absolute centred moment per variable is \(O(\tau^3)\),
and the modulus after scaling is bounded by
\((1+c x^2/k)^{-k/2}\), which has an integrable majorant
for large \(k\). In the sparse range the mean of \(S_k\)
is \(\ell_0+O(1)\) by the comparison of \(w_j\) and \(a^j\)
above, which also holds after summation with weight \(j\).
The variance is asymptotic to \(ka\sim2\ell_1^2\). The
third moment bound and the Gaussian majorant from the atoms
at zero and one give \eqref{eq:onesum} in this case as well.
In either proof the Fourier error in absolute integral tends to
zero, giving uniformity in \(l\).

Under equality of sums, square the masses in \eqref{eq:onesum}
and divide by the probability of equality, asymptotic to
\(1/(\sqrt{8\pi}\ell_1)\). This gives the asserted local limit
for the reference law. Its transfer to the true law requires
one more check since a small error in total variation alone
would not suffice.

In the sparse case the ratio on \(\ell\le D\sqrt N\)
is uniformly \((1+o(1))\exp(\ell^2/(2N)-1/2)\), bounded
there and tending to one when
\(|\ell-\ell_0|=O(\ell_1)\). The excluded probability
is \(o(1/\ell_1)\). At positive density the ratio of the
laws of the lists is bounded by the Fourier estimate for
\(p(s,t)\), divided by its mean under equality. Given a
central sum \(l\), the law of either half of one list is
bounded as a measure by a constant times its unconditioned
law. Indeed \(\PP(S_k=l)\gg1/\ell_1\), and the maximum
mass for the other half is \(O(1/\ell_1)\) by the same
Fourier bound. Applying the moment and maximum estimates
separately on the two halves gives the same concentration of
the empirical variance and the same validity of the lists
as before. Thus \eqref{eq:densep} gives a ratio tending to
one in conditional probability and hence in conditional mean.
In both ranges this proves the local limit in
Theorem~\ref{thm:joint}(d), by the bounded ratios off the
central range and \eqref{eq:onesum}. It also proves
\eqref{eq:deficits} and the margin conditions with high
probability given any central sum.

\section{Particles of the independent table}\label{sec:meixner}

We return to the independent reference law and the parameters
in \eqref{eq:centres}. Throughout the proof of the joint
limits \(N,k\to\infty\). In particular \(ka\to\infty\)
by \((ka)^{-2}=1/N+1/k^2\), and \(A\to\infty\). RSK and the dimension formula give
\[
  \PP_{\ind}(\lambda)=(1-a^2)^{k^2} a^{2|\lambda|}s_\lambda(1^k)^2,
       \qquad
  s_\lambda(1^k)=\prod_{i<j}\frac{n_i-n_j}{j-i}.
\]
Thus the particle positions have the Meixner orthogonal
polynomial ensemble with weight \(a^{2n}\), as in the
geometric last passage model of \cite{Joh}. We give two
representations of its kernel. The first exhibits both
a recurrence near the moving index and a differential
operator limit in the bulk. The second will be used at
the Airy edges.

\subsection{An orthonormal basis}

Identify \(\ell^2(\Z_{\ge0})\) with the Hardy space of the
unit disk by power series. Define
\begin{equation}\label{eq:basis}
 \varphi_j(z)=\frac{\sqrt{1-a^2}}{1-a z}
             \left(\frac{z-a}{1-a z}\right)^j,\qquad j\ge0,
 \qquad \varphi_j(n)=[z^n]\varphi_j(z).
\end{equation}
The index in parentheses will always be written as an integer
site when it denotes a coefficient. These functions form an
orthonormal basis. Indeed the squared modulus of the prefactor
on the unit circle is the derivative of the transformed
angle under \(z\mapsto(z-a)/(1-a z)\), and the inverse
weighted composition operator uses the parameter \(-a\).
Expanding gives
\begin{equation}\label{eq:meix}
     \varphi_j(n)=\sqrt{1-a^2}(-a)^j a^n
            \sum_{l\ge0}\binom jl\binom nl(1-a^{-2})^l .
\end{equation}
For instance, write
\((z-a)/(1-a z)=-a+(1-a^2)z/(1-a z)\)
before extracting the coefficient. The span of the first
\(k\) functions consists of the sequences \(a^n\) times a
polynomial of degree at most \(k-1\).
Write \(P\) for the projection onto this span. The squared
evaluation determinant is proportional to the squared
Vandermonde times the product of the weights. Cauchy--Binet
therefore gives, for bounded diagonal \(V\),
\begin{equation}\label{eq:detV}
       \EE_{\ind}\prod_i V(n_i)
               =\det(P V P|_{\operatorname{im}P}).
\end{equation}
Taking \(V=I+\diag(v_n)\) and expanding in the \(v_n\)
identifies the correlation kernel as \(P\).

Multiplication by the site \(n\) is represented in the basis
\eqref{eq:basis} by the recurrence
\begin{equation}\label{eq:Jacobi}
 n\varphi_j=\sigma j\varphi_{j-1}+((1+2r)j+r)\varphi_j
                                      +\sigma(j+1)\varphi_{j+1}.
\end{equation}
This follows by applying \(z\,d/dz\) to \eqref{eq:basis}.
In particular the expectation of the sum of any polynomial
in \(D(n_i)\) is the sum of the first \(k\) diagonal entries
of that polynomial in the translated and rescaled matrix
\eqref{eq:Jacobi}. Conversely, by the inverse transform,
in the site basis \(P\) is the spectral projection below
\(k\) of the nonnegative operator \(\bJ\) with entries
\begin{equation}\label{eq:dualJ}
      \bJ_{nn}=(1+2r)n+r,\qquad
          \bJ_{n,n+1}=\bJ_{n+1,n}=-\sigma(n+1).
\end{equation}
All other entries vanish. The operator is defined by the
unitary diagonalization with eigenvalues \(j\) on
\(\varphi_j\).

\subsection{Two consequences of the recurrence}

In the basis \eqref{eq:basis} the matrix of \(D\) near the
index \(k\) converges entrywise at every fixed offset to
the two-sided Laurent matrix of symbol \(w+w^{-1}\).
Indeed \(\sigma/A=1/k\) and \((1+2r)/A\to0\).
For a polynomial \(p=\sum_{j=1}^l t_j p_j\), its composition
with this symbol is \(\sum t_j(w^j+w^{-j})\).
The central limit theorem of Breuer and Duits
\cite[Corollary 2.2, pp.~6--7]{BD} thus gives
\[
                 \sum t_j Y_j\ \toLaw\
                              \bN\left(0,\sum j t_j^2\right).
\]
Here the ensembles are orthogonal polynomial ensembles
with a varying measure, the band width is fixed and the
right limit is bounded. The definition of right limit in
that result allows the original matrices to be unbounded.
This proves the joint assertion for the modes before imposing
constraints.

The same right limit gives, for every fixed integer \(j\),
\begin{equation}\label{eq:seat}
        \sum_{n\ge0}|\varphi_{k+j}(n)|^2\,\delta_{D(n)}
             \ \toLaw\ \operatorname{law}(2\cos\Theta),
                    \qquad \Theta\ \text{uniform on }[0,2\pi].
\end{equation}
Each moment only involves recurrence coefficients within a
bounded distance of \(k+j\), and the limiting moments determine
the compactly supported law. In particular these basis vectors
put vanishing mass in a shrinking neighbourhood of any one
point, or in the two regions beyond \(2-o(1)\) and below
\(-2+o(1)\). This fact will separate all the local observations
from the modes.

\section{Particles and holes at the two ends}\label{sec:edges}

\subsection{Two symbols from one projection}

The range of \(P\) in the Hardy space is the orthogonal
complement of the multiples of
\[
           b(z)=\left(\frac{z-a}{1-az}\right)^k .
\]
This follows either from \eqref{eq:basis} or by evaluating
the first \(k\) derivatives at \(a\), starting with order
zero. Write \([f]_l\) for the Laurent coefficient at \(z^l\)
on the unit circle. Use the two symbols
\begin{equation}\label{eq:Jpair}
     J_+(z)=\frac{(1-a/z)^k}{(1-a z)^k},\qquad
     J_-(z)=\frac{(1+a z)^k}{(1+a/z)^k}.
\end{equation}
Since multiplication by \(b\) is unitary on the circle, the
projection kernel \(P(n,m)\) is
\(\sum_{h\ge1}[b]_{n+h}[b]_{m+h}\).
Indeed the complementary kernel uses the columns \(b(z)z^j\)
for \(j\ge0\), while all integer shifts give the identity.
Using \(b=z^k J_+\), the kernel in coordinates \(l=n-k\)
is therefore
\begin{equation}\label{eq:Ksum}
       K(l,l')=\sum_{h\ge1} [J_+]_{l+h}[J_+]_{l'+h}.
\end{equation}
The holes form a determinantal process of kernel \(I-P\),
by inclusion and exclusion on any finite set of sites.
Since \(b(-1/z)=(-1)^k z^{-k}J_-(z)\), the complementary
kernel has the same representation with \(J_-\) in place
of \(J_+\) and \(l=k-1-n\), up to a sign \((-1)^{n+m}\)
which cancels from every minor. These formulas are instances
of the Schur measure kernel \cite[Section 2]{Oko}.
In the two coordinates the upper positions are respectively
\(\lambda_i-i\) and \(\lambda'_i-i\), since the holes
in increasing order are \(k+i-1-\lambda'_i\).

\subsection{Uniform Airy estimates}

Put \(m_\pm=2ka/(1\mp a)\) and use \(B_\pm\) from
\eqref{eq:centres}. For the plus sign always, and for
the minus sign when \(\rho\to\infty\), we have, for
fixed \(s_0\) and \(l\ge m_\pm+B_\pm s_0\),
\begin{align}
  |[J_\pm]_l|&\le C_{s_0} B_\pm^{-1}e^{-(l-m_\pm)/B_\pm},
                                                       \label{eq:airybd}\\
       B_\pm[J_\pm]_l&\longrightarrow\Ai(s)
                    \quad\text{if }(l-m_\pm)/B_\pm\to s .
                                                       \label{eq:airylim}
\end{align}
We give details because \(1-a\) may tend to zero without
any restriction in the upper edge calculation. We will
also need that calculation with a nonintegral power.

For \(J_+\) write \(m=m_+\), \(B=B_+\), \(h=1-a\).
For \(|t|\le c h\) the logarithmic series gives
\[
      \log J_+(e^t)=m t+B^3t^3/3+O(ka|t|^5/h^5).
\]
Since \(Bh\to\infty\), the circle of radius \(e^{1/B}\)
is in the annulus of convergence. On this circle
the log modulus minus its value at angle zero is, with
\(u=1-\cos\phi\), \(c(v)=2v/(1-v)^2\),
\begin{equation}\label{eq:drop}
  \frac k2\log\frac{1+c(ae^{-1/B})u}{1+c(ae^{1/B})u}
       \le -c_1(ka)^{2/3}\min(1,\phi^2/h^2).
\end{equation}
Indeed the difference of the two coefficients in the
denominator and numerator is comparable to \(a/(Bh^3)\),
and the denominator is at most \(1+C a u/h^2\).
On \(|\phi|\le h\) this gives an integrable Gaussian bound
in \(B\phi\). The limit integral for the coefficient after
scaling is
\[
      \frac1{2\pi i}\int_{1-i\infty}^{1+i\infty}
                          \exp(t^3/3-st)\dd t=\Ai(s).
\]
The bound at \(\phi=0\) after inserting \(z^{-l}\) is
\(O(e^{-(l-m)/B})\).

If \(a\le1/2\), the rest of the circle is negligible directly
by \eqref{eq:drop}. Otherwise we must also recover the small
factor \(1/B\) in its length estimate. Integrate \(z^kJ_+(z)\)
by parts in the angle against frequency \(l+k\) on the two
outer arcs. For \(z=e^{1/B+i\phi}\),
\[
 \left|\partial_\phi\log\frac{z-a}{1-az}\right|
                =\left|\frac{iz(1-a^2)}{(z-a)(1-az)}\right|
                 \ll\frac h{h^2+\phi^2}.
\]
Thus, including the boundary terms, their contribution is
\[
       \ll_{s_0}\frac{1+k}{l+k} e^{-c_2 k^{2/3}}e^{-(l-m)/B}
                   =o(B^{-1})e^{-(l-m)/B},
\]
since \(l+k\gg k/h\). This proves the upper estimates.
The argument holds unchanged for positive real \(k\to\infty\)
when the powers in \(J_+\) are defined by the logarithmic
series. On each outer arc take the continuous branch of
\(z^k\) separately and retain both endpoints.

For \(J_-\) we have \(ka(1-a)\to\infty\) in the stated
regime. For \(|t|\le c\),
\[
 \log J_-(e^t)=m_- t+B_-^3t^3/3+O(ka(1-a)|t|^5).
\]
Indeed the logarithm per factor vanishes at \(a=0\) and
reduces to \(t\) at \(a=1\), with analytic dependence on
a neighbourhood of the whole real parameter interval for
small \(t\). The circle of radius \(e^{1/B_-}\) is admissible
even if it passes beyond \(1/a\), since the numerator is a
polynomial. The ratio of moduli to the value at zero angle,
raised to \(2/k\), equals
\[
       \frac{1-v(ae^{1/B_-})u}{1-v(ae^{-1/B_-})u},
                     \qquad v(b)=2b/(1+b)^2 .
\]
By subtraction the first \(v\) exceeds the second by an
amount comparable to \(a(1-a)/B_-\). Thus the ratio of
the original moduli is at most \(\exp(-c_3 B_-^2\phi^2)\).
The same Airy integral proves \eqref{eq:airybd}
and \eqref{eq:airylim}.

Using \eqref{eq:Ksum}, the kernel after multiplication by the
scale converges to \eqref{eq:airykernel} by Riemann summation.
The diagonal in scaled coordinates is bounded by \(C e^{-2s}\)
on each right half-line \(s\ge s_0\). The Fredholm series
for joint counts converge by the bound on minors by products
of diagonals. The shifts of one site in the hole coordinates
are negligible since \(B_-\to\infty\). This proves the
individual Airy limits and convergence of the expected
counts in those windows.

\subsection{The lower end at the lattice scale and beyond}

When \(\rho\to\gamma\in(0,\infty)\), \eqref{eq:dualJ} divided
by \(\sigma\) has diagonal \((a+a^{-1})n+a\) and adjacent
entries \(-(n+1)\). It converges locally to the Jacobi matrix
of multiplication by \(x\) on the ordinary Laguerre polynomials
\(L_n\) with weight \(e^{-x}\). For each finitely supported
vector the spectral measures converge by moments, since
the matrices are tridiagonal and the limiting measure is a
polynomial times \(e^{-x}\dd x\) on \(x\ge0\). This measure
is determined by its moments and has no atom at \(\gamma\).
Projecting below \(k/\sigma\) and polarizing gives
\eqref{eq:lag}. This limit is the special case with Laguerre
parameter one of the Meixner limit of Borodin and Olshanski
\cite[Theorem 6.2]{BOl}, because \(k(1-a^2)=a\rho\to\gamma\).

If \(\rho\to0\), then for \(n\rho\to x\) and \(j/k\to u\)
in \([0,1]\), the sum in \eqref{eq:meix} tends to
\(J_0(2\sqrt{xu})\). Indeed
\(nj(1-a^2)/a^2\to xu\), and the terms are bounded on
compact sets by \(C^l/(l!)^2\). Also \(a^{n+j}\to1\).
Since \(k(1-a^2)/\rho\to1\), summing the products of
coefficients over \(j<k\) gives
\(P(n,m)/\rho\to K_{\rm Bes}(x,y)\) when \(m\rho\to y\).
The convergence is locally uniform in the rescaled sites,
and the Fredholm series pass to the limit on bounded sets.

These lower limits give arbitrarily many points as the initial
segment grows. For \eqref{eq:lag} the limiting projection
has infinite rank, and for \eqref{eq:bessel} the integral of
the diagonal diverges, as is seen by keeping
\(0<t<c/x\) for large \(x\) and small \(c\).
The variance of each count is at most its expectation,
by the determinantal formula. The analogous fact at the
Airy end follows from the Airy kernel, whose diagonal is
\(\int_x^\infty\Ai(t)^2\dd t\) and is bounded below for
\(x\le0\). These observations justify passage from counts
to successive extreme positions. Finally, subtracting \(j\)
from every part when \(\lambda_k\ge j\) leaves the dimension
unchanged. Hence the independent law satisfies
\[
                 \PP_{\ind}(\lambda_k\ge j)=a^{2kj}.
\]
When \(\rho\) is bounded, \(2k\log a\sim-\rho\), giving
the two claimed laws for the first occupied position.

\section{Interior windows at two mesh sizes}\label{sec:interior}

Fix \(x\in(-2,2)\) and \(n_*=\lfloor M_0+Ax\rfloor\).
We use the spectral representation \eqref{eq:dualJ} in both
limits. In the first the spacing of the sites remains visible.
In the second the local equation tends to a differential
equation and we will need control of the kernel on the
shrinking mesh.

\subsection{Bounded \(\sigma\)}

Near \(n_*\), the tridiagonal matrix
\((\bJ-k)/(\sigma n_*)\) has adjacent entries tending to
\(-1\). Its diagonal at any fixed offset equals
\[
           \eta-\frac{\eta^2-4}{\eta+x}+o(1)
                          =\frac{\eta x+4}{\eta+x}+o(1).
\]
Here \(n_*\asymp k\) and \((1+\eta)/n_*=o(1)\), including
when \(\sigma\to0\), since \(A\to\infty\).
At \(\eta\to\eta_0\in(2,\infty]\) the limiting Laurent
matrix has symbol \(2\cos\phi-2\cos t\) with \(\phi\)
as in \eqref{eq:sined}. Its spectral measures for finitely
supported vectors have no atom at zero. The same moment
argument as for \eqref{eq:lag}, now around \(n_*\), gives
the projection onto the region \(|t|<\phi\) in the Fourier
representation. Its Fourier coefficients are precisely
\eqref{eq:sined}.

\subsection{Diverging \(\sigma\)}

For \(\sigma\to\infty\) embed the site space isometrically
in \(L^2(\R)\), taking the value \(\sqrt\sigma f_n\) on
the cell of length \(1/\sigma\) starting at
\((n-n_*)/\sigma\), zero elsewhere. The left end of the
covered half-line tends to \(-\infty\). Extend
\(\bJ/k\) by zero on the orthogonal complement of this
space. We claim that its strong resolvent limit is
\begin{equation}\label{eq:laplace}
          \mathcal L=-(2+x)\frac{d^2}{du^2}+(2+x)/4 .
\end{equation}
Indeed, for finitely supported sequences,
\begin{equation}\label{eq:dirichlet}
 \langle f,\bJ f\rangle=
   \sum_{n\ge0}\sigma(n+1)|f_{n+1}-f_n|^2
       +\sum_{n\ge0}\big(\sigma(\eta-2)n+r-\sigma\big)|f_n|^2 .
\end{equation}
The formula also holds for finite linear combinations of
\(\varphi_j\) by their exponential decay at fixed parameters.
Sample a smooth compactly supported test function at the left
ends of cells, with the normalization just specified.
On the support,
\(n/(k\sigma)\to 2+x\) and
\(\sigma^2(\eta-2)=1/(\eta+2)\to1/4\).
The difference part of \(\bJ/k\) at \(n\) is
\[
    -\frac{\sigma n}k(f_{n+1}-2f_n+f_{n-1})
                      -\frac{\sigma}k(f_{n+1}-f_n).
\]
Taylor expansion gives norm convergence of the samples and
of their images to the test function and its image under
\(\mathcal L\). Since the tests form a core for
\(\mathcal L\), their images under \(\mathcal L\pm i\)
are dense. Applying the bounded resolvents to those images
proves the claim.

The spectral projection below one now converges strongly.
For example, bounded continuous functions vanishing at
infinity can be approximated uniformly by polynomials without
constant term in the two resolvents. Sandwich the projection
on the nonnegative spectrum by such functions, using the
absence of an atom at one for \(\mathcal L\). Weak convergence
of the projections and convergence of the norms on each
vector imply strong convergence. The extra projection on
the orthogonal complement of the cells tends strongly to
zero. By Fourier transform \eqref{eq:laplace} gives the
interval \(|\xi|<\kappa\), with kernel \eqref{eq:sinec}.

To obtain convergence of the point processes we upgrade this
to local convergence of kernels. For a unit vector \(f\)
in the image of \(P\), \(\langle f,\bJ f\rangle\le k\),
and \(r-\sigma\ge-1/2\). On any compact window in the
rescaled variable, \(n\asymp k\sigma\). By
\eqref{eq:dirichlet} the sum of
\(\sigma^2|f_{n+1}-f_n|^2\) there is bounded. Consequently
\[
       |f_n|\ll1/\sqrt\sigma,\qquad
       |f_n-f_m|\ll\sqrt{|n-m|}/\sigma .
\]
For the first bound compare to one of the \(O(\sigma)\)
sites in a slightly larger window where the bound follows
from the unit norm, and use the second bound. Taking the
supremum over \(f\) bounds the row norms of \(P\) and their
differences. Since \(P=P^2\), the embedded kernels
\(\sigma P(n,m)\) are locally bounded and equicontinuous up
to a vanishing mesh error. Every subsequential local uniform
limit is identified by the weak operator limit already proved.
This yields local uniform convergence to \eqref{eq:sinec}.
The bounded diagonals give convergence of the Fredholm series
on compact windows, including convergence of expected counts.

\section{Separating local counts from polynomial statistics}
\label{sec:independence}

Consider any fixed finite collection of windows from
Theorem~\ref{thm:joint}. At an Airy edge allow the entire
half-line beyond a fixed rescaled threshold. At a lower
edge of type \eqref{eq:lag} or \eqref{eq:bessel} allow an
initial segment of fixed rescaled size. Group all windows
at the same centre together. Denote by \(E\) the union of
the corresponding sets of sites, and by \(\one_I\) the
coordinate projection onto a set \(I\) of sites. We use
\(\|\cdot\|_1,\|\cdot\|_2\) for the trace and Hilbert--Schmidt
norms of operators, respectively.

Each interior group has \(D\)-diameter \(o(1)\).
The two edge groups lie in
\([2-o(1),\infty)\) and \((-\infty,-2+o(1)]\) in
the \(D\) coordinate. Indeed \(B_+/A\to0\) and
\(B_-/A\to0\) when the lower edge is soft.
When \(\rho\) is bounded, \(1/(\rho A)=k^{-2}\) and
\(\eta\to2\). It follows from \eqref{eq:seat} that
\(\|\one_E\varphi_{k+j}\|\to0\) for each fixed \(j\).

For every fixed real polynomial \(p\),
\begin{equation}\label{eq:smallcomm}
  \|[P,p(D)]\|_1=O_p(1),\qquad
                  \|\one_E[P,p(D)]\|_1=o(1).
\end{equation}
In the recurrence basis \eqref{eq:Jacobi} the commutator
only uses indices within \(\deg p\) of \(k\). The coefficients
there are bounded after rescaling, and each left basis
vector has vanishing mass in \(E\). This proves both estimates.

For two distinct groups \(I,J\), choose their order so that
the \(D\) values on \(I\) exceed those on \(J\) by a fixed
positive amount. On the two site subspaces we have
\[
  D_I P_{IJ}-P_{IJ}D_J=\one_I[D,P]\one_J,\qquad P_{IJ}=\one_I P\one_J.
\]
Multiply the right hand side on the left by \(e^{-tD_I}\)
and on the right by \(e^{tD_J}\), then integrate in \(t\ge0\).
Entry by entry this gives \(P_{IJ}\). The product of operator
norms decays exponentially at the rate of the gap. Thus
\(\|P_{IJ}\|_1=o(1)\) by \eqref{eq:smallcomm}.
The same holds in the reverse direction.

For particle counts the local generating functions use the
compression of \(P\) to \(E\). If the lower group counts holes,
replace its diagonal block by the compression of \(I-P\)
and negate the off-diagonal blocks in its block row.
Indeed, expanding the minors in the rows for holes gives
inclusion and exclusion of precisely those sites, hence the
mixed correlations. This argument first applies on finite
sets. Truncation of an unbounded particle window is justified
by the summable diagonal bound in \eqref{eq:airybd}.
All diagonal blocks are positive with traces bounded by
the expected counts, and the off-diagonal blocks go to zero
in trace norm. The continuity of the Fredholm determinant in
trace norm \cite{Simon,Born} now gives factorization of the
joint characteristic function of the groups.

Finally let \(V\) be the diagonal multiplier encoding all
these counts by phases, including inverse phases on a hole
window and a separate constant phase for its number of sites.
Let \(W=\exp(i p(D))\). Duhamel's formula gives
\[
           \|[P,W]\|_1=O_p(1),\qquad
           \|\one_E[P,W]\|_1=o(1).
\]
In the integral for the commutator the unitary exponentials
commute with \(\one_E\). The formula follows first on vectors
in the domain of \(p(D)\) and then by boundedness from
\eqref{eq:smallcomm}. On \(\operatorname{im}P\) we have
\[
        PVWP-PVPWP=P(V-I)[W,P]P.
\]
The right hand side has trace norm \(o(1)\). For two
finite-dimensional contractions the absolute difference
of their determinants is at most the trace norm of their
difference. Along their segment the classical adjugate has
operator norm at most one by the singular value formula,
so one can integrate the derivative of the determinant.
Hence
\begin{equation}\label{eq:detfactor}
  \det(PVWP)=\det(PVP)\det(PWP)+o(1)
                  \quad\text{on }\operatorname{im}P .
\end{equation}
Equations \eqref{eq:detV} and \eqref{eq:detfactor} give the
remaining independence and prove Theorem~\ref{thm:joint}(a).
The estimates are uniform for coefficients of a fixed degree
in compact sets.

\section{Conditioning on one integer, then on all margins}
\label{sec:inversion}

The independent table is uniform at each total. Its total
is the sum of the particle positions up to a deterministic
translation. To condition on it we keep the local multiplier
\(V\) and polynomial phase \(W\) of the previous section
and insert \(U_\theta(n)=e^{i\theta n}\), \(|\theta|\le\pi\).
The only determinant needed is
\[
           \Delta(\theta)=\det(P U_\theta V W P|_{\operatorname{im}P}).
\]
We prove two bounds, the second needed when \(\sigma\) can be
arbitrarily large.

\subsection{Separation of two projections}

For a unitary \(T\), the sum of the deficits from one
of the squared singular values of \(PTP\) on the image
of \(P\) is
\[
         k-\|PTP\|_2^2=\tfrac12\|P-TPT^*\|_2^2 .
\]
Thus the modulus of its determinant is at most
\(\exp(-\|P-TPT^*\|_2^2/4)\). Conjugation by \(W\)
changes the projection by \(O_p(1)\) in Hilbert--Schmidt
norm by \eqref{eq:smallcomm} and Duhamel's formula.
The same is true for \(V\). On the particle windows
\(\|\one_I P\|_2^2\) is the expected count and is bounded.
On the hole window apply the same argument to \(I-P\),
whose commutator has the opposite sign. Split \(V\) as
a product over these windows and use the triangle inequality.

For \(U_\theta\) alone, in the representation
\eqref{eq:basis} the kernel of \(P\) on the circle is
\[
        \frac{1-b(z)\overline{b(w)}}{1-z\bar w} .
\]
To see this sum the first \(k\) terms of the geometric
series in the transformed arguments. The quotient has a
continuous extension to the diagonal. With
\(R(e^{it})=b(e^{i(t+\theta)})\overline{b(e^{it})}\),
the squared Hilbert--Schmidt distance is
\begin{equation}\label{eq:distHH}
      \int\!\!\int \frac{|R(e^{it})-R(e^{is})|^2}
                              {|e^{it}-e^{is}|^2}
                                    \frac{\dd t\dd s}{(2\pi)^2}.
\end{equation}
This follows by subtracting the two kernels and using that
\(b\) has unit modulus. The extensions of both projections
to the full circle vanish on negative modes.

Write \(h_0=1-a\) and \(D_0=k\min(1,\sigma|\theta|)\).
The derivative of the argument of \(R(e^{it})\) is
\[
       k\big(P_a(t+\theta)-P_a(t)\big),\qquad
       P_a(t)=\frac{1-a^2}{h_0^2+2a(1-\cos t)} .
\]
For \(0\le\theta\le\pi\) and \(h_0/8\le t\le h_0/4\)
this derivative has constant sign and magnitude comparable
to \(D_0/h_0\) when \(\theta>0\). Indeed for
\(\theta\le h_0\) the modulus of \(P_a'\) between
\(h_0/8\) and \(5h_0/4\) is comparable to \(a/h_0^2\).
For \(\theta\ge h_0\) the circular distance of \(t+\theta\)
from zero is at least \(h_0\). In the difference of the
two Poisson kernels, comparison at distances \(h_0\)
and \(h_0/4\) gives a lower bound \(c a/h_0\).
For the upper bound use \(O(1/h_0)\) if \(a\ge1/2\),
and \(O(a)\) otherwise. These estimates use
\(a\min(1,\theta/h_0)\asymp\min(1,\sigma\theta)\)
for \(0\le\theta\le\pi\). Reflect the interval for negative
\(\theta\).

If \(D_0\) is larger than a fixed constant, restrict \(t\)
to the middle half of the interval just used and \(s-t\)
to \([\delta h_0/D_0,2\delta h_0/D_0]\) for a sufficiently
small fixed \(\delta>0\). The numerator in \eqref{eq:distHH}
is bounded below by a positive constant, so the integral
is \(\gg D_0\). Allowing for the bounded perturbations by
\(V,W\) gives
\begin{equation}\label{eq:detdecay}
           |\Delta(\theta)|\le C_p e^{-c k\min(1,\sigma|\theta|)} .
\end{equation}

\subsection{An integrable bound at very large density}

We show, for \(\sigma\ge1\),
\begin{equation}\label{eq:detosc}
        |\Delta(\theta)|
              \le \min(1,C_p k/(\sigma|\theta|))^k .
\end{equation}
The backward shift \((S^*f)_n=f_{n+1}\) preserves
\(\operatorname{im}P\) and has on it only the eigenvalue
\(a\), by the polynomial description of the span.
For its restriction \(C\), \(\|I-C\|_{\op}\le 2k(1-a)\).
Indeed put \(C\) in upper triangular Schur form. Positivity
of \(I-\Re C\) bounds each strict upper entry of \(C\)
by \(2(1-a)\) from the two by two minors.
For every unit vector \(f\) in the image this gives
\[
       \left(\sum|f_{n+1}-f_n|^2\right)^{1/2}\ll k/\sigma,
                \qquad \sup_n|f_n|^2\ll k/\sigma .
\]
For the second bound telescope the squares and use Cauchy--Schwarz.

For two such vectors \(f,g\), the variation of
\(V(n)f_n\bar g_n\), including the initial term, is
\(O(k/\sigma)\) since \(V\) has bounded total variation.
The additional variation from \(W\) is at most
\[
      \frac{C_p}A\sum_n (1+|D(n)|^{\deg p})|f_n g_n|\ll_p A^{-1}.
\]
In fact the scaled recurrence coefficients are bounded up
to index \(k+\deg p\) when \(\sigma\ge1\), giving the
bound by Cauchy--Schwarz. Summation by parts against
\(e^{i\theta n}\) bounds the operator norm of the compression
by \(C_p k/(\sigma|\theta|)\). This proves \eqref{eq:detosc}.

Together the estimates give for \(R\) fixed and large
\begin{equation}\label{eq:fouriertail}
  \int_{R/A<|\theta|\le\pi}|\Delta(\theta)|\dd\theta
                 \ll_p A^{-1}\big(e^{-cR}+k^2 e^{-c' k}\big).
\end{equation}
Use \eqref{eq:detdecay} through \(1/\sigma\) and on to
\(C_0 k/\sigma\), stopping at \(\pi\) if necessary.
For any remaining arc, integrate \eqref{eq:detosc} with
\(C_0>2C_p\).

\subsection{The conditional laws}

Let \(Z\) denote any fixed real linear combination of the
counts and the \(Y_j\) with \(j\ge2\). For the event of total
\(N'=N+hA\), the Fourier integral with test \(e^{i Z}\)
has integrand, up to deterministic phases, \(\Delta(\theta)\).
In the range \(|A\theta|\le R\) write \(t=A\theta\).
The integrand is exactly
\[
                 e^{-ith}\EE_{\ind} e^{iZ+itY_1}.
\]
Take a subsequence on which \(h\) and the parameters of
the local limits converge. By part (a) of
Theorem~\ref{thm:joint} this separates in the limit into
the characteristic function of the limit of \(Z\) and
the factor \(e^{-ith-t^2/2}\), with \(h\) replaced by
its limit. Integrate first on \([-R,R]\), then use
\eqref{eq:fouriertail} and let \(R\to\infty\). Without the
test the resulting probability is
\((e^{-h^2/2}+o(1))/(A\sqrt{2\pi})\). Dividing proves
part (b).

Next let \(X'\) be the statistic \(X\) at total \(N'\)
with the corresponding denominator \(H'\). Under \(\mu_{N'}\),
\begin{equation}\label{eq:Xprime}
                        Y_2=X'+o_{\PP}(1).
\end{equation}
Indeed, by \eqref{eq:Qmean} and \eqref{eq:mix} the mean
of \(Q\) at a fixed total \(z\) is a quadratic polynomial
of coefficient \(O(1/k)\) at \(z^2\) and derivative
\(2M_0+O(1+r)\) at \(N\). Averaging over the independent
total of variance \(H\) changes its value there by
\(O(H/k)\). In \(p_2(D)=D^2-2\), the term
\(-2M_0(N'-N)\) cancels the leading derivative.
The residual divided by \(H\) tends to zero since
\((1+r)/A=o(1)\). Also \(H'/H\to1\), and \(X'\) is tight
by \eqref{eq:targettwo}, proving \eqref{eq:Xprime}.

Apply \eqref{eq:likelihood} at \(N'\), first for fixed
truncation \(R\) and then as \(R\to\infty\).
By \eqref{eq:Xprime} and part (b), the tilt acts only
on the second Gaussian, whose new mean is \(S+U-2\).
The normal distribution has no atom at the truncation
endpoints, so joint convergence suffices. This proves part (c).
For the capped model first reveal the deficits. By
\eqref{eq:deficits} and its proof, their total gives
\(h=-(1+a)+o_{\PP}(1)\) and the margin conditions at
the new total hold with probability tending to one.
The convergence just proved applies on every deterministic
sequence satisfying those bounds. Taking subsequences or
conditioning on the lists and integrating bounded tests
gives (d), including the same limits conditionally on
any central value of the deficit by the last part of
Section~\ref{sec:slack}. This convergence is uniform on each
fixed standardized central range, by subsequence extraction.
Summing with the local limit there and then enlarging the
range proves the remaining independence. This completes
Theorem~\ref{thm:joint}.

\section{When individual margins reach the square root scale}
\label{sec:cycles}

There is a range in which several modes detect the change of
law. The two lists of margins \(\alpha,\beta\) of sum
\(N\to\infty\) may have arbitrary lengths. Suppose
\begin{equation}\label{eq:spike}
       \sum_i\alpha_i^2+\sum_i\beta_i^2=O(N),\qquad
       \max\{\max_i\alpha_i,\max_i\beta_i\}\le\rho_0\sqrt N
\end{equation}
with fixed \(\rho_0<1\). Write
\[
           t_j=\frac{\sum_i(\alpha_i)_j}{N^{j/2}},\qquad
           u_j=\frac{\sum_i(\beta_i)_j}{N^{j/2}},\qquad
           b_j=t_j+u_j,\qquad j\ge2 .
\]
Thus \(b_j\ll\rho_0^{j-2}\). Take as reference Plancherel
measure \(\bP_N\) of masses \((f^\lambda)^2/N!\), where
\(f^\lambda\) is the number of standard tableaux. This is
the shape law of a uniform permutation. Pad both \(\lambda\)
and its transpose \(\lambda'\) by infinitely many zeros. Use
\[
    T_j(\lambda)=\sum_{i\ge1}\left[
       p_j\left(\frac{\lambda_i-i}{\sqrt N}\right)
                         -p_j\left(\frac{-i}{\sqrt N}\right)\right],
        \qquad Z_j=T_j-\EE_{\mathrm{Pois}}T_j .
\]
Here \(\EE_{\mathrm{Pois}}\) uses Plancherel measure of
Poisson size of mean \(N\), keeping the scale \(\sqrt N\).

\begin{thm}\label{thm:spike}
Under \eqref{eq:spike},
\begin{equation}\label{eq:spikecount}
          T(\alpha,\beta)\sim\frac{N!}{\prod_i\alpha_i!\prod_i\beta_i!}
              \exp\left(\sum_{j\ge2}\frac{t_j u_j}j\right).
\end{equation}
For uniform tables of these margins the \(Z_j-b_j\), \(j\ge2\),
converge jointly to independent centred normals of variances
\(j\). Both \(\lambda_i-i\) and \(\lambda'_i-i\), centred
at \(2\sqrt N\) and scaled by \(N^{1/6}\), give Airy point processes.
At distinct fixed \(x\in(-2,2)\) the sites \(\lambda_i-i\)
at integer offsets from \(\lfloor x\sqrt N\rfloor\)
give the sine processes \eqref{eq:sined} with \(\cos\phi=x/2\).
All these limits are independent, for every finite collection.

More precisely, put
\[
  L_{J,R}=\one_{\{\max_{2\le j\le J}|Z_j|\le R\}}
               \exp\left(\sum_{j=2}^J\frac{b_j Z_j-b_j^2/2}j\right).
\]
Then
\[
 \lim_{J\to\infty}\lim_{R\to\infty}\limsup_{N\to\infty}
       \EE_{\bP_N}\left|
       \frac{\dd\mu_{\alpha,\beta}}{\dd\bP_N}-L_{J,R}\right|=0 .
\]
The total variation distance from \(\bP_N\) is
\(2\Phi(\tfrac12\sqrt{\sum_{j\ge2} b_j^2/j})-1+o(1)\).
\end{thm}

If the largest margin is \(o(\sqrt N)\) all modes above two
drop out of the tilt in the limit. If a single row has length
\(\lfloor u\sqrt N\rfloor\) with \(0<u<1\), and the other
margins on both sides are ones, the shifts tend to \(u^j\)
for every \(j\ge2\). One long row can therefore change the
whole family of polynomial fluctuations while preserving
both edge laws.

\subsection{An orthogonal expansion of the likelihood}

The ratio for the shape of a uniform word of given content
\(\alpha\) to \(\bP_N\) is
\(R_\alpha^*=K_{\lambda,\alpha}\prod_i\alpha_i!/f^\lambda\).
As in \eqref{eq:LRid}, multiplying by the ratio for the other
list gives the desired law after normalization. Its mass before
normalization is \(T(\alpha,\beta)\prod_i\alpha_i!\prod_i\beta_i!/N!\).

For the nontrivial cycles \(c=(c_j)_{j\ge2}\) of total size
\(h\le N\) put \(z_c=\prod_{j\ge2} j^{c_j}c_j!\). Let
\(\pi_c\) have these cycles and the remaining points fixed.
Using the irreducible symmetric group characters, put
\[
    W_c^*=\frac{(N)_h}{N^{h/2}}\,
                      \frac{\chi^\lambda(\pi_c)}{f^\lambda}.
\]
They are orthogonal for \(\bP_N\), with squared norms
\(z_c(N)_h/N^h\), by character orthogonality.
By the Frobenius formula \cite[Chapter I, Section 7]{Mac}
and \eqref{eq:colour},
\begin{equation}\label{eq:wordratio}
                  R_\alpha^*=\sum_c\frac{N^{h/2}W(c)}{z_c}W_c^* .
\end{equation}
For fixed \(c\),
\(N^{h/2}W(c)=\prod_{j\ge2} t_j^{c_j}+o(1)\).
To check this, group assignments by equality of colours.
For a repeated colour carrying \(l\ge4\) points, replacing
the grouped falling factorial by the product of the individual
ones costs \(O_h(\alpha_i^{l-1})\), since the leading terms
cancel. Summing over the colour and dividing by \(N^{l/2}\)
costs \(O_h(N^{-1/2})\) by \eqref{eq:spike}.
The sums at the other colours are bounded after normalization.

The series \eqref{eq:wordratio} can be truncated at bounded
\(h\) in \(L^2\) with arbitrarily small uniform limiting
error. Its squared norms are the left side of \eqref{eq:domc}.
For \(h\le\delta N\) apply that estimate with \(e\) replaced
by \((1-\delta)^{-1}\). Choose \(\delta,\eta>0\) small enough
that \(e^\eta\rho_0^2<1-\delta\). The bound then sums to
\(O(1)\) even with weight \(e^{\eta h}\).
For \(h>\delta N\), choose a small fixed \(b>0\) and mark
all colours of capacity above \(b\sqrt N\). They carry at
most \(O_b(\sqrt N)\) points by the sum of squares bound.
In each feasible assignment use
\((\alpha_i)_j\le(\alpha_i)_2(b\sqrt N)^{j-2}\)
for each cycle with unmarked colour. The same product
bound holds for the marked colours at a combined cost
\(\exp(O_b(\sqrt N))\), by their total capacity.
We can now sum over all assignments to get
\eqref{eq:domc} with \(T_*=b\sqrt N\) and this extra factor.
Taking \(e^{1+\eta}b^2<1\) gives a bound
\(\exp(-\eta\delta N+O_b(\sqrt N))\) for this tail.
Taking the scalar product of the two expansions proves
\eqref{eq:spikecount}.

\subsection{Identifying the characters jointly with both edges}

We use Kerov's central limit theorem in the character and
diagram forms of Ivanov and Olshanski
\cite[Theorems 6.1, 6.5 and 7.1]{IO}. We give the required
moment argument to track the particular centring of \(Z_j\)
and its joint law with the local observations.

First, under \(\bP_N\) the \(Z_j\), \(j\ge2\), have the
independent centred normal limits \(G_j\) of variances \(j\)
jointly with the local processes in Theorem~\ref{thm:spike},
with independence. Indeed take \(k\to\infty\) at fixed \(N\)
in the independent and fixed-total laws in
Theorem~\ref{thm:joint}. The independent total tends to
Poisson of mean \(N\) in distribution and in moments,
by its negative binomial generating function. At each fixed
total the probability of distinct rows and columns for all
units tends to one. This follows also by dividing the count
\(\binom{k}{m}^2m!\) by \(Z(k^2,m)\) at total \(m\).
The occupied positions then give a uniform permutation.
After subtracting the contribution of the empty diagram
in \eqref{eq:modes}, the statistics before centring tend
to \(T_j\) in law and moments, since they are bounded by
polynomials of the total at each fixed \(N\).
For the interior one may choose \(\lfloor x\sqrt N\rfloor+k\)
as the site even in case of a rounding tie, by using the
same bounded-offset limit. A diagonal choice of \(k\)
in part (b) of Theorem~\ref{thm:joint} proves the assertion.
In addition
\begin{equation}\label{eq:varPois}
                   \Var_{\mathrm{Pois}}T_j\to j .
\end{equation}
Indeed the variance in the independent ensemble is
\(\|(I-P)p_j(D)P\|_2^2\), by the one- and two-point
correlations. Only the band crossing \(k\) enters. Its
limiting symbol \(z^j+z^{-j}\) gives exactly \(j\) on
every diagonal with \(k,N\to\infty\), proving \eqref{eq:varPois}.

Write \(e_j\) for the vector of multiplicities of a single
cycle of length \(j\). Next we show that
\begin{equation}\label{eq:WZ}
                  \EE_{\bP_N}|Z_j-W_{e_j}^*|^2\to0 .
\end{equation}
For a variable size \(m\) use \((m)_h\) in \(W_c^*\)
but keep the scale \(N^{h/2}\), setting the variable to zero
for \(m<h\). Equivalently it is the eigenvalue on \(\lambda\)
of the central sum of all injections of a fixed labelled
cycle pattern on \(h\) letters into \(m\) letters, divided by
\(N^{h/2}\). Expectation under \(\bP_m\) is the coefficient
of the identity, by the decomposition of the regular
representation.

In the group algebra on \(m\) letters put
\(J_l=\sum_{i<l}(i\,l)\). These Jucys--Murphy elements
commute since \(J_l\) commutes with the group on the first
\(l-1\) letters. The product \(\prod_{l=1}^m(z+J_l)\)
is \(\sum_\pi z^{\ell(\pi)}\pi\) by inserting one letter at a
time. On \(\lambda\) it is scalar with value
\(m!s_\lambda(1^z)/f^\lambda=\prod_{\square\in\lambda}(z+c(\square))\),
by Frobenius and the hook and content formulas, first for
large integers \(z\), then polynomially. The content is the
column index minus the row index. Consequently symmetric
polynomials in the \(J_l\) act by evaluation at the contents.

Telescope \(T_j\) over the boxes of each row. It is the
eigenvalue of
\[
           \sum_{l=1}^m
       \left[p_j(J_l/\sqrt N)-p_j((J_l-1)/\sqrt N)\right].
\]
The terms moving \(j\) letters come only from
\(j N^{-j/2}\sum_l J_l^{j-1}\), with all \(j-1\) other
letters distinct. Each \(j\)-cycle occurs once in the latter
sum of powers, by taking \(l\) its largest letter. This
part gives \(W_{e_j}^*\), and is orthogonal to the remainder
and to constants by support. Under Poisson mixing its
squared norm is exactly \(j\). Thus \eqref{eq:varPois}
gives \eqref{eq:WZ} with the Poisson mixture in place of
\(\bP_N\).

For fixed \(N\) the left side under \(\bP_m\) is a polynomial
in \(m\) of bounded degree depending only on \(j\). In the
coefficient of the identity of the square, fix all equality
and order relations of the bounded number of indices.
Each compatible pattern on \(l\) distinct letters has
\(\binom ml\) realizations. In the coordinate
\((m-N)/\sqrt N\) all coefficients have to tend to zero.
Otherwise divide by the largest absolute coefficient along
a subsequence on which this is bounded below, and take a
nonzero limit polynomial. It is nonnegative on \(\R\)
by the vanishing mesh. Its integral against the standard
normal is zero, by convergence in moments of standardized
Poisson variables. This is impossible, proving \eqref{eq:WZ}.

Finally the \(W_c^*\) have joint limiting moments those of
\[
          \prod_{j\ge2} j^{c_j/2}
                   {\rm He}_{c_j}(G_j/\sqrt j)
\]
where \(\exp(tx-t^2/2)=\sum_{l\ge0}{\rm He}_l(x)t^l/l!\).
Indeed, in a product of the central sums of total weight \(l\)
every point must occur at least twice for the product to
fix it. Terms involving fewer than \(l/2\) points disappear
after division by \(N^{l/2}\). When all points occur exactly
twice, the cycles necessarily pair by inverses in different
factors. To see it, take the cycle \(\pi\) acting first.
For each of its letters \(i\), write \(u_i\) for its second
time of use, ordering even the disjoint cycles within a factor.
To bring \(\pi(i)\) back to \(i\) requires
\(u_{\pi(i)}\le u_i\). Therefore all these times coincide
and the second cycle is the inverse of the first. Remove the
pair and iterate. There are \(j\) identifications per matched
pair of length \(j\). These are precisely the Hermite moments,
as follows by multiplying the generating functions
\(\exp(tG_j-jt^2/2)\) and taking expectations.
In particular each \(W_c^*\) is within \(o(1)\) in \(L^2\)
of this Hermite polynomial evaluated on the single-cycle
variables \(W_{e_j}^*\). This identifies joint convergence
with the \(Z_j\) and all the local processes by \eqref{eq:WZ}.

\subsection{Summing the modes}

Extract limits \(t_j^*,u_j^*\) of all parameters. By
\eqref{eq:wordratio} and its uniform tail bound, the limiting
expansion for the first ratio is the \(L^2\) Hermite series of
\[
                 \exp\left(\sum_{j\ge2}
                 \frac{t_j^*G_j-(t_j^*)^2/2}j\right).
\]
In particular one may approximate \(R_\alpha^*\) in \(L^2\)
by the expression \(L_{J,R}\) with \(t_j\) in place of
\(b_j\), in the successive limits of the theorem.
Indeed, truncate \eqref{eq:wordratio} first at fixed total
weight. The cross term with the bounded truncated exponential
converges by joint convergence and the bounded second moments
of the finite expansion, since the Gaussian boundary is null.
The comparison thus reduces to the Gaussian calculation,
where the Hermite series converges in \(L^2\) by
\(\sum_j(t_j^*)^2/j<\infty\). Its tails are uniform by
geometric decay. For each fixed number of modes the error
from the cutoff at \(R\) vanishes uniformly in the limiting
parameters, by the Gaussian second moments and Cauchy--Schwarz
in the final \(L^1\) comparison. Multiply the two approximations by
Cauchy--Schwarz and use \eqref{eq:spikecount} to normalize.
This gives the asserted likelihood formula. Gaussian translation
now gives all the stated laws and the total variation formula
as in Section~\ref{sec:principle}.

\subsection{The transition of one cell}

Take one exceptional row and one exceptional column of lengths
\(m\sim u\sqrt N\), \(l\sim v\sqrt N\), and all other margins
one. For \(0<u,v<1\) the exponential factor in
\eqref{eq:spikecount} tends to \(e^{-uv}/(1-uv)\).
In fact if \(T_a\) counts the tables with entry \(a\)
at the intersection, direct choice of the unit entries gives
\[
 T_a=\frac{(N-m)!(N-l)!}{(m-a)!(l-a)!(N-m-l+a)!},\quad
 \frac{T_{a+1}}{T_a}=\frac{(m-a)(l-a)}{N-m-l+a+1}.
\]
As \(T_0 m!l!/N!\to e^{-uv}\), the count asymptotic
continues to hold for any \(u,v>0\) with \(uv<1\), by
geometric domination. If \(uv=1\) and
\(N^{1/4}(ml/N-1)\to\gamma\in\R\), then
\[
    \frac{m!l!}{N!}\sum_a T_a
       \sim e^{-1}N^{1/4}\int_0^\infty
                 e^{\gamma z-(u^{-1}+v^{-1})z^2/2}\dd z .
\]
Indeed for \(a/N^{1/4}\to z\) the log ratios sum to the
exponent in the integral, by Taylor expansion.
They give the bound
\(T_a/T_0\le C\exp(Ca/N^{1/4}-c a^2/\sqrt N)\)
throughout by \(\log(1-t)\le-t\).
The integral also gives the limiting density, after
normalization, of the entry scaled by \(N^{1/4}\).

\section{Two constrained singular value models}\label{sec:continuous}

For a nonnegative real square matrix \(A_0\), use the same
chain maxima as in \eqref{eq:Greene} and put
\[
        l_j(A_0)=G_j(A_0)-G_{j-1}(A_0),\qquad G_0=0 .
\]
These functions are continuous and homogeneous, as each
maximum ranges over finitely many linear forms.
We use two uniform laws, each with respect to Lebesgue measure
in its own affine span. The first is on the Birkhoff polytope
\(\bB_k\) of matrices with margins one. The second is on
the polytope \(\bP_k\) with all margins at most one.
Given \(A_0\), take independent uniform phases and form
\[
             Z_{ij}=\sqrt{(A_0)_{ij}}\,e^{i\theta_{ij}},
           \qquad l_1\ge\cdots\ge l_k\quad
                      \text{the eigenvalues of }ZZ^* .
\]
For \(\bP_k\), \(Z\) is uniform by volume under the two
families of norm inequalities, by polar coordinates. For
\(\bB_k\) the choice of measure on the constraints is specified
by the squared moduli. No surface measure identification
is needed. Properties of the real doubly stochastic matrix
itself are studied in \cite{CDS}, and restricted Birkhoff
polytopes with path inequalities in \cite{AHZP}.

\subsection{Conditioning the exponential identity}

\begin{prop}\label{prop:singular}
For either model we have
\[
             (l_j)_{j\le k}\ \stackrel{\rm law}=\ (l_j(A_0))_{j\le k}.
\]
The same holds when \(A_0\) is uniform with arbitrary fixed
positive row and column sums of equal total. In particular
the largest squared singular value has the law of \(G(A_0)\).
\end{prop}

\begin{proof}
Begin with independent exponential entries of rates \(s_i+t_j\),
where \(s_i,t_j>0\). For distinct parameters in each family
the exponential version of the Schur density on the ordered
positive cone is proportional to
\begin{equation}\label{eq:doublealternant}
                    \det(e^{-s_i x_j})\det(e^{-t_i x_j}).
\end{equation}
We use the calculation of Borodin and P\'ech\'e
\cite[(9)--(11), pp.~7--8]{BP}. To make explicit its
application to the whole vector, take independent geometric
entries of ratios \(e^{-\delta(s_i+t_j)}\), multiplied by
\(\delta\). They converge to the exponential entries.
By \eqref{eq:Greene} and continuity the scaled shapes converge
to \((l_j(A_0))\). In the RSK density the two Schur factors
are evaluated at \(e^{-\delta s_i}\) and \(e^{-\delta t_i}\).
The alternant formula gives exactly the two determinants
at \(x_j=\delta(\lambda_j+k-j)\), up to a constant independent
of the shape. The Vandermonde denominators have order
\(\delta^{k(k-1)}\) together and the geometric normalizers
order \(\delta^{k^2}\). Thus on compact sets the sums become
Riemann sums of the displayed density. Tightness follows from
the total of the entries. The squared singular values of the
independent complex Gaussians of precisions \(s_i+t_j\)
have the very same density by \cite[Proposition 1, p.~9]{BP}.
Coincidences of the parameters follow by continuity.

For constant rates the two vectors therefore have identical
laws even after biasing by the exponential of any small linear
combination of the two sets of margins. Indeed, this simply
changes the rates to \(s_i+t_j\) with the same change of
normalization on both sides. Uniqueness of the Laplace
transform applied with any bounded continuous test of the
vector gives equality jointly with the margins.
Conditionally on the margins the squared moduli are uniform
on their fibre. To pass from almost all to all positive
margins, parametrize the fibre by the first
\((k-1)\) by \((k-1)\) square, completing the last row
and column from the margins. The domains stay bounded in
a neighbourhood of any positive margins. Their boundaries
have measure zero in these coordinates for \(k\ge2\), and
their volumes are positive because the normalized outer product
of the margins is strictly positive. Hence the conditional
expectations of continuous bounded tests, also after
averaging the phases, are continuous in the margins.
The law of the margins has full support there. The case
\(k=1\) is immediate. Integrating over the capped region
and removing the exponential of the total proves the assertion
for inequalities as well.
\end{proof}

\subsection{Exact and limiting laws}

\begin{cor}\label{cor:continuous}
Under either uniform law, the following point processes
converge jointly and have independent limits as \(k\to\infty\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item The largest eigenvalues in coordinates
\(2^{-4/3}k^{2/3}(l-4)\) have the Airy limit.
\item The smallest in coordinates \(k^2 l\) have kernel
\eqref{eq:bessel}.
\item At finitely many distinct \(x\in(0,4)\), in coordinates
\(k(l-x)\) the limits have the sine kernel of frequency
\(\tfrac12\sqrt{(4-x)/x}\).
\end{enumerate}
Centre \(\sum_i p_j(l_i-2)\) by its expectation for a square
complex Wishart matrix formed with independent entries
of variance \(1/k\). The first centred statistic is zero
under equalities and tends to \(-2\) in probability under
inequalities. The second converges to \(\bN(-2,2)\) in both
models, and each higher mode to \(\bN(0,j)\). These limits
hold jointly for every finite list, independently of one
another and of the local observations.
\end{cor}

\begin{proof}
At fixed \(k\), divide the tables of Theorem~\ref{thm:joint}
with equal or capped margins by \(d\) and let \(d\to\infty\).
In the free coordinates just used, ordinary Riemann sums give
the uniform law on \(\bB_k\), and in all coordinates they give
the law on \(\bP_k\). The normalized shapes converge by
continuity and Proposition~\ref{prop:singular}.
The independent geometric entries divided by \(d\)
converge in all moments to exponentials of mean \(1/k\).
The shape coordinates are bounded by the total, so the
independent centring constants converge to the indicated
Wishart expectations. Indeed
\[
    M_0/d\to2,\quad A/d\to1,\quad
    L_+/d\to4,\quad B_+/d\to 2^{4/3} k^{-2/3},\quad
            \rho d\to k^2,\quad \sigma/d\to1/k .
\]
The shifts \((k-i)/d\) vanish at each fixed \(k\).
For a finite set of bounded continuous tests of the local
processes with compact support and of the real statistics,
choose \(d\) sufficiently large for each \(k\) that the joint
laws are within \(1/k\) in a metric for weak convergence.
Require also \(d/k^2\to\infty\). Apply Theorem~\ref{thm:joint}
on this diagonal. One may include any fixed number of
successive extreme points directly in the finite vectors.
This proves the assertion without exchanging unproved
uniform limits.
\end{proof}

At the lower end there is also a finite-size check.
For \(k\ge2\) and \(0\le x\le1\),
\begin{equation}\label{eq:least}
   \PP\{l_k\ge x\}=
     \begin{cases}
       (1-x)^{(k-1)^2},&\bB_k,\\
       (1-x)^{k^2},&\bP_k .
     \end{cases}
\end{equation}
Conditionally on this event for \(x<1\), the entire vector
has the law of \(x\one+(1-x)l'\), with \(l'\) a fresh
sample in the same model. In fact, for integer tables the
first \(j\) columns of height \(k\), if present, must contain
one copy of every letter in each tableau. Deleting them
gives a bijection with the model of margin \(d-j\), and
subtracts \(j\) from every part. The inverse prepends those
columns, preserving weak increase in rows. Take \(j/d\to x\).
The count ratio tends to the volume scaling in
\eqref{eq:least} by the two dimensions. This proves the
distributional formula at continuity points and hence everywhere
by continuity of the right side. The same argument with a
bounded continuous test gives the conditional law.

\subsection{A comparison of whole spectra}

Let \(\nu\) denote the spectrum law of the Wishart reference
above normalized to trace \(k\), and \(\nu_=\) the spectrum
law under \(\bB_k\). Normalizing the trace is equivalent to
conditioning it to be \(k\), by the independent exponential
squared moduli. Put \(X_*=\sum l_i^2-\EE_\nu\sum l_i^2\).
Then
\begin{equation}\label{eq:contLR}
     \lim_{R\to\infty}\limsup_{k\to\infty}
        \|\nu_=-\one_{\{|X_*|\le R\}}e^{-X_*-1}\nu\|_{\var}=0 ,
\end{equation}
where the norm is the mass of the variation measure.
To see this, at fixed \(k\) take the same limit \(d\to\infty\)
in \eqref{eq:likelihood} with equal margins.
The reference tables of total \(kd\) converge after scaling
to the uniform simplex of sum \(k\), and their shapes to
\(\nu\) by the joint identity of the proposition.
We have \(A/d\to1\), so \(X\) converges to \(X_*\).
For \(k\ge2\) the trace-normalized Wishart law has a density
on its ordered trace hyperplane, by the usual squared
Vandermonde density, also obtained by confluence in
\eqref{eq:doublealternant}. The two truncation boundaries
are null. The difference of the two measures therefore
converges weakly at fixed \(R,k\). Lower semicontinuity of
the variation norm and a diagonal choice of \(d\) at each
fixed \(R\) prove \eqref{eq:contLR}. In this argument
a discrete measure never has to approach a continuous one
in total variation.

\subsection{Unequal norms and a conditional smallest eigenvalue}

Let the squared row norms \(u_i\) and column norms \(w_i\)
be positive with equal sums. Write
\(V(u,w)\) for the volume of the transportation polytope
in the first \((k-1)\) by \((k-1)\) coordinates, and
\(\nu_{u,w}\) for the spectrum law with uniform squared
moduli on that polytope. For the asymptotic statements
normalize both sums to \(k\) and set
\[
               S_*=\sum(u_i-1)^2,\qquad U_*=\sum(w_i-1)^2 .
\]
If \(S_*+U_*=O(1)\) and
\(\max_i(|u_i-1|+|w_i-1|)=o(1)\), then
\begin{equation}\label{eq:unequalvolume}
  \frac{V(u,w)}{V(\one,\one)}
     \sim\left(\prod_i u_i w_i\right)^{k-1}
                 \exp\big((S_*U_*-S_*-U_*)/2\big).
\end{equation}
Corollary~\ref{cor:continuous} holds for these prescribed
margins with first mode zero and second mode centred by
subtracting \(S_*+U_*-2\) after Wishart centring.
Equation \eqref{eq:contLR} also holds with \(\nu_{u,w}\)
and \(g_{S_*+U_*-2}(X_*)\) in place of \(\nu_=\) and
\(e^{-X_*-1}\).

Indeed, approximate \(du,dw\) by lists of integers of
sum \(kd\), with errors at most one. At each fixed \(k\)
the counts divided by \(d^{(k-1)^2}\) converge to the volumes
by the same free coordinates and boundary argument as in
Proposition~\ref{prop:singular}. The composition count ratio
\(Z(k,\lfloor du_i\rfloor)/Z(k,d)\) tends to \(u_i^{k-1}\),
also if rounded up. Taking a diagonal sequence so large that
these approximations for the products and the two counts have
relative error \(o(1)\), \eqref{eq:Good} gives
\eqref{eq:unequalvolume} since \(S\to S_*, U\to U_*\)
at fixed \(k\). The same approximation of the lists applies
in the two preceding proofs for the spectrum.

There is a finite-size identity for every pair of positive
margin lists of equal total and \(k\ge2\). For
\(0\le x<\min_i(u_i,w_i)\),
\begin{equation}\label{eq:unequalleast}
       \PP_{u,w}(l_k\ge x)=\frac{V(u-x\one,w-x\one)}{V(u,w)} .
\end{equation}
Conditionally on this event, subtracting \(x\) from all
eigenvalues gives law \(\nu_{u-x\one,w-x\one}\).
Apply the deletion of full columns used for \eqref{eq:least}
to integer approximations of the margins and threshold.
The volume in the numerator is continuous in the positive
margins. Hence the identity, first obtained at continuity
points, holds on the indicated interval, and the same
approximation with a bounded continuous test proves the
conditional assertion. In particular, for \(x\) in a fixed
compact subset of \([0,1)\) under the preceding asymptotic
assumptions, one can evaluate this small probability to
relative precision. Factor \((1-x)^{(k-1)^2}\) out of the
numerator, then use \eqref{eq:unequalvolume} for the two
lists of normalized margins and for the original pair.

\section{Expanding only part of a real moment}\label{sec:fraction}

We now prove \eqref{eq:unitmoment}. The reductions in
Sections~\ref{sec:opening}--\ref{sec:slack} have also identified
the scale at which to measure errors. In this part \(q\)
is real, \(d\) is the degree and \(M\) the matrix dimension.
Use the notation
\begin{equation}\label{eq:uniparam}
     r=d/q,\quad C=1+r,\quad a=\sqrt{r/C},\quad
     \sigma=\sqrt{rC},\quad \eta=a+a^{-1},\quad
                  \kappa=(1+a)^2/a .
\end{equation}

\subsection{Restriction and interpolation}

Put \(g_j=-\Tr U^j\) in the unitary model, so that
\(\log P(z)=\sum_{j\ge1}g_j z^j/j\) in both models with
the branch zero at the origin. A polynomial \(F\) in the
\(g_j\) has Gaussian squared norm equal to its Hall squared
norm, since the monomials have squared norms \(z_\pi\).
After substituting \(-P_j\) for the variables and expanding
in the Schur basis, the unitary squared norm is the sum of
the squares of those coefficients indexed by partitions of
length at most \(M\). Indeed the sign substitution on the
power sums is an isometry, and these characters are
orthonormal by Weyl integration. Thus the unitary squared
norm is nondecreasing in \(M\) with the Gaussian norm as
upper bound, and equality holds for weighted degree at most
\(M\). This gives the stable moments in \eqref{eq:finite}
in the Gaussian model. We will also use
\begin{equation}\label{eq:compression}
      \EE\left|\exp\left(\sum_{j\ge1} b_j g_j/j\right)\right|^2
               \le \exp\left(\sum_{j\ge1}|b_j|^2/j\right)
\end{equation}
for coefficients of exponential decay. Expand by weighted
degree. The sum of the squared norms on the right is obtained
by independent Gaussian integration, and in the unitary model
the series converges absolutely at each fixed \(M\).
The same monotonicity in \(M\) holds here.

At integer orders \eqref{eq:unitmoment} follows from
\eqref{eq:finite}, \eqref{eq:countcap} and
Theorem~\ref{thm:path}. For interpolation it is useful
to know the curvature of \(L=\log A_\epsilon\) precisely.

\begin{lem}\label{lem:curvature}
For real \(q\to\infty\), \(d\ge1\),
\[
    L''(q)\sim v=2\log(1+r)-r/(1+r),
              \qquad \partial_q m(q,d)=a.
\]
At \(q+t/\sqrt v\) for bounded \(t\), the quantities
\(v,B\) change by relative \(o(1)\), and the change in \(m\)
is \(O(1)\). This also holds for bounded changes in \(q\).
\end{lem}

\begin{proof}
Write \(R(z)\) for the exact remainder after
\((z+1/2)\log z-z+\tfrac12\log(2\pi)\) in
\(\log\Gamma(z+1)\). The Stirling remainder satisfies
\(R^{(j)}(z)=O_j(z^{-1-j})\) for \(z\ge1\), \(0\le j\le2\),
for example by differentiating Binet's integral.
With \(g(r)=(1+r)\log(1+r)-r\log r\),
\begin{align*}
 \log A_0={}&q^2g(r)-q\log(2\pi d(1+r))+\log(\sqrt{2\pi}q\sigma)+1/2\\
   &+2q\big(R(q+d)-R(q)-R(d)\big)-R(q^2+qd)+R(q^2)+R(qd).
\end{align*}
The second derivative of the first term is \(v\).
The term in \(R(d)\) is linear, and the remaining second
derivatives are \(O(r/(q(1+r))+1/q^2)\).
The extra logarithm for \(A_1\) contributes \(O(a/q+1/q^2)\)
by \(q\,da/dq=-a(1-a^2)/2\). These errors are \(o(v)\)
since \(v\ge a^2\) and \(qa\to\infty\).
The other assertions follow from \eqref{eq:opening} and
\(|qv'|\ll v\).
\end{proof}

When \(r\to0\), \(v=o(1)\). By convexity the log moment
lies between the secant joining its two adjacent integer values
and the extrapolation of the preceding secant. On these
bounded intervals \(L\) differs from its affine approximation
by \(o(1)\). On subsequences where \(F_2(s_M)\) has positive
limit, the logarithm of the transition factor changes by
\(o(1)\) as well, by Lemma~\ref{lem:curvature} and \(B\to\infty\).
If the limit is zero, the upper secant alone gives the claim.
This proves \eqref{eq:unitmoment} for \(r\to0\).

\subsection{A positive measure for the remaining power}

From here through Section~\ref{sec:constant} suppose
\(r\ge c>0\). Constants may depend on \(c\).
Write
\[
  k=\lfloor q\rfloor-1,\quad s=q-k\in[1,2),\quad
  \delta=\frac1{\sigma\sqrt q},\qquad
  P_t=P(ae^{it}),\qquad
  K(t)=\left(\frac{1-a}{1-ae^{it}}\right)^\epsilon .
\]
On the circle use normalized measure \(\dd t/(2\pi)\),
abbreviated \(\dd_*t\), and circular distances. Then
\begin{equation}\label{eq:uniJ}
          J=\int e^{-idt}K(t)P_t\dd_*t
                         =a^d(1-a)^\epsilon X_\epsilon .
\end{equation}
Expand \(J^k\bar J^k\) in the moment of order \(2q\),
leaving \(|J|^{2s}\) in the expectation. Denote the angles
by \(\theta=(x_1,\ldots,x_k,y_1,\ldots,y_k)\), in the order
of the two powers. Put
\[
    f(t)=(1+4\sigma^2\sin^2(t/2))^{-1/4},\qquad
          F(\theta)=\prod_{i<j}f(\theta_i-\theta_j).
\]
This is the product \eqref{eq:complete}. Taking
\(b_j=a^j(\tfrac12\sum_i e^{ij\theta_i}+s e^{ijt})\)
in \eqref{eq:compression} gives
\begin{equation}\label{eq:posbound}
       \EE\prod_i|P_{\theta_i}|\,|P_t|^{2s}
           \le C^{q^2}F(\theta)\prod_i f(t-\theta_i)^{2s}.
\end{equation}
Indeed, for \(G(t)=-\log(1-a^2 e^{it})\),
\(\Re(G(t)-G(0))=2\log f(t)\).
Minkowski in the measure \(\prod_i|P_{\theta_i}|\dd\PP\)
and H\"older on the circle now give
\begin{align}
  \EE\prod_i|P_{\theta_i}|\,|J|^{2s}
  &\le C^{q^2}F(\theta)
       \left(\int\prod_i f(t-\theta_i)\dd_*t\right)^{2s}
      \ll C^{q^2}F(\theta)\delta^{2s}.                 \label{eq:mink}
\end{align}
For the last estimate use
\(\int f(t)^{2k}\dd_*t\ll1/(\sigma\sqrt k)\).
If \(\epsilon=1\), the product of the other \(2k\)
kernel moduli integrated in a common rotation costs
\(O(\delta)\) by the same argument, since
\(a/(1-a)^2=\kappa\sigma^2\).
The next step is to show that the integral of these absolute
bounds has the correct order, uniformly even when
\(\sigma\) grows very rapidly.

\section{Concentration in a common arc}\label{sec:concentration}

For \(\theta\) in a sufficiently small arc of the circle
let \(t_0\) be the arithmetic mean of the lifted angles,
modulo \(2\pi\), and \(\psi_i=\theta_i-t_0\) their signed
differences from this mean. Outside such an arc we may use
\(t_0=\theta_1\) and shortest signed differences. Define
the central region \(\bC\) by requiring a common small arc
and
\begin{equation}\label{eq:cell}
    \sigma\max_i|\psi_i|\le2k^{-1/2}\log k,\qquad
                  \sigma^2\sum_i\psi_i^2\le4 .
\end{equation}
The arc can have any sufficiently small fixed length, since
\(\sigma\) is bounded below. Set
\[
  W_0=1+\sigma\max_i\dist(\theta_i,\theta_1),\qquad
  D_k=\sqrt{2k}(2\pi k\sigma^2)^{-k+1/2}.
\]

\begin{lem}\label{lem:concentration}
For every fixed \(m\ge0\), \(D>0\),
\[
   \int F W_0^m\dd_*\theta\ll_m D_k,\qquad
   \int_{\bC^c} F W_0^m\dd_*\theta\ll_{m,D} k^{-D}D_k .
\]
On \(\bC\) use induced Euclidean measure on \(\sum\psi_i=0\)
and the coordinate \(t_0\). Relative to \(D_k\) times the
product of the uniform law of \(t_0\) and the centred Gaussian
of precision \(k\sigma^2\) on this hyperplane, the density of
\(F\dd_*\theta\) restricted to \(\bC\) has bounded second moment.
\end{lem}

\begin{proof}
We first prove the needed small-arc estimate for \(n\)
points, \(9(2k)/10\le n\le2k\). Write their lifted coordinates
as \(t+u_i\), \(\sum u_i=0\), and suppose
\(\max\sigma|u_i|\le6\eta_0\) for a sufficiently small
fixed \(\eta_0\). Taylor expansion of the log product gives
the upper bound
\begin{equation}\label{eq:smallarc}
    \exp\left(-\tfrac14 n\sigma^2|u|^2
                      +C_0\sum_{i<j}\sigma^4(u_i-u_j)^4\right).
\end{equation}
Under the Gaussian of precision \(n\sigma^2/2\) on the
hyperplane, the positive quartic correction in the exponential
has bounded second exponential moment on this region.
Here is a short verification. In standard coordinates \(z\)
on the hyperplane take \(v_{ij}=(e_i-e_j)/\sqrt2\).
They are unit vectors and
\(\sum_{i<j}(2/n)v_{ij}v_{ij}^{\mathsf T}=I\).
The quantities \(\sigma(u_i-u_j)\) become
\(2v_{ij}^{\mathsf T}z/\sqrt n\).
Apply geometric Brascamp--Lieb
\cite[Example 1.6 and Proposition 2.8]{BCCT}
with weights \(2/n\), to the single-variable functions
\[
          \exp(-t^2/2+C_1 t^4/n)
                       \one_{\{2|t|/\sqrt n\le12\eta_0\}},
\]
choosing the fixed \(C_1\) to cover the doubled correction.
For small enough \(\eta_0\), each integral divided by
\(\sqrt{2\pi}\) is at most \(1+O(1/n)\), by bounding
the increment by \(C_1t^4 e^{-t^2/4}/n\).
The weights sum to \(n-1\), proving the claim.
The Jacobian of the mean and induced coordinates is
\(\sqrt n\). Thus the mass for these points, with normalized
circle measures, is at most a constant times
\[
                I_n=\sqrt n\,(\pi n\sigma^2)^{-(n-1)/2}.
\]
In particular \(I_{2k}=D_k\), and the second moment assertion
on \(\bC\) follows. Within the small arc \(W_0\) is bounded.
At \(n=2k\), Gaussian tail bounds for the norm and for each
coordinate, followed by Cauchy--Schwarz, cost \(O_D(k^{-D})\)
relatively outside \eqref{eq:cell}.

We check that the other configurations are negligible even
with the weight \(W_0^m\). Let \(N_0=2k\). If at least
\(N_0^2/100\) pairs have distance greater than \(\eta_0/\sigma\),
half of the product gives \(e^{-c k^2}\).
The square root of the product is the geometric mean over
centres \(i\) of
\(\prod_{j\ne i} f(\theta_i-\theta_j)^{N_0/4}\).
Bound the mean by the arithmetic mean. For each fixed \(c_0>0\)
and \(m\ge0\),
\[
      \int (1+\sigma|t|)^m f(t)^{c_0k}\dd_*t
                                       \ll_{m,c_0}1/(\sigma\sqrt k)
\]
for large \(k\), by comparison to \((1+c\sigma^2t^2)^{-c_0 k/4}\).
In a product with given centre, \(W_0^m\) is bounded by
a constant times the sum of these single weights from the
centre. The cost before the gain \(e^{-c k^2}\) is at most
\(e^{O_m(k)}D_k\).

Otherwise one of the points has at least \(9N_0/10\)
points within \(\eta_0/\sigma\). Keep the \(n=N_0-j\)
points within \(3\eta_0/\sigma\) of that centre. Every
excluded point has distance at least \(2\eta_0/\sigma\)
from the inner \(9N_0/10\) points. Half of those factors
pay \(e^{-c k}\) per excluded point. With the retained
points fixed, integrate the remaining factors of each
excluded point by H\"older and the single-variable estimate.
The cost is at most \(C_m/(\sigma\sqrt k)\) per point,
up to a polynomial in \(k\) for the weight. To include
that weight use the triangle inequality from the centre
via any one of the inner points before applying H\"older.
The retained product costs \(O(I_n)\) by \eqref{eq:smallarc}.
Choose \(\eta_0\) small enough compared with the lower bound
for \(\sigma\) that lifting these angles and taking the mean
is unambiguous. For \(j\ge1\) the resulting relative cost
is bounded by
\[
       k^{O_m(1)}\sum_{1\le j\le N_0/10}
               \binom{N_0}{j} C_m^j e^{-c k j},
\]
using \((N_0/n)^{(n-1)/2}\le e^{j/2}\) in the ratio of
the Gaussian masses. For \(j=0\) integrate the short-arc
configuration once, without summing over choices of centre.
This gives the lemma.
\end{proof}

Since \(D_k=\sqrt2 J_k\), the estimate in
Section~\ref{sec:slack} follows. We will measure the errors
in the integral for the moment of \(J\) relative to
\begin{equation}\label{eq:scaleI}
                  \bI=C^{q^2}D_k\delta^{2s+\epsilon}.
\end{equation}
On the central region put
\[
   U_i=\sigma(x_i-t_0),\qquad V_i=\sigma(y_i-t_0),\qquad
               z=\sum U_i=-\sum V_i .
\]
Under the reference Gaussian \(z\sim\bN(0,1/2)\).
By \eqref{eq:mink} and the lemma we can restrict to
\(\bC\) and \(|z|\le R\) at cost \(o_R(1)\bI\), where
the upper limit of \(o_R(1)\) tends to zero as \(R\to\infty\)
after \(q\to\infty\). When \(\epsilon=1\) we may also impose
\(|t_0|\le R\delta\). Indeed, at least \(k\) angles are
within \(3/(\sigma\sqrt k)\) of the mean, so for large \(R\)
the kernel moduli beyond this interval give
\((1+c\sigma^2 t_0^2)^{-k/2}\) as a bound for their product.
This has integral \(o_R(1)\delta\) on the excluded arc.

\section{The remaining power at the common angle}\label{sec:gaussian}

We justify replacing \(|J|^{2s}\) in the expanded integral by
\begin{equation}\label{eq:substitute}
                (2\pi q\sigma^2)^{-s}|P_{t_0}K(t_0)|^{2s}
\end{equation}
at cost \(o(\bI)\). We will need quantitative estimates
for a related derivative later and give them here. A lower
bound for the mass of the positive measure in the argument
would be inconvenient, especially at small \(M\).

\subsection{Exponential estimates without a denominator estimate}

Rotate by \(t_0\) in the matrix or Gaussian probability space,
so \(P_t\) in this section denotes the original \(P_{t_0+t}\)
and \(g_j\) is the corresponding rotated variable. The angles
in the fixed product are now \(\psi_i\). Put
\begin{equation}\label{eq:Qt}
  \dd\bQ_t=
      \frac{\prod_i|P_{\psi_i}|\,|P_t|^{2s}}
           {C^{q^2}F(\theta)\prod_i f(t-\psi_i)^{2s}}\dd\PP,\qquad
  \bE=\sigma\left|\sum_i\psi_i\right|+\sigma^2\sum_i\psi_i^2 .
\end{equation}
Each measure has mass at most one by \eqref{eq:posbound}.
For any fixed finite \(p\ge1\) and coefficients of exponential
decay we have
\begin{equation}\label{eq:linear}
  \left\|\sum_j u_j(g_j-q a^j)\right\|_{L^p(\bQ_t)}
     \ll_p\left(\sum j|u_j|^2\right)^{1/2}(1+\bE+\sigma|t|).
\end{equation}
In fact put \(b_j=a^j(\tfrac12\sum_i e^{ij\psi_i}+s e^{ijt})\).
The denominator in \eqref{eq:Qt} is exactly
\(\exp(\sum|b_j|^2/j)\). For real \(\lambda\), replace
\(b_j\) by \(b_j+\lambda j u_j/2\) in
\eqref{eq:compression}. This gives
\[
  \int\exp\left(\lambda\Re\sum_j u_j(g_j-\bar b_j)\right)\dd\bQ_t
                      \le\exp\left(\frac{\lambda^2}4\sum j|u_j|^2\right).
\]
Apply the same inequality to the imaginary part and integrate
the tail bounds. Finally
\[
          \sum_j|\bar b_j-q a^j|^2/j\ll(\bE+\sigma|t|)^2
\]
by expanding the \(2k\) phases to first order with remainder
at most \(j^2\psi_i^2/2\), using \(|e^{ijt}-1|\le j|t|\)
for the last one. Here \(\sum j a^{2j}=\sigma^2\)
and \(\sum j^3 a^{2j}\ll\sigma^4\).
This proves \eqref{eq:linear}, including the analogous bound
for conjugates.

For converting estimates with these measures into estimates
with \(|J|^{2s}\), Minkowski gives, for any measurable \(H\),
\begin{equation}\label{eq:weightedM}
 \left(\frac{\EE[\prod_i|P_{\psi_i}|\,|J|^{2s}|H|^p]}
                       {C^{q^2}F(\theta)}\right)^{1/(2s)}
       \le \int\prod_i f(t-\psi_i)
                         \|H\|_{L^p(\bQ_t)}^{p/(2s)}\dd_*t.
\end{equation}
On \(\bC\), for each fixed \(j\ge0\),
\begin{equation}\label{eq:fixedweight}
          \int (1+|t|/\delta)^j\prod_i f(t-\psi_i)\dd_*t
                                                \ll_j\delta.
\end{equation}
Indeed, for \(|t|/\delta\) larger than a fixed constant
at least \(k\) factors have argument of circular distance
at least \(|t|/2\). Their product is bounded by
\((1+c(t/\delta)^2/q)^{-k/4}\). Away from \(\bC\) the
weaker bound
\begin{equation}\label{eq:farweight}
      \int (1+\sigma|t|)^j\prod_i f(t-\psi_i)\dd_*t
                                              \ll_j W_0^j\delta
\end{equation}
follows by H\"older and the triangle inequality, choosing
\(t_0=\theta_1\) there. We henceforth make this choice on the
whole complement of \(\bC\).

\subsection{A Gaussian approximation inside the power}

On \(\bC\), for \(t=\delta b\in[-\pi,\pi]\) write
\[
          H(b)=\log P_t-\log P_0-idt+b^2/2 .
\]
Then, for both \(\bQ_t\) and \(\bQ_0\),
\begin{equation}\label{eq:Hb}
                 \|H(b)\|_{L^p}\ll_p (1+|b|)^3/\sqrt q .
\end{equation}
Indeed the coefficients of the random difference are
\(a^j(e^{ijt}-1)/j\) and the squared norm used in
\eqref{eq:linear} is at most \(\sigma^2 t^2\).
Here \(\bE\le4\). Replacing \(g_j\) by \(q a^j\) leaves
\(q(G(t)-G(0))-idt+b^2/2\). Use
\(G'(0)=ir\), \(G''(0)=-\sigma^2\) and
\(\sup|G^{(3)}|\ll\sigma^3\) to obtain the bound.
These estimates hold uniformly for \(p\) in a compact interval,
by using a fixed larger exponent.

For an expression \(R\) on the probability space define
\[
     \|R\|_\theta=
       \left(\frac{\EE[\prod_i|P_{\psi_i}|\,|R|^{2s}]}
                               {C^{q^2}F(\theta)}\right)^{1/(2s)}.
\]
Use \(|e^z-1|\le |z|(1+e^{\Re z})\). The error
\[
         e^{-idt}P_t K(t_0+t)-P_0 K(t_0)e^{-b^2/2}
\]
is bounded in this norm by
\begin{equation}\label{eq:odd}
      \frac{C_0(1+|b|)^3}{\sqrt q}
                 \left(e^{-b^2/2}+\prod_i f(t-\psi_i)\right).
\end{equation}
For the two terms use \eqref{eq:Hb} with \(\bQ_0\) and
\(\bQ_t\), respectively. The kernel increment is at most
\(2\sigma |t|\), since \(\sup|K'|\le a/(1-a)=(1+a)\sigma\).
Equations
\eqref{eq:fixedweight} and \eqref{eq:odd} show that the
integral of the error norm even with weight \(1+|b|\)
is \(O(\delta/\sqrt q)\). Thus
\[
      \|J e^{idt_0}-(\delta/\sqrt{2\pi})P_0 K(t_0)\|_\theta
                                        \ll\delta/\sqrt q
\]
since the omitted Gaussian tails are exponentially small.
Both terms have norm \(O(\delta)\). Passing to the
difference of the \(2s\)-th powers of their moduli by
H\"older costs \(O(\delta^{2s}/\sqrt q)\) in normalized
\(L^1\). The phases of the fixed determinants have modulus
one. Integrating their kernel moduli as in \eqref{eq:mink}
and using Lemma~\ref{lem:concentration} proves the replacement
\eqref{eq:substitute} on \(\bC\). Off this region both
integrals are negligible by \eqref{eq:posbound},
\eqref{eq:mink} and the same lemma.

\section{The dimension factor inside the integral}\label{sec:fredholm}

The remaining power has moved to the common angle. We can
now evaluate the expectation of the oriented product, including
this power. We keep the restriction \(\theta\in\bC\), \(|z|\le R\)
with \(R\) fixed. Write \(u_i=U_i/\sigma,\ v_i=V_i/\sigma\)
for \(1\le i\le k\). Adjoin \(u_0=v_0=0\) and use the weights
\(w_0=s,\ w_i=1\) for \(i>0\) in each list. Define
\begin{align}
 A(u,v)&=\prod_{i,j=0}^k
       \left(\frac{1-a^2}{1-a^2e^{i(u_i-v_j)}}\right)^{w_iw_j},
                                                     \label{eq:Auv}\\
 D_M(u,v)&=\EE\left[\prod_{i=0}^k P_{u_i}^{w_i}
                         \prod_{j=0}^k\bar P_{v_j}^{w_j}\right].
                                                     \label{eq:DM}
\end{align}
We use the rotated coordinates of Section~\ref{sec:gaussian}.
All powers are defined by the logarithmic series. In the
Gaussian model,
\[
         D_\infty(u,v)=C^{q^2}A(u,v),\qquad
                 |A(u,v)|\le F(\theta).
\]
The equality follows by the complex Gaussian transform.
For the bound take absolute values inside the expectation
and apply \eqref{eq:posbound}.

\begin{lem}\label{lem:fred}
Under these restrictions, uniformly for \(d\le M<\infty\),
\[
        D_M(u,v)=C^{q^2}\left(A(u,v)F_2(s_M)+o_R(F(\theta))\right),
\]
where here the error divided by \(F(\theta)\) tends to zero
for each fixed \(R\).
\end{lem}

\begin{proof}
For sequences with \(s_M\) bounded below, we will obtain
the determinant factor to additive precision directly.
Put
\begin{equation}\label{eq:Jw}
     \bJ(\xi)=
        \frac{\prod_{j=0}^k(1-a e^{-iv_j}/\xi)^{w_j}}
             {\prod_{i=0}^k(1-a e^{iu_i}\xi)^{w_i}},
        \qquad a<|\xi|<1/a .
\end{equation}
By Weyl integration the expectation is the size \(M\)
Toeplitz determinant for the product of the numerator and
denominator. Each is nonvanishing in its disk or exterior disk
containing the unit circle, with zero constant term in its
logarithm. The formula of Borodin and Okounkov
\cite[Theorem 1]{BO}, in the Hankel formulation
\cite[(1), pp.~1--2]{BWi}, gives
\begin{equation}\label{eq:fredholm}
 \frac{D_M(u,v)}{C^{q^2}A(u,v)}
    =\det(I-H_1 H_2),\qquad
 \begin{aligned}
  (H_1)_{ij}&=[\bJ]_{M+1+i+j},\\
  (H_2)_{ij}&=[1/\bJ]_{-M-1-i-j},
 \end{aligned}\qquad i,j\ge0 .
\end{equation}
In fact the exponential factor in that formula has logarithm
\(\sum_{l\ge1} a^{2l}\sum_{i,j} w_iw_j e^{il(u_i-v_j)}/l\).

\subsection*{A perturbation of the upper symbol}

Let \(J_+\) be the first symbol of \eqref{eq:Jpair} with
\(q\) in place of \(k\), and let \(\Delta\) be the difference
of the two logarithms, \(\log\bJ-\log J_+\). Write \(h=1-a\).
On \(\xi=\exp(\tau+i\phi)\), \(|\tau|\le1/B\),
\(-\pi\le\phi\le\pi\), we have
\begin{equation}\label{eq:perturb}
 |\Delta(\xi)|\ll_R 1,\qquad
       |\xi\Delta'(\xi)|\ll_R \frac h{(h+|\phi|)^2}.
\end{equation}
Indeed, \(1/\sigma\asymp h\), the sums of each list of
angles are \(O_R(h)\), the sums of squares are \(O(h^2)\)
and the largest angle is \(o(h)\). The first three angular
derivatives of each log factor before multiplication by its
weight have bounds \(O_j((h+|\phi|)^{-j})\), also along each
of the small shifts in \eqref{eq:Jw}. Taylor expansion with
a quadratic remainder for the factor and for its derivative
proves \eqref{eq:perturb}.

Replace \(H_1,H_2\) by \(e^{-\Delta(1)}H_1,e^{\Delta(1)}H_2\).
Their product is unchanged. For \(l\ge m+B s_0\), the
coefficients in each rescaled matrix satisfy
\eqref{eq:airybd} and \eqref{eq:airylim} with \(m,B\)
as in \eqref{eq:opening}. For the second matrix take
the reciprocal variable. On the central arc the perturbation
is bounded and tends to one on the scale \(B^{-1}\), since
\(Bh\to\infty\). On the outer arcs the exponential bound
\eqref{eq:drop} persists up to a bounded factor. For the
integration by parts against frequency \(l+q\), the derivative
of the new factor costs \(O_R(1)\) in integrated modulus by
\eqref{eq:perturb}. This proves both estimates even as
\(a\to1\).

Identify the coordinate vectors with the normalized indicators
of the successive intervals of length \(1/B\) in \(\R_+\).
Extend the operators by zero on the orthogonal complement.
If \(s_M\to b\in\R\), the two rescaled Hankel operators
converge in Hilbert--Schmidt norm to the same operator with
kernel \(\Ai(b+x+y)\). This follows by dominated convergence
with majorant \(C_{R,b}\exp(-x-y)\). If \(s_M\to+\infty\),
both norms tend to zero. The products converge in trace norm
and the determinants converge by trace norm continuity
\cite{Simon,Born}. The square of the limiting operator has
the translated kernel \eqref{eq:airykernel}. This proves the
lemma on every such sequence.

\subsection*{Below the window}

If \(s_M\to-\infty\), fix \(b\in\R\), and let
\(M'=\lceil m+B b\rceil\). For large \(q\), \(M'\ge M\).
By Cauchy--Schwarz and the monotonicity preceding
\eqref{eq:compression},
\[
      |D_M(u,v)|\le \big(D_{M'}(u,u)D_{M'}(v,v)\big)^{1/2}.
\]
The preceding proof for \(M'\) applies to both diagonal
expectations, since it used only the separate angle bounds
in \eqref{eq:perturb}. Their geometric mean is
\[
    C^{q^2}\big(A(u,u)A(v,v)\big)^{1/2}
                     \big(F_2(b)+o_{R,b}(1)\big).
\]
To compare the factors put \(b_l(u)=
a^l\sum_i w_i e^{ilu_i}/\sqrt l\), and similarly for \(v\).
The diagonal exponential factors including \(C^{q^2}\)
are \(e^{\|b(u)\|^2}, e^{\|b(v)\|^2}\). The angle bounds give
\[
 \|b(u)-b(v)\|^2\ll_R\sum_{l\ge1}a^{2l}(lh^2+l^3h^4)\ll_R1 .
\]
By the parallelogram identity the geometric mean of the two
exponentials is at most
\(O_R(1)\exp(\|(b(u)+b(v))/2\|^2)\). The last exponential
is the Gaussian expectation in \eqref{eq:posbound} at the
common angle, hence is at most \(C^{q^2}F(\theta)\).
Sending \(b\to-\infty\) proves the desired bound on the left.
\end{proof}

\section{A Gaussian integral and the moment constant}
\label{sec:constant}

We compute the remaining scalar integral, explaining why a
bounded fractional part does not change the coefficient in
\eqref{eq:norms}. By \eqref{eq:substitute} and
Lemma~\ref{lem:fred} it suffices to evaluate
\[
  C^{q^2}(2\pi q\sigma^2)^{-s}\!
  \int e^{-id\sum_i(x_i-y_i)}
       A(u,v)|K(t_0)|^{2s}\prod_{i=1}^k K(x_i)\bar K(y_i)
                                                  \dd_*\theta
\]
on the central region. The multiplier is \(F_2(s_M)\) and
the error is \(o(\bI)\), by \eqref{eq:scaleI}. Indeed, at
fixed \(R\) the error in the lemma is integrable at this
scale by the estimate for \(F\) and the rotation bound.
The discarded tails tend to zero in the order specified at
the end of Section~\ref{sec:concentration}. For the Gaussian
model there is no determinant to estimate.

\subsection{The cubic term}

Denote the reference Gaussian in
Lemma~\ref{lem:concentration} by \(\mathsf G\), in variables
\(U,V\) of precision \(k\). Put \(U_0=V_0=0\). With
\(t_{ij}=U_i-V_j\), \(p_l=\sum_{i,j=0}^k w_iw_j t_{ij}^l\),
\(\eta_4=6+\sigma^{-2}\), Taylor expansion gives
\begin{equation}\label{eq:phaseA}
 \log A-id\sum_{i=1}^k(x_i-y_i)
   =-\frac q2 (|U|^2+|V|^2)-z^2
                       -\frac{i\eta}6 p_3+\frac{\eta_4}{24}p_4+o(1).
\end{equation}
Indeed \(qr=d\) cancels the linear term, and
\(p_2=q(|U|^2+|V|^2)+2z^2\). The third and fourth derivatives
of \(G\) at zero divided by \(\sigma^3,\sigma^4\) are
\(-i\eta,\eta_4\), respectively. The fifth derivative is
\(O(\sigma^5)\) uniformly since \(r\) is bounded below.
The total remainder on \(\bC\) is \(O(k^{-1/2}\log^5 k)\).

Write \(U_i=U_i^\circ+z/k,\ V_i=V_i^\circ-z/k\)
for \(1\le i\le k\). Under \(\mathsf G\) the two centred
vectors and \(z\) are independent. Each vector has the law
of \(k^{-1/2}(Z_i-\bar Z)_{i\le k}\) for independent standard
normals \(Z_i\) of sample mean \(\bar Z\), and \(z\) has
variance \(1/2\). In probability
\[
      |U|^2\to1,\qquad k\sum_i U_i^4\to3
\]
and likewise for \(V\). Also
\[
      k\sum_i(U_i^\circ)^3
         = k^{-1/2}\sum_i(Z_i^3-3Z_i)+o_{\PP}(1)
                               \ \toLaw\ \bN(0,6).
\]
Consequently, with \(D=k\sum_i((U_i^\circ)^3-(V_i^\circ)^3)\),
\begin{equation}\label{eq:poly34}
       p_3=D+12z+o_{\PP}(1),\qquad
       p_4=12+o_{\PP}(1),\qquad D\ \toLaw\ \bN(0,12).
\end{equation}
In the cube, \(q\sum_i(U_i^3-V_i^3)\) gives \(D+6z+o_{\PP}(1)\).
The mixed terms give \(3z(|U|^2+|V|^2)\). In the fourth power,
the two pure terms give six in the limit and the product of
quadratic sums gives the other six.

If \(\epsilon=1\), write \(T_0=\sqrt k\sigma t_0\) and restrict
it to a bounded interval for now. In the logarithm of the
kernel factors we get
\begin{equation}\label{eq:kernelphase}
   2i\epsilon(1+a)z-\epsilon\kappa(1+T_0^2)+o_{\PP}(1).
\end{equation}
Indeed the first two log derivatives divided by \(\sigma,\sigma^2\)
are \(i(1+a)\) and \(-\kappa\). The mixed term in the sum of
squares vanishes because \(\sum_i(U_i+V_i)=0\).
The factor \(|K(t_0)|^{2s}\) tends to one. For \(\epsilon=0\)
the logarithm is zero throughout.

\subsection{Integration}

Pass to a subsequence along which \(a,s\) converge. All the
expressions below may use their current values since the errors
are additive at scale \(\bI\). Dividing \eqref{eq:phaseA}
in exponential form by the reference Gaussian factor changes
\(q\) to \(s\) in the first term. The absolute integrand
relative to this Gaussian, at each fixed rotation and after
removing the outside factors, has bounded second moment by
\(|A|\le F(\theta)\) and Lemma~\ref{lem:concentration}.
We can therefore take expectations in the distributional
limits and then remove the restrictions on \(z,T_0\). The
\(D\) factor gives \(\exp(-\eta^2/6)\). The expectation in
\(z\) is
\[
   \EE_{\mathsf G}\exp\big(-z^2+2i(\epsilon(1+a)-\eta)z\big)
       =2^{-1/2}\exp\big(-(\epsilon(1+a)-\eta)^2/2\big).
\]
The integral of the rotation factor with normalized circle
measure contributes \((4\pi k\sigma^2\kappa)^{-\epsilon/2}\),
by \eqref{eq:kernelphase}, in addition to \(e^{-\epsilon\kappa}\).
The remaining factor is \(\exp(-s+\eta_4/2)\).

Inserting \(D_k\) from Section~\ref{sec:concentration},
using \((q/k)^k e^{-s}\to1\) and
\(\eta^2=4+\sigma^{-2}\), we have proved
\begin{align}
 \EE |J|^{2q}
   &= \frac{C^{q^2}\sqrt{2\pi}\,q\sigma}
        {(2\pi q\sigma^2)^q(4\pi q\sigma^2\kappa)^{\epsilon/2}}
        \exp\left(\frac13-\frac1{6\sigma^2}
                    -\epsilon(3/2+a-a^2/2)\right)
          \big(F_2(s_M)+o(1)\big).                     \label{eq:Jmoment}
\end{align}
The prefactor is comparable to \(\bI\) in the current range.
To divide by \(a^{2dq}(1-a)^{2q\epsilon}\) use
\(C^{q^2}a^{-2dq}=\exp(q^2g(r))\) and
\(\sigma^2\kappa=a/(1-a)^2\). In the formula for \(\log A_0\)
in Lemma~\ref{lem:curvature}, the term
\(2q(R(q+d)-R(q)-R(d))\) is now
\(-1/6-1/(6\sigma^2)+o(1)\) by Stirling's formula.
All other remainders there are \(o(1)\). This gives exactly
\eqref{eq:unitmoment}, completing its proof.

\subsection{The dimensional transition for zeta pseudomoments}

A consequence concerns the constants for truncated characteristic
polynomials. At fixed \(q>0\), let \(\gamma(q,\lambda)\)
be the limit of \(d^{-q^2}\EE|X_1|^{2q}\) as \(d\to\infty\)
and \(M/d\to\lambda\in[1,\infty]\). Existence and positivity
are given by \cite[Theorem 1.5]{PoulyPseudo}. The value at
infinity is the factor left in the zeta pseudomoment constant
after division by its arithmetic Euler product.
For real \(q\to\infty\),
\begin{equation}\label{eq:gammatrans}
  \sup_{\lambda\ge1}\left|
   \frac{\gamma(q,\lambda)}{\gamma(q,\infty)}
      -F_2\left(\frac{q^{2/3}(\lambda-4)}{2^{4/3}}\right)
                       \right|\longrightarrow0 .
\end{equation}
Indeed, for any sequence of finite \(\lambda=\lambda(q)\),
choose \(d\) along it sufficiently large to approximate both
constants within \(o(\gamma(q,\infty))\), using \(M=\lceil
d\lambda\rceil\) for the numerator and, for example,
\(M=d^2\) for the denominator. At each fixed \(q\) the first
standardized position tends to the argument in
\eqref{eq:gammatrans}, and the second tends to \(+\infty\).
We may ensure that the two \(F_2\) values approximate their
limits within \(o(1)\). The ratio in \eqref{eq:unitmoment}
proves the assertion. This argument requires no uniformity
in the fixed order limit. When \(q,d\) grow together the
centre \(m(q,d)\) retains the shift visible at \(d\asymp q^{5/3}\).

\section{From a tilted limit to a probability}\label{sec:local}

We turn to \eqref{eq:unitprob}. We always suppose \(s_M\)
bounded below. Write \(Y=\log|X_\epsilon|^2\), putting
\(Y=-\infty\) at zero, and introduce
\[
     \dd\mu=\frac{e^{qY}}{\EE e^{qY}}\dd\PP,\qquad
     T=\frac{Y-L'(q)}{\sqrt v},\qquad b=q\sqrt v .
\]
In this part \(L(q)=\log A_\epsilon(q,d)\), and
\(\lambda\) is the law of \(T\) under \(\mu\).
In particular \(\lambda\) is a probability on \(\R\) and
\(b\to\infty\). Since \(v\ge a^2\), we have \(b\gg\sqrt q\).

By \eqref{eq:unitmoment} and Lemma~\ref{lem:curvature}, for
each \(t\in\R\),
\[
       \EE_\mu e^{tT}
          =(1+o(1))\exp\left(
          L(q+t/\sqrt v)-L(q)-tL'(q)/\sqrt v\right)
             \to e^{t^2/2}.
\]
Indeed the two distribution function factors are bounded
below, and their difference tends to zero by continuity
on the extended line. Thus \(\lambda\) converges weakly
to the standard normal, of density \(\varphi\). For
\eqref{eq:unitprob} we need an approximation at a finer scale,
\begin{equation}\label{eq:kernelgoal}
      b\int e^{-b(t-x)}\one_{\{t>x\}}\dd\lambda(t)
                            =\varphi(x)+o(1).
\end{equation}
For \eqref{eq:unitslab}, restrict the integral to
\(t\le x+h\) where \(h=w/\sqrt v\), and multiply the
right side (including the error) by \(1-e^{-bh}\).
The condition on the width is precisely \(b^2h\to\infty\).
We prove both estimates uniformly in \(x\) in compact intervals.
Multiplying the integral without the factor \(b\) by \(e^{-qy}\EE e^{qY}\) recovers the probability.

\begin{lem}\label{lem:local}
Put \(h\in(0,\infty]\) with \(b^2h\to\infty\).
Let \(\nu\) be a positive finite measure of bounded mass.
Suppose for each \(\rho=\lambda,\nu\) there is a finite
signed measure \(\eta_\rho\) such that
\begin{equation}\label{eq:transfer}
 |(\eta_\rho-\rho)(f)|\ll b^{-1}\nu(|f|^2)^{1/2},\qquad
 |\eta_\rho(u')|\ll \nu(|u|^2)^{1/2}
\end{equation}
for bounded Borel \(f\) and smooth compactly supported \(u\).
Then, locally uniformly in \(x\),
\begin{equation}\label{eq:localall}
     \frac b{1-e^{-bh}}\int_{(x,x+h]} e^{-b(t-x)}\dd\lambda(t)
                                          =\varphi(x)+o(1).
\end{equation}
\end{lem}

\begin{proof}
The distributional derivative of each \(\eta_\rho\) is a
measure of bounded total variation, by the second inequality
and the representation theorem for bounded functionals on
\(C_0(\R)\). Hence \(\eta_\rho\) has a bounded density of
bounded variation, with uniform bounds. Indeed a primitive
of the derivative is its cumulative mass, and the difference
from \(\eta_\rho\) is a constant distribution. Finiteness
fixes the constant by the limit at \(-\infty\).
For every bounded interval \(I\) the first estimate applied
to \(\nu\) now gives
\[
     \nu(I)\ll |I|+b^{-1}\sqrt{\nu(I)},\qquad
                       \nu(I)\ll |I|+b^{-2}.
\]
The variation of the derivative of \(\eta=\eta_\lambda\)
on an open interval \(I\) is at most \(C_0\nu(I)^{1/2}\),
by tests supported there. Thus the essential oscillation of
its density is \(O(\sqrt{|I|}+b^{-1})\).
Moreover \(\eta-\lambda\) tends to zero in variation. On
every fixed interval the average of the density therefore
tends to the corresponding normal average. A finite covering
proves local convergence in essential supremum norm to
\(\varphi\).

In \eqref{eq:localall} with \(\eta\) in place of \(\lambda\),
the normalized kernel has mass one against Lebesgue measure,
and mass at most \(e^{-b\delta}\) beyond \(x+\delta\).
The result follows for \(\eta\).
Write \(h_*=\min(h,1/b)\). The squared exponential in the
integral has \(\nu\)-integral \(O(h_*+b^{-2})\), by splitting
at intervals of length \(1/b\) if \(h>1/b\). By the first
inequality in \eqref{eq:transfer}, replacement by \(\lambda\)
costs at most
\[
             O\left(\frac{\sqrt{h_*}+b^{-1}}{b h_*}\right)=o(1)
\]
since \(b^2 h_*\to\infty\). This proves the lemma.
\end{proof}

We use the abbreviation \(\eta=\eta_\lambda\) from now on.
Our construction of \(\eta\) will differentiate only in the
original random variables, using a vector field chosen to
make the derivative of \(Y\) nearly constant. For sparse
margins a single trace suffices. When \(d\) is comparable
with \(q\) or larger, we use the common angle of the integral
of Section~\ref{sec:fraction} to choose a field for each
configuration of angles.

\section{Differentiating in the first trace}\label{sec:algebra}

Suppose \(d=o(q)\). It suffices to treat integer orders \(q=k\)
in \eqref{eq:unitprob} and \eqref{eq:unitslab}. Indeed, change \(q\) to a neighbouring
integer keeping \(y\) fixed. By Lemma~\ref{lem:curvature} the
change in \(x\) is \(o(1)\), and that in \(L(q)-qy\) is
\(O(v+\sqrt v)=o(1)\). The other factors have ratios
tending to one, including \(1-e^{-qw}\) for any \(w>0\)
by concavity of \(1-e^{-t}\). The condition on the width
is preserved.

In this section \(N=kd\), \(w_0=ka\sim\sqrt N\), \(g=g_1\)
and \(F=X_\epsilon^k\). Use \(\|\cdot\|\) for the Hall norm
in the \(g_j\), and \(\|\cdot\|_2\) for the norm under the law
of the original random variables, either Gaussian or unitary.
By \eqref{eq:unitmoment},
\begin{equation}\label{eq:Fsize}
                \|F\|_2\asymp\|F\|,\qquad M\gg w_0 .
\end{equation}
The comparability for \(F\) does not imply such comparability
for its derivatives. We will use the upper bound by the Hall
norm, after subtracting appropriate multiples of \(F\).

\subsection{Two operators on symmetric functions}

Define derivations
\[
 \partial=\partial_{g_1},\qquad
 L_-=\sum_{j\ge2}j g_{j-1}\partial_{g_j},\qquad
 L_+=\sum_{j\ge1}j g_{j+1}\partial_{g_j},\qquad
 \bN=\sum_{j\ge1}j g_j\partial_{g_j}.
\]
In the Hall inner product \(L_-^*=L_+\), \(\partial^*=g\)
by the monomial norms. Evaluation on the generators gives
\[
       [L_-,L_+]=2\bN,\qquad [L_-,g]=[\partial,L_+]=0 .
\]
Here \(g\) in an operator formula denotes multiplication.

\begin{lem}\label{lem:operators}
In the sparse range,
\begin{align}
 \|(L_--(d-1)\partial)F\|+\|(L_+-(d-1)g)F\|
             &\ll w_0\|F\|,                              \label{eq:operators}\\
 \|(g\partial-w_0^2)F\|&\ll w_0\|F\|.                      \label{eq:fixed}
\end{align}
\end{lem}

\begin{proof}
Write \(h_i=[z^i]P(z)\) as a polynomial in the \(g_j\).
Its generating series gives
\(L_-h_i=(i-1)h_{i-1}\), \(\partial h_i=h_{i-1}\) for
\(i\ge1\). Hence \(D_-F=(L_--(d-1)\partial)F\) vanishes
for \(\epsilon=0\). For \(\epsilon=1\) it equals
\[
              -kX_1^{k-1}\sum_{l=0}^{d-2}(d-1-l)h_l .
\]
By \eqref{eq:scalar} its squared norm divided by \(k^2\|F\|^2\)
is the expectation of
\((s_1-1)_+(t_1-1)_+\) for the two first deficits of a
uniform table with margins at most \(d\). This expectation
is \(O(a^4)\). In fact on \(\ell\le D\sqrt N\) the probability
of any given pair \(i,j\) is at most a constant times \(w_iw_j\)
in the notation of Section~\ref{sec:slack}. Apply
\eqref{eq:slackratio} and use the Fourier bound there for the
probability that the remaining sums differ by \(j-i\), which is
\(O((ka)^{-1/2})\). Now \(w_i\le(2a)^i\) and both indices
must be at least two for a nonzero contribution. The rest is
exponentially small in \(\sqrt N\), even multiplied by \(d^2\).
Since \(ka^2\le d=O(w_0)\), this bounds \(\|D_-F\|\).
The commutator identity gives
\[
    \|D_-^*F\|^2=\|D_-F\|^2+
             \langle(2\bN+(d-1)^2)F,F\rangle
                                      \ll w_0^2\|F\|^2 .
\]
This proves \eqref{eq:operators}.

The operator \(g\partial\) counts the fixed points of the cycle
type in Section~\ref{sec:sparse}. Consider first one product
\(H_\alpha\) with \(\alpha_i=d-s_i\), \(n=\sum\alpha_i=N-\ell\)
and \(\ell\le D\sqrt N\). The number of fixed points is \(n-h\).
Weight cycle types by their contributions to \(\|H_\alpha\|^2\),
normalized to sum to one. For bounded \(d\), the dominating
exponential series in \eqref{eq:bounded} gives
\(\EE h^2=O(1)\), and \(N-w_0^2=O(d^2)\).
For unbounded \(d\) tending to infinity, the probability
measure is \(R^2\dd\nu/\EE_\nu R^2\), with \(N\) replaced by
\(n\) in that section. Before the reweighting, the nontrivial
cycles are dominated by a constant times the independent
Poisson law with means \(\mu_j=K^2 t^j/j\),
\(t=n/(K^2+n)\). Under the independent law \(h\) has mean
\(n-K^2t\) and fourth central moment \(O(d^4)\), since the
second and fourth cumulants \(\sum_{j\ge2}j^i\mu_j\),
\(i=2,4\), are \(O(d^2)\). Cauchy--Schwarz and the fourth
moment bound for \(R\) therefore give
\[
         \EE(n-h-K^2t)^2\ll d^2 .
\]
Moreover \(|K^2t-w_0^2|\ll d+\ell\). Indeed compare
\(n/(1+n/K^2)\) at \((n,K)\) and \((N,k)\), using
\(K=k(1+O(1/d))\). Its derivatives in the two variables are
\(O(1)\) and \(O(d^2/k)\), respectively.

This proves \eqref{eq:fixed} for each such product. The
cosines between any two products of the same degree here
are bounded away from zero by Lemma~\ref{lem:alphabet},
since the corresponding \(\theta_\alpha\) differ by \(O(1)\).
The sum of the norms at that degree is thus bounded by a
constant times the norm of the sum. Distinct degrees are
orthogonal. The terms of degree below \(N-D\sqrt N\) have
exponentially small relative squared norm by the deficit
estimate, and \(g\partial\) has operator norm at most \(N\)
on this space. This proves \eqref{eq:fixed} for \(F\).
\end{proof}

\subsection{A boundary term on restriction}

For every polynomial \(H\) in the \(g_j\),
\begin{equation}\label{eq:restrict}
           \|\bar g H-\partial H\|_2\le\|H\| .
\end{equation}
For Gaussian variables there is equality by adjunction, since
\(\|gH\|^2=\|H\|^2+\|\partial H\|^2\) and the projection of
\(\bar g H\) on the holomorphic polynomials is \(\partial H\).
For Haar variables, write \(H\) in the Schur basis of the
ordinary power sums \(P_j=-g_j\). Both operations on the left
acquire a minus sign. Multiplying a character by \(\bar P_1\)
removes one box from its dominant weight, in every way leaving
a dominant weight. This follows by multiplying the alternant
by \(\sum z_i^{-1}\) in the eigenvalues \(z_i\), lowering one
exponent at a time. The derivative \(\partial_{P_1}\) removes
an ordinary box by the adjoint Pieri rule. For partitions of
length at most \(M\) all ordinary removals cancel. The extra
weights obtained by lowering a last zero to \(-1\) are distinct.
From partitions of length greater than \(M\) the only surviving
terms are derivatives of partitions of length \(M+1\) with
last part one, deleting that part. Their images are distinct
and orthogonal to the weights ending in \(-1\). Squaring and
summing proves \eqref{eq:restrict}.

Take \(H=gF\) in \eqref{eq:restrict}. Using \eqref{eq:fixed}
and \(\|gF\|\le\sqrt{N+1}\|F\|\) gives
\begin{equation}\label{eq:modfixed}
                \|(|g|^2-w_0^2)F\|_2\ll w_0\|F\|.
\end{equation}

\subsection{A real vector field}

For the unitary law let \(\phi_j\) be the eigenangles.
Take the vector field and its action \(D\) on holomorphic
polynomials given by
\[
    V_j=\frac2{Mw_0}\Im(\bar g e^{i\phi_j}),\qquad
    D=\frac1{w_0}\left(g\partial+\frac{\bar g L_+-g L_-}{M}\right).
\]
Indeed differentiation of \(g_j=-\sum_l e^{ij\phi_l}\) gives
this formula with \(g_0=-M\). Its divergence relative to
the Weyl density is
\[
                 \Div V=2(1-|g|^2)/w_0 .
\]
Holding \(\bar g\) fixed, the ordinary divergence plus the
logarithmic derivative of the squared Vandermonde gives
\(2\Re(\bar g\Tr U)/w_0\), by pairing the angles in the
cotangent sum. Differentiating \(\bar g\) adds \(2/w_0\).
In the Gaussian case dilate the first complex variable in
direction \(g/w_0\), giving \(D=g\partial/w_0\) on polynomials
and the same divergence including the Gaussian weight.

We claim that
\begin{equation}\label{eq:fieldF}
                       \|DF-w_0F\|_2\ll\|F\|.
\end{equation}
For the first term in \(D\) this is \eqref{eq:fixed}. In
the second use \eqref{eq:operators} to replace \(L_+F,L_-F\)
by \((d-1)gF,(d-1)\partial F\), respectively. Multiplication
by \(g\) or \(\bar g\) in the resulting error costs at most
\(\sqrt{N+2}\) from Hall norm to \(\|\cdot\|_2\), by equality
of moduli. The total error is \(O(w_0/M)\|F\|\). The remaining
pair of terms has norm \(O(d/M)\|F\|\) by \eqref{eq:fixed}
and \eqref{eq:modfixed}. This proves \eqref{eq:fieldF}.

Since \(kDY=2\Re(DF/F)\), it follows from
\eqref{eq:Fsize}, \eqref{eq:modfixed} and \eqref{eq:fieldF}
that
\[
       \|DY-2a\|_{L^2(\mu)}\ll1/k,\qquad
       \|\Div V+kDY\|_{L^2(\mu)}\ll1 .
\]
Hence \eqref{eq:transfer} holds with
\(\eta(f)=\EE_\mu[(DY/(2a))f(T)]\) and \(\nu=\lambda\).
Indeed \(b\sim ka\), and integration by parts gives
\[
          \eta(u')=-\frac{\sqrt v}{2a}
                \EE_\mu[(\Div V+kDY)u(T)] .
\]
The test with compact support in \(T\) extends by zero across
the zeros of \(F\). In the Gaussian case one may first cut off
at large radius, then pass to the limit by polynomial
integrability. In the unitary case the Weyl density is smooth
and zero at collisions, and the paired formula for the
divergence extends across them. Lemma~\ref{lem:local} proves
\eqref{eq:unitprob} and \eqref{eq:unitslab} in the sparse range.

\section{Differentiating about the common angle}\label{sec:fields}

We now take \(r\ge c>0\) and return to
\(q=k+s\), \(1\le s<2\), and the notation of
Sections~\ref{sec:fraction}--\ref{sec:constant}.
One difficulty with choosing a direction in the original
probability space is that the part of the circle contributing
to \(J\) depends on the realization of \(P\). The partial
expansion gives an angle to use for the derivative.

\subsection{A measure and its total variation}

On the product of the \(2k\) circles and the original probability
space take the complex measure
\[
 \dd\omega=
 \frac{\prod_{i=1}^k R(x_i)\overline{R(y_i)}\,|J|^{2s}}
            {\EE |J|^{2q}}\dd_*\theta\dd\PP,\qquad
        R(t)=e^{-idt}K(t)P_t .
\]
Its marginal in the original space is \(\mu\).
Write \(\xi=|\omega|\) and let \(\nu\) be its image under \(T\).
Since \(s_M\) is bounded below,
\(\EE|J|^{2q}\asymp\bI\) by \eqref{eq:Jmoment}.
Equations \eqref{eq:mink} and \eqref{eq:scaleI} and
Lemma~\ref{lem:concentration} therefore give \(\xi(1)\ll1\).

We differentiate in the probability space at fixed \(\theta\).
Use the rotation of Section~\ref{sec:gaussian}, including the
choice \(t_0=\theta_1\) outside \(\bC\). Thus \(P_t\) below
is evaluated at the original angle \(t_0+t\), and the kernel
in the integral for \(J\) becomes \(K(t_0+t)\). In particular
there is no differentiation of the choice of \(t_0\).

In the unitary case let \(\phi_j\) be the rotated eigenangles,
\(p_l=\sum_j e^{il\phi_j}\) for \(l\in\Z\), so \(p_l=-g_l\)
for \(l>0\), \(p_0=M\). Choose the real vector field
\[
          V_j=\frac2M\sum_{n\ge1}c_n\sin(n\phi_j),
                   \qquad c_n=\frac{a^n}n .
\]
For its derivative \(D\) we have
\begin{align}
   \Div V&=2\Re\sum_{n\ge1}c_n
           \left(p_n+\frac1M\sum_{l=1}^{n-1}p_l p_{n-l}\right),
                                                     \label{eq:Vdiv}\\
 A(t)=D\log P_t&=\frac1M\sum_{n,m\ge1} c_n a^m e^{imt}
                                  (p_{m-n}-p_{m+n}).  \label{eq:Vlog}
\end{align}
For the first identity pair the terms arising from the squared
Vandermonde, using
\[
           \frac{(z^n-w^n)(z+w)}{z-w}
                    =z^n+w^n+2\sum_{l=1}^{n-1}z^l w^{n-l}.
\]
The contribution of the ordinary divergence supplies the
missing diagonal terms. The second identity follows by
termwise differentiation of \(\log P_t\).

In the Gaussian case translate \(g_n\) in the real direction
\(a^n\) in the rotated coordinates. Formula \eqref{eq:Vdiv}
keeps just the first term with \(p_n=-g_n\), and
\eqref{eq:Vlog} keeps the diagonal
\(\sum_{n\ge1}a^{2n}e^{int}/n\).
These formulas can also be obtained by translating finitely
many coordinates and then taking the limit. For fixed \(q,d\)
the direction has finite squared norm \(\sum a^{2n}/n\),
the Gaussian linear series converge in all finite moments
and the series for the derivative of \(\log P_t\) converges
absolutely and uniformly in \(t\). The products of the
absolute determinants have moments of all finite orders
by \eqref{eq:compression}.

\subsection{Cancellation at the centre}

In the unitary case replace each \(p_l\), \(l\ne0\), by
\(-qa^{|l|}\), leaving \(p_0=M\). Let \(B(t)\) be the value
of \(A(t)\) after replacement, and write \(\beta=B(0)\).
For Gaussian variables use the same rule in the divergence
and set \(B(t)=A(t)\). Then
\begin{equation}\label{eq:Vbeta}
   \beta=(1+q/M)\log C-d/M,\qquad
                 (\Div V)_0=-2q\beta,\qquad \beta\asymp v .
\end{equation}
Indeed for fixed \(n\), the sum of \(a^{m+|m-n|}\)
over \(m\ne n\), \(m\ge1\), exceeds
\(\sum_{m\ge1}a^{2m+n}\) by \((n-1)a^n\).
Sum using \(\sum (n-1)c_n a^n=r-\log C\). The minimum
of \(\beta\) over \(M\ge d\) is
\((1+1/r)\log(1+r)-1>0\), comparable to \(v\) for \(r\ge c\).

Let \(D\log\omega\) denote the logarithmic derivative
of its density relative to \(\dd_*\theta\dd\PP\), defined
\(\xi\)-almost everywhere. We will prove
\begin{align}
    \|DY-2\beta\|_{L^2(\xi)}&\ll1/q,                   \label{eq:DY}\\
    \|\Div V+D\log\omega\|_{L^2(\xi)}&\ll\sqrt v .       \label{eq:score}
\end{align}
To see that these suffice, take
\[
           \eta(f)=\Re\int f(T)\frac{DY}{2\beta}\dd\omega
\]
for real \(f\). The first bound in \eqref{eq:transfer}
follows by Cauchy--Schwarz, since \(1/(q\beta)\ll1/b\).
For the second, integrate by parts to obtain
\[
      \eta(u')=-\frac{\sqrt v}{2\beta}
          \Re\int u(T)(\Div V+D\log\omega)\dd\omega .
\]
The logarithmic derivative of the density of \(\xi\)
is the real part of that for \(\omega\). The very same estimates
give \eqref{eq:transfer} with \(\nu\) replacing \(\lambda\)
by using \(\xi\) in both integrals. The tests across the
zeros are justified as in Section~\ref{sec:algebra}, with
the factor \(|J|^{2s}\) continuously differentiable there.
It remains to verify \eqref{eq:DY} and \eqref{eq:score}.

\section{Estimates for the differentiated integrals}\label{sec:deriv}

The deterministic terms in \eqref{eq:Vbeta} can be much larger
than the tolerable error. We subtract them even far from the
central region. This matters when \(\log r\) grows faster
than any given function of \(q\).

\subsection{Estimates under the positive measures}

Write \(E_t=1+\bE+\sigma |t|\), with \(\bE\) from
\eqref{eq:Qt}. In the following estimates \(1\le p<\infty\)
is fixed, and \(u\) is a signed circular distance from the
common angle. We claim
\begin{align}
 \|\Div V+2q\beta\|_{L^p(\bQ_t)}
            &\ll_p\sqrt v\,E_t^2,                       \label{eq:divdiff}\\
 \|A(u)-B(u)\|_{L^p(\bQ_t)}
            &\ll_p q^{-1}(1+\sigma |u|)E_t,             \label{eq:Adiff}\\
 |B'(0)|&\ll\sigma,\qquad
       |B(u)-\beta-uB'(0)|\ll\sigma^2 u^2 .              \label{eq:Bdiff}
\end{align}
For \eqref{eq:divdiff} the linear term of \eqref{eq:Vdiv}
uses \eqref{eq:linear} with \(\sum n c_n^2=\log C\).
In the unitary model put \(h_l=p_l+q a^l\) for \(l>0\).
The bilinear term in the \(h_l\) before division by \(M\)
and taking twice the real part is
\[
                   \int_0^a\left(\sum_{l\ge1}z^l h_l\right)^2
                                       \frac{\dd z}z .
\]
The sum in parentheses has \(L^{2p}(\bQ_t)\) norm
\(O_p(E_t z/(1-z^2))\) by \eqref{eq:linear}.
Hence the integral costs \(O_p(E_t^2\sigma)\) by Minkowski,
since \(\int_0^a z\dd z/(1-z^2)^2=r/2\le\sigma/2\).
The two mixed terms replace one factor by
\(-qaz/(1-az)\), of modulus at most \(2qz/(1-z^2)\).
Use \(M\ge d\gg q\sigma\) throughout this range.
This proves \eqref{eq:divdiff}.

For \eqref{eq:Adiff}, the coefficients of \(h_l\) and
\(\bar h_l\), respectively, in \(M(A(u)-B(u))\) are
\begin{align*}
   b_l(u)&=a^l e^{ilu}\left(\sum_{n\ge1}\frac{a^{2n}e^{inu}}n
                                       -\sum_{n<l}\frac{e^{-inu}}n\right),
       &\wt b_l(u)&=a^l\sum_{m\ge1}\frac{a^{2m}e^{imu}}{m+l}.
\end{align*}
At zero both coefficients have modulus at most
\(C_0a^l(1+|\log(l/\sigma)|)\). For \(b_l(0)\) subtract
the harmonic sum from \(\log C\), using \(C\asymp\sigma\).
For \(\wt b_l(0)\) split at \(m=\lceil\sigma\rceil\),
using \(a^m\le e^{-c_1m/\sigma}\) in the tail.
The change in the expression in parentheses in \(b_l\)
is \(O(|u|(\sigma+l))\), by \(|e^{it}-1|\le|t|\).
The sum defining \(a^{-l}\wt b_l\) changes by \(O(\sigma|u|)\).
Consequently
\[
        \sum_{l\ge1}l\big(|b_l(u)|^2+|\wt b_l(u)|^2\big)
                                      \ll \sigma^2(1+\sigma|u|)^2 .
\]
For instance the sum up to \(\sigma\) is bounded by splitting
into dyadic intervals, and the remaining sum by exponential
decay. Applying \eqref{eq:linear} proves \eqref{eq:Adiff}.
The cancellation of the harmonic sum in \(b_l\) avoids a
factor \(\log C\).

For \(j=1,2\), differentiation on \(\sigma|u|\le1\) gives
\[
 |b_l^{(j)}(u)|+|\wt b_l^{(j)}(u)|
       \ll a^l(\sigma+l)^j(1+|\log(l/\sigma)|+l/\sigma).
\]
Indeed the sums differentiated \(i=1,2\) times are
\(O((\sigma+l)^i)\) before differentiating the outer phase.
The off-diagonal part of \(B\) uses the two coefficients
multiplied by \(-qa^l/M\). The bound on its \(j\)-th derivative
is therefore \(O(\sigma^j)\), and the diagonal series
\(\sum_{n\ge1}a^{2n}e^{inu}/n\) gives the same bound.
When \(\sigma|u|\ge1\), the preceding estimates of the
increments, with the outer phase treated by
\(|e^{ilu}-1|\le l|u|\), give \(O(\sigma|u|)\) for the
change from zero, including the diagonal. This proves
\eqref{eq:Bdiff} everywhere. In the Gaussian case only
the diagonal is present.

\subsection{An odd integrand}

On \(\bC\) we claim, in the norm defined before \eqref{eq:odd},
\begin{equation}\label{eq:DJ}
                      \|DJ-\beta J\|_\theta\ll\delta/q .
\end{equation}
In the integral for \(Je^{idt_0}\) we have to insert
\(A(t)-\beta\). The terms \(A(t)-B(t)\) and
\(B(t)-\beta-tB'(0)\) give the required estimate by
Minkowski with \eqref{eq:Adiff}, \eqref{eq:Bdiff} and
\eqref{eq:fixedweight}, using \(\sigma^2\delta^2=1/q\).
For the term \(tB'(0)\), replace
\(e^{-idt}P_t K(t_0+t)\) by
\(P_0 K(t_0)\exp(-t^2/(2\delta^2))\).
The resulting integral vanishes by oddness on \([-\pi,\pi]\).
The error is \(O(\delta/q)\) by \eqref{eq:odd} integrated
with the extra factor
\(|tB'(0)|\ll (|t|/\delta)/\sqrt q\). This proves \eqref{eq:DJ}.

For brevity put
\[
       \|H\|_{\theta,*}^2=
          \frac{\EE\prod_i|P_{\psi_i}|\,|J|^{2s}|H|^2}
                        {C^{q^2}F(\theta)\delta^{2s}} .
\]
The constant function has bounded norm by \eqref{eq:mink}.
Since \(s\ge1\), H\"older gives
\[
      \|DJ/J-\beta\|_{\theta,*}
           \le\delta^{-s}\|DJ-\beta J\|_\theta
                               \|J\|_\theta^{s-1}\ll1/q .
\]
It follows that \(\|DY-2\beta\|_{\theta,*}\ll1/q\)
on \(\bC\), since \(DY=2\Re(DJ/J)\).

\subsection{The logarithmic derivative of the density}

In rotated coordinates,
\[
 D\log\omega=\sum_{i=1}^k\big(A(\psi_i)+
                  \overline{A(\psi_{k+i})}\big)+sDY .
\]
In the sum subtract \(2k\beta\). For the random errors use
\eqref{eq:Adiff} in \eqref{eq:weightedM} with \(p=2\),
then \eqref{eq:fixedweight}. On \(\bC\) this costs \(O(1/q)\)
in \(\|\cdot\|_{\theta,*}\) per term, and hence \(O(1)\)
in total. The deterministic Taylor remainders cost \(O(1)\)
in total by \eqref{eq:cell} and \eqref{eq:Bdiff}. The
linear terms sum separately over the two lists. Each sum
has modulus at most \(C_0|z|\) by the definition of \(z\).
Using \eqref{eq:divdiff} with \eqref{eq:weightedM} gives
\(\|\Div V+2q\beta\|_{\theta,*}\ll\sqrt v\).
The constant terms cancel as \(q=k+s\), so
\[
       \|\Div V+D\log\omega\|_{\theta,*}
                                       \ll\sqrt v\,(1+|z|).
\]
For the integral over \(\theta\), first integrate the
kernel moduli in the common rotation as in \eqref{eq:mink}.
The \(z\) weight costs a bounded factor by
Lemma~\ref{lem:concentration} and the bounded Gaussian
fourth moment of \(z\). By the definition of \(\bI\),
this proves both \eqref{eq:DY} and \eqref{eq:score}
restricted to \(\bC\).

On the complement take \(t_0=\theta_1\). Here
\(\bE\ll qW_0^2\). The same bounds for the two norms hold
with a loss of a fixed power of \(qW_0\), omitting \(1+|z|\)
in the second. Indeed, in \eqref{eq:DJ} integrate the
entire Taylor expansion with absolute values, using
\eqref{eq:farweight} in place of \eqref{eq:fixedweight}.
The cost for \(\|DJ-\beta J\|_\theta\) is then at most
\(\delta\) times a fixed power of \(qW_0\). For the linear
terms of the two lists use
\(\sigma\sum|\psi_i|\le 2k W_0\).
All remaining estimates use \eqref{eq:weightedM} and
\eqref{eq:farweight} with polynomial weights, after subtracting
the same constants as on \(\bC\). The common rotation again
costs \(O(\delta^\epsilon)\). Lemma~\ref{lem:concentration}
absorbs these powers, proving \eqref{eq:DY} and
\eqref{eq:score} without a restriction.

We may now apply Lemma~\ref{lem:local}, giving
\eqref{eq:localall} in the positive density range.
Every sequence admits a subsequence with \(d/q\to0\)
or with \(d/q\) bounded away from zero. Together with
Section~\ref{sec:algebra} this proves \eqref{eq:unitprob}
and \eqref{eq:unitslab}, and completes the proof of Theorem~\ref{thm:unit}.

\section*{AI assistance and verification}
OpenAI Codex (GPT-6) developed the arguments, searched the
literature and prepared and reviewed the manuscript.
Finite checks in Lean 4 with Mathlib cover a weighted
mean comparison, the variance sum identity and its averaged
bound given the cross term estimate in Section~\ref{sec:sparse},
and the commutator of the shifted polynomial operators of
Section~\ref{sec:algebra}. Enumeration in Python checked
small instances of the counting, path, trace and character
identities.
Numerical comparisons of determinants and derivatives were
also made. The estimates and probability limits rely on the
written proofs.
No independent review is claimed.

\phantomsection

\end{document}